\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.07in,top=0.98in,bottom=1.03in,footskip=0.43in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Gibbs Measures for the Hard-Hexagon Model at All Activities},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Gibbs measures of the hard-core gas on the triangular lattice},
  pdfkeywords={hard hexagons, critical fugacity, Gibbs measures, transfer matrices, order parameter}
}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2em}}
\makeatother
\newcommand{\contentsgroup}[1]{%
  \addtocontents{toc}{\protect\par\protect\addvspace{0.7em}%
    \protect\noindent\protect\textbf{#1}\protect\par\protect\nobreak
    \protect\vspace{0.15em}}}

\title{Gibbs Measures for the Hard-Hexagon Model at All Activities}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\makeatletter
\let\fulltitle\@title
\renewcommand{\@title}{\parbox{0.71\linewidth}{\centering\fulltitle}}
\makeatother
\maketitle

\begin{abstract}
The hard-hexagon model on the triangular lattice has a unique Gibbs
measure for \(0\le z\le z_c=(11+5\sqrt5)/2\). For \(z_c<z<\infty\)
every Gibbs measure is a unique mixture of three ordered extreme
laws. Their sublattice density contrast vanishes with exponent
\(1/9\) as \(z\downarrow z_c\).

Below \(z_c\), a single coupling for each pair of legal exteriors
bounds disagreement probabilities at all sites exponentially in
their distance to the entire complement of the region. At \(z_c\)
boundary influence vanishes uniformly on each fixed window. For a
finite real linear combination of occupations, the oscillation of its
critical expectation over legal exteriors of a square of radius \(R\)
is \(o(R^{-2/15})\) precisely when the three color sums of the
coefficients agree.

We compare laws on successive rings under arbitrary boundary conditions.
At criticality two distinct extreme laws would yield localized trial
vectors contradicting a bound on the second singular value of a
bulk-normalized alternating transfer matrix of even width. Two independent
Gibbs samples at the same positive finite activity almost surely have at most one infinite
disagreement component. When present, it has one end and its convex
hull is the plane.
\end{abstract}

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

Baxter's solution of the hard-hexagon model~\cite{Baxter1980,Baxter1981}
gives the critical fugacity and the order-parameter exponent \(1/9\).
What do these values say about a sample taken far from an arbitrary
boundary? Even the exact free energy per site can be the same for two
boundaries which select different phases. Here we determine all the
Gibbs measures on the plane, including at the transition.

\subsection*{Arbitrary boundary conditions without FKG or reflection positivity}

Averaging a Gibbs measure over translations may erase an interface
passing near the origin. We therefore compare a boundary word with
its translate while keeping the origin fixed. Two displacements of
determinant three suffice to prove that every Gibbs law at or above
the transition is invariant under the translations preserving the
three colors. At the critical activity, differentiability of the
pressure in a common field fixes the mean occupation. How much does
this tell us about the law of a row?

Consider the rows obtained by repeating \(100100\) and \(101000\),
each translated by a uniformly chosen residue modulo six. Both have
occupation density \(1/3\), yet the word \(101\) has frequency zero
in the former and \(1/6\) in the latter. These are stationary legal
rows. We make no claim that either is a Gibbs marginal. The distinction
between them illustrates why our uniqueness argument will have to
recover more than the density.

We use oblique coordinates on the equilateral triangular lattice.
The unit vectors \(\mathbf e_1=(1,0)\) and \(\mathbf e_2=(0,1)\) of
this basis meet at \(60^\circ\), so the edge directions are
\(\pm\mathbf e_1,\pm\mathbf e_2,\pm(\mathbf e_1-\mathbf e_2)\).
Let \(N_v\) denote the occupation at \(v\), \(\chi(s,t)=s-t\bmod3\)
the color of a site and \(\mathcal L=\ker\chi\) the lattice of
color-preserving translations. Given a legal exterior \(\eta\), the
law \(\gamma^\eta_\Lambda\) in a finite region \(\Lambda\) assigns
weight \(z^k\) to each compatible independent set of size \(k\), with
empty weight one. We denote by \(\mathcal G(z)\) the plane
Dobrushin--Lanford--Ruelle (DLR) laws with these conditional
distributions. Periodicity means invariance under a finite-index
sublattice. Total variation is the supremum over events. We write
\[
 Q_R=[-R,R]^2\cap\mathbb Z^2,\qquad
 \varphi=(1+\sqrt5)/2,\qquad z_c=\varphi^5=(11+5\sqrt5)/2.
\]

\begin{mainthm}[Gibbs measures and boundary conditions]\label{thm:A}
For finite \(z\ge0\) the following assertions hold.

\smallskip\noindent\textup{(0)} At \(z=0\) the only law is
\(\delta_{\mathbf 0}\).

\smallskip\noindent\textup{(i)} For \(0<z<z_c\) the Gibbs law is unique.
Covariances of bounded local observables decay exponentially with
their separation. In every finite region \(\Lambda\), for any two
legal exteriors, there is a single coupling such that
\[
 \Pr(X_v\ne Y_v)\le C(z)e^{-c(z)\operatorname{dist}_\infty(v,\Lambda^c)}
                       \qquad (v\in\Lambda).
\]
For each fixed \(0<\theta<1\) the joint laws on
\(Q_{\lfloor\theta R\rfloor}\) in \(Q_R\) therefore differ in total
variation by at most \(C(z,\theta)e^{-c(z,\theta)R}\).

\smallskip\noindent\textup{(ii)} At \(z=z_c\) there is a unique law
\(\mu_c\), invariant under every lattice symmetry. Its density is
\(\rho_c=(5-\sqrt5)/10\). The pressure per vertex is differentiable
in the three log activities at the critical triple, with gradient
\((\rho_c/3,\rho_c/3,\rho_c/3)\). For every fixed finite \(W\),
\[
 d_R(W)=\sup_{\eta,\eta'}\left\|\gamma^\eta_{Q_R}\big|_W-
             \gamma^{\eta'}_{Q_R}\big|_W\right\|_{\rm TV}
                \longrightarrow 0 .
\]
For \(\Delta_R=d_R(\{0\})\) one has
\(\limsup_{R\to\infty}R^{2/15}\Delta_R>0\).

\smallskip\noindent\textup{(iii)} For \(z>z_c\),
\[
 \mathcal G(z)=\operatorname{conv}\{\mu_0,\mu_1,\mu_2\},\qquad
 \operatorname{Ext}\mathcal G(z)=\{\mu_0,\mu_1,\mu_2\}.
\]
The three extreme laws are distinct and the mixture coefficients
are unique. Translation by \(\boldsymbol a\) sends \(\mu_j\) to
\(\mu_{j+\chi(\boldsymbol a)}\). Under \(\mu_j\) the density is \(A\)
on color \(j\) and \(B\) on each other color. In terms of the
Rogers--Ramanujan products,
\[
 M(z)=A-B=\frac{Q(x)Q(x^5)}{Q(x^3)^2}>0,\qquad Q(x)=\prod_{l\ge1}(1-x^l),
\]
where \(0<x<1\) is uniquely specified by
\[
 z=\frac1x\left(\prod_{l\ge0}
 \frac{(1-x^{5l+2})(1-x^{5l+3})}{(1-x^{5l+1})(1-x^{5l+4})}\right)^5 .
\]
The separate densities are given by~\eqref{eq:54}, and
\[
 M(z)\sim\frac3{\sqrt5}\left(\frac{z-z_c}{5\sqrt5\,z_c}\right)^{1/9}
           \qquad (z\downarrow z_c).
\]
In particular \(\{z\ge0:|\mathcal G(z)|>1\}=(z_c,\infty)\).
\end{mainthm}

In (i) the distance is to the whole complement, including holes and
common pins. For every \(0\le z_0<z_c\), Theorem~\ref{thm:10} gives
constants \(C,c,\delta>0\). Its coupling bound holds for any two
laws with the same specification provided \(0\le z_v\le z_0\) and
\(|z_v-z_w|\le\delta\) on each edge in the region. It also gives uniqueness for these fields
on the plane. At criticality Theorem~\ref{thm:box} compares translates
under one exterior. Theorem~\ref{thm:color-test} determines which
finite linear tests of occupations have oscillation \(o(R^{-2/15})\)
over all exteriors.

The geometry of disagreements also arises when the samples are
independent. For \(X\sim\mu\) and \(Y\sim\nu\) drawn independently
with \(\mu,\nu\in\mathcal G(z)\), let \(\mathcal D\) be the graph
induced by the sites where \(X\ne Y\), and \(I\) the union of its
infinite components. An edge \(xy\) of \(\mathcal D\) receives the
color of the common vertex of the triangles with corners
\(x+\{0,\mathbf e_1,\mathbf e_2\}\) and \(y+\{0,\mathbf e_1,\mathbf e_2\}\).
The reflected convention uses minus in both triangles.

\begin{mainthm}[Geometry of two independent samples]\label{thm:B}
\textup{(i)} For \(0<z<\infty\) and finite \(W\),
\[
 \|\mu_W-\nu_W\|_{\rm TV}\le\Pr(W\cap I\ne\varnothing).
\]
For either convention there is \(\epsilon_z>0\) such that from any
fixed starting site almost surely every sufficiently long simple
path of length \(m\) in \(\mathcal D\) uses each of the three contact
labels at least \(\epsilon_z m\) times. The probability of an
exception at length \(m\) decreases exponentially.

\smallskip\noindent\textup{(ii)} For every \(0<z<\infty\) there is almost
surely at most one infinite component. When present it has one end
and its ordinary convex hull is \(\mathbb R^2\). For distinct
extreme laws (which occur precisely for \(z>z_c\)) it exists almost
surely and every site belongs to it with positive probability. On
either preferred color this probability is at least \(M(z)\).

\smallskip\noindent\textup{(iii)} For every \(0<z\le z_c\), in two
independent samples from the unique law \(\mu_z\) the occupied
clusters formed in each sample by joining sites at Euclidean distance
\(\sqrt3\) are monochromatic and almost surely finite. Every infinite
simple disagreement path changes occupant color infinitely often in
each layer. Write \(\tau_z=\Pr(0\in I)\) and \(P_+(x),P_-(x)\) for
the probabilities that \(0,x\) are connected in \(\mathcal D\) at
even and odd distance, respectively. Then
\[
 \lim_{|x|\to\infty}P_+(x)=\lim_{|x|\to\infty}P_-(x)=\tau_z^2/2 .
\]
\end{mainthm}

One end means that exactly one infinite piece remains after removing
any finite set of vertices of the component. The hull assertion
concerns the entire component. At criticality write \(\tau=\tau_{z_c}\);
whether \(\tau=0\) remains open.

\subsection*{Earlier work}

Baxter's corner transfer matrix calculation gives the sublattice
densities and their difference~\cite[\S\S14.5--14.7]{BaxterBook}.
Andrews~\cite{Andrews} studied the Rogers--Ramanujan type identities
in this calculation, and Joyce~\cite{Joyce} developed the modular
theory of the resulting functions. Baxter and Pearce~\cite{Pearce}
derived exact functional equations at finite width, rederived
the partition function per site without the earlier analyticity
assumptions and calculated the interfacial tension and correlation
length. See also~\cite[\S14.8]{BaxterBook}. Peled and
Spinka~\cite[\S3.4.1]{PeledSpinka} discuss the question of
mathematical justification. Even with the periodic partition function
in hand, one must still determine which local laws an arbitrary
exterior can select.

For the square-lattice hard-core gas, Georgii and
Higuchi~\cite[Theorem~6.3]{GH} proved that there are at most two
extremal laws at any positive activity. Flipping one sublattice makes
that model attractive. On the triangular lattice such a prescription
already fails on a single face, since each edge would require exactly
one of its endpoints to be flipped. Bipartiteness also enters the
converse to the disagreement criterion of van den Berg and
Steif~\cite[Theorem~3.4]{VBS}.

The hexagonal-lattice loop \(O(n)\) model gives another route to the
same gas. In a fixed domain with vacant exterior, as \(n\to\infty\)
and \(nx^6\to z\), only loops of length six survive. Their centers
form an independent set. For finite \(n\), Duminil-Copin, Peled,
Samotij and Spinka~\cite[Theorems~1.6 and~1.7]{DCPS} prove convergence
with vacant boundary for small \(x,nx^6\), and obtain three different
limits with ground-state boundaries for large \(n,nx^6\).
Here we work directly at fixed hard-hexagon activity, including
the intermediate range.

Heilmann and Praestgaard~\cite{Heilmann} used a Peierls argument
to prove a phase transition. Jauslin and Lebowitz~\cite[Theorem~1.2]{JL}
proved crystallization at high fugacity for non-sliding systems.
For the triangular lattice, Mazel, Stuhl and
Suhov~\cite[Theorems III(i)--(ii) and 1(ii)]{Mazel} classified
\emph{all} extremal measures at sufficiently high activity. Their
shortest allowed distance \(D=\sqrt3\) excludes precisely nearest
neighbors. Since \(D/\sqrt3=1\), there is one class of \(D^2=3\)
ground states, each generating one extremal measure above an
unspecified threshold. Theorem~\ref{thm:A}\textup{(iii)} extends this classification
to every \(z>z_c\). Bai~\cite{Bai} and Ma~\cite{Ma} report explicit
high-activity contour bounds for three mutually singular laws
(for \(z\ge100\) and \(z\ge98\), respectively), with Ma relying
on Bai's certificate.

On the low-activity side, reported bounds for strong spatial
mixing on the triangular lattice include \(1.433\) and \(1.45\)
by Eriksson and Hernandez~\cite{Eriksson,Hernandez}, and \(2.57\)
and \(3.64\) from triangle recursions~\cite{Qian,Triangle}.
Eriksson~\cite[Theorem~1]{ErikssonClaw} obtains exponential strong
spatial mixing on every finite induced region with arbitrary
activities in \([0,49/10]\). That estimate uses distance to the
nearest boundary \emph{disagreement}. Our estimate uses distance
to the entire complement, even where the two exteriors agree.
None of these numerical bounds is an input to our proof.

\subsection*{From a finite row to a plane law}

How can the spectrum of a single row control probabilities in the
plane? Even a uniform spectral gap need not give a useful bound on
the partition function of a torus. In taking the trace one sums
over exponentially many row configurations, and the distance between
the observables of interest may be much smaller than the circumference.

We embed the physical transfer matrix in a commuting family on a
double cover whose real form changes at \(z_c\). A scalar term in
the finite functional identity controls the modulus on two boundary
lines. After a common factor removes the possible poles, two disk
estimates separate the normalized
eigenvalue moduli into an exponentially narrow band at one and a band
bounded away from one. Continuation from zero or infinite activity
then gives the dimension of the leading space on each interval.
To control the trace we rotate a torus with alternating row parameters
(\S\ref{sec:4}). The two parameters supply zeros on opposite sides
of a strip for the rotated matrix. This bounds the sum of high powers
of \emph{all} singular values even over a logarithmic distance.

\paragraph{From a torus to a prescribed exterior.}
Opening the torus leaves a boundary word whose probability may itself
be exponentially small. We retain the spins on all three sides of a
triangle and decompose the resulting tensor into nonnegative terms.
Eighteen reflected triangles can then be grouped into six triples
arranged on a cycle. Completing the links between neighboring triples
to six-cycles gives a contraction with exponent \(3/4\) for the
logarithm of the boundary norm, without FKG or reflection positivity.

Below the transition, separated segments of a large boundary almost
decouple. Joining the segments gives control of exceptional boundary
words. To couple entire regions in \S\ref{sec:17}, we explore inward
from the exterior, trying parallel crossings of a corridor in order.
Once a crossing succeeds, all the earlier failures lie on its exterior
side, so the two configurations can have a common filling behind it.

\paragraph{From three leading modes to three ordered phases.}
Above \(z_c\) the leading space has dimension three for all sufficiently
large circumferences divisible by three. Which local observations
distinguish its modes? We transport the three perfect rows by a
local generator. Fixing one spin in a transported vector leaves a
matrix indexed by the words on the two sides of the cut, whose
singular values give the cut weights. Two unitary factorizations of a strip of faces force
a spacing rule for these cut weights (\S\ref{sec:11}). Together with
the mean occupation this determines the separate sublattice densities.
There is also a direct way to distinguish the row laws. If they
coincided, a test on three successive rows would retain a positive
correlation at arbitrarily large separations in a mixing state.
This argument makes the construction of the extreme plane states
and the classification of periodic states independent of the density
calculation.

Only the proof of the two modular identities requires a finite
coefficient comparison, through degree~\(432\) (\S\ref{sec:13.3}).
The identities enter, among other things, the formula for \(M(z)\),
its \(1/9\) asymptotic, the preferred-color bound in
Theorem~\ref{thm:B} and the critical response estimates, including
the refinement when all three color sums vanish. The remaining finite
examples are described in \S\ref{sec:checks}.

\paragraph{Excluding interfaces.}
Could a boundary force an interface through the origin and so give
a state with infinitely many translates? Two distinct extreme laws
can be distinguished with arbitrarily small error by tests on large
boundaries. For \(z\ge z_c\) and each of two generators of \(\mathcal L\)
we find arbitrarily large boundaries on which the laws of a state
and its translate have enough overlap to preclude such a test.

Indeed, cutting a square annulus into four long strips, we see that
translating its middle boundary by \((1,1)\) adds a row on two sides
and removes one on the other two. The five-step identity permits these
changes even for a single test depending on all four sides. An entropy
bound controls the endpoint weights without any invariance assumption.
This proves periodicity without a spectral gap at \(z_c\) and completes
the classification above \(z_c\). Conditioning on rounded predictions
on the two rings gives, for each fixed displacement in \(\mathcal L\),
an \(O(R^{-1/2})\) translation error on a fixed window in a box of
radius \(R\) (\S\ref{sec:19}).

\paragraph{The critical comparison.}
It remains to see why two distinct periodic laws cannot survive at
\(z_c\). Comparing the entropy of a strip with that of successive
pairs of rows shows that a horizontal row determines the Gibbs law
(\S\ref{sec:critical-comparison}). We transport the pair law to the
midpoint of the spectral strip and join two copies of a stack of rows
at both endpoints. For any fixed finite number \(k\) of distinct
extreme laws the resulting cylinders can be distinguished by column
word frequencies. The point of the construction in
\S\ref{sec:critical-trials} is to close each cylinder without a loss
at the seam. Even a fixed multiplicative loss would obscure the
correction of order \(1/n\) at circumference \(n\).

At the unitary point \(t=2\), the Hermitian part of the logarithmic
derivative is a sum of local terms and a scalar multiple of the
identity, which allows us to localize the trial vectors according to
empirical word frequencies (\S\ref{sec:local-slope}). For the singular values of the
bulk-normalized alternating critical transfer matrix this gives
\(\liminf n\log s_k(n)\ge0\) along even circumferences. At the two
ends of the strip a functional relation and a contour integral
restrict the possible corrections to the logarithmic modulus. Along
the same sequence we prove \(n\log s_1(n)\to2\pi/15\) and
\(\limsup n\log s_2(n)\le-2\pi/15\) in~\S\ref{sec:two-ends}.
Two distinct extreme laws would force \(\liminf n\log s_2(n)\ge0\),
contradicting the second inequality.

How much influence can the boundary still exert at criticality?
Packing separated copies of a square in a larger volume and applying
the chain rule bounds the entropy cost of changing its activity
without a perimeter error. Summing over scales and using the order
parameter above \(z_c\) and the singular part of the pressure gives
the positive scaled limsup in Theorem~\ref{thm:A}\textup{(ii)} with
exponent \(2/15\). For a test giving equal total weight to the three colors,
the order parameter cancels. The translation estimate then permits
a spatial average whose expectation is controlled by the pressure.
The entropy comparison applies to any trial law invariant under
color-preserving translations. In \S\ref{sec:color-fields} it yields
a lower bound of order \(\|b\|^{15/14}\) for the pressure increment in
a zero-sum color field \(b\). A matching upper bound would follow
from the single-site estimate \(\Delta_R=O(R^{-2/15})\).

For two independent samples the distinction between finite and
infinite disagreements is particularly simple. On a finite component
we may interchange the samples, whereas on an infinite component this
symmetry can fail when the marginals differ. Disagreement connections
decay exponentially through \(z=7/4\) (\S\ref{sec:short-paths}).
At criticality the cancellation between even and odd connections
leaves existence of an infinite component undecided
(\S\ref{sec:parities}).

\clearpage
\begingroup
\tableofcontents
\endgroup
\clearpage

\contentsgroup{Finite identities and spectral estimates}

\section{Setup and the finite identities}\label{sec:1}

A pair of consecutive horizontal rows records all the exclusions
between them. In our coordinates the positive edge differences are
\(\mathbf e_1,\mathbf e_2,\mathbf e_1-\mathbf e_2\), where
\(\mathbf e_1=(1,0),\mathbf e_2=(0,1)\), and the color is \(i-j\bmod 3\).
Thus the weight \(z^k\) of a legal filling with \(k\) particles can
be distributed among successive row transfers. We shall write
\[
 z_c=(11+5\sqrt5)/2,\qquad p=\sqrt z .
\]
At \(z=0\) the law is concentrated on the empty set, so in what follows
\(z>0\).

The states of a cyclic row of length \(n\ge3\) are the independent
sets of the cycle. Let \(R A=A+1\) be the shift increasing indices by one.
Its matrix has entries \(R(A,B)=\mathbf1_{A=RB}\), so
\((R\psi)(A)=\psi(R^{-1}A)\). On laws the shift denotes pushforward.
We use \(\mathsf R\) for this same shift from \S\ref{sec:18} onward.
To estimate the spectrum we vary the two diagonal weights along a
curve on which the row matrices commute. Each eigenvalue can then be
followed as a function of the parameter, with the physical matrix
recovered at a particular point. For \(X=(r,u,v)\) on
\begin{equation}\label{eq:1}
 u+v=1+(z-1)r,\qquad uv=zr^2(1-r),
\end{equation}
let \(a=u/(zr^2), b=v/(zr^2)\) and define
\begin{equation}\label{eq:2}
 T_X(A,B)= \mathbf{1}_{A\cap B=\varnothing}
 (pr)^{|A|+|B|}a^{|A\cap RB|}b^{|B\cap RA|}.
\end{equation}
All algebraic identities will first be used at generic points and
extended by continuity at removable singularities. At \(X=(1,0,z)\)
this is the physical row matrix \(H_n\), with the older row indexed
by \(A\). Each end of a transfer contributes half a site weight.
The square of \(H_n\) has strictly positive entries by the empty
intermediate row. Interchanging \(u,v\) transposes \(T_X\).

\subsection{Commutation}\label{sec:1.1}

Commutation follows by comparing the sums over the middle row for
each pair of outer rows. For a second point \(X'=(s,u',v')\) we
denote the analogues of \(a,b\) by \(c,d\). In \(T_X T_{X'}\)
each column nonempty in the outer rows has type \(A,C,D\) according
as the occupied sites are upper only, lower only, or both. Between consecutive
such columns \(i,j\) with \(k\) empty columns in between, the middle
row is a hard-core path with activity \(w=zrs\) and endpoint multipliers
\(L_i,R_j\), as follows.
\[
\begin{array}{c|ccc}
 &A&C&D\\ \hline
 L&b&c&bc\\
 R&a&d&ad\\
 L'&d&a&da\\
 R'&c&b&cb
\end{array}
\]
The primed rows apply to the reversed product. With both multipliers
on the unique site if \(k=1\), the path sums are
\[
 F_0=1,\quad F_1(L,R)=1+wLR,\quad F_2(L,R)=1+w(L+R),
 \qquad F_k=F_{k-1}+wF_{k-2}\quad(k\ge3).
\]
Indeed one can propagate the unweighted interior by the two-state
path matrix with characteristic polynomial \(x^2-x-w\).

For \(k\ge1\) the ratios of the unprimed to the primed path sums are
the entries of
\begin{equation}\label{eq:3}
 \begin{pmatrix}s/r&1&h\\1&r/s&(r/s)h\\
 (s/r)/h&1/h&1\end{pmatrix},\qquad
 h=\frac{1+wabd}{1+wbcd}.
\end{equation}
The table follows from
\(a+b=[1+(z-1)r]/(zr^2),\ ab=(1-r)/(zr^2)\)
and the same formulas with \(s,c,d\). For example, the \(AA\)
numerators for \(k=1,2\) are \((r+s-rs)/r\) and
\((r+s+(z-1)rs)/r\) respectively. For \(AD\) the two ratios agree by
\[
 (1+w(b+ad))(1+wbcd)=(1+w(d+bc))(1+wabd).
\]
Interchanging \(a,b\) and \(c,d\) gives the calculation for \(CD\)
with the aid of
\[
 s(1+wacd)(1+wbcd)=r(1+wabc)(1+wabd).
\]
The incoming entries for \(D\) follow by reversing left and right
(interchanging \(a,b\) and \(c,d\) in the outgoing entries).
Alternatively all nine entries follow by substitution in \(F_1,F_2\)
and the recurrence. The only allowed \(k=0\) entries are \(AC,CA\),
for which the table is still valid. Table~\eqref{eq:3} has entry
\(g_i h_j/h_i\) with \(g=(s/r,r/s,1)\) and
\((h_A,h_C,h_D)=(s/r,1,h)\). The \(h\)'s telescope around the cycle,
and the \(g\)'s cancel the ratio of the outer weights. With both rows
empty the cyclic one-dimensional sum depends only on \(w\). This proves
commutation. In particular the family commutes with its adjoints
and has a common orthonormal eigenbasis.

\subsection{A five-step identity}\label{sec:1.2}

We derive the finite functional relation of Baxter and
Pearce~\cite{Pearce} in the normalization of~\eqref{eq:2}
(compare~\cite[(14.8.1)]{BaxterBook}). The identity term in
\eqref{eq:4} will control the two boundary lines in~\S\ref{sec:3}.

The map
\[
 \tau X=(b,zrb^2,1+(z-1)b-zrb^2)
\]
has inverse obtained by interchanging \(u,v\) before and after the map.
These claims follow from~\eqref{eq:1}, or from intersecting the cubic with
the line of constant \(v/r\) and then interchanging the two roots
\(u,v\) at the new abscissa. With \(X_\pm=\tau^{\pm1}X\) we have
\(r_-=a,\ r_+=b\), and the two diagonal multipliers at \(X_-,X_+\)
are respectively \((\alpha,r),(r,\beta)\) with
\[
 \alpha=\frac{1/a-r}{1-r},\qquad
 \beta=\frac{1/b-r}{1-r},\qquad
 \alpha\beta=-\frac r{1-r}.
\]
We claim
\begin{equation}\label{eq:4}
 T_{X_-}T_{X_+}=(1-1/r)^n I+r^{-n}T_X .
\end{equation}
In the same gap decomposition the new parameters are
\(w=(1-r)/r^2\), \(L=(r,r,r^2)\) and \(R=(\alpha,\beta,\alpha\beta)\).
The two roots of \(x^2=x+w\) are \(\lambda=1/r,\ \lambda_-=1-1/r\).
For a single left type \(A\) or \(C\) and \(k\ge1\) the path sum is
\(\lambda^k[r+(1-r)R_j]\), by its first two values.
The bracket is \(1/a,1/b,0\) for \(j=A,C,D\), respectively.
Thus mixed single and double types give zero. With single types
only, each incoming bracket cancels the extra \(a\) or \(b\) in
the respective outer weight \(pa\) or \(pb\), leaving
\(\lambda^n(pr)^{|A|+|C|}\) before accounting for zero gaps.
A zero gap of type \(AC\) or \(CA\) restores \(b\) or \(a\),
respectively, as required in~\eqref{eq:2}. With only double types,
\(k\ge1\) and \(F_k(r^2,\alpha\beta)=(1-r)\lambda_-^{k-1}\).
The outer weight \(w\) at a double type makes this \(\lambda_-^{k+1}\).
Finally the sum with no occupied outer site is
\(\lambda^n+\lambda_-^n\), the trace of the path matrix to power \(n\).
This proves~\eqref{eq:4} including its scalar term.

For \(Y_X=T_X/(r-1)^n\), the relation \((a-1)(b-1)=1-1/r\) gives
\begin{equation}\label{eq:5}
                  Y_{X_-}Y_{X_+}=I+Y_X .
\end{equation}
This normalization retains the scalar term at finite circumference.

\section{The parameter plane}\label{sec:2}

To exploit the finite identity we want the five points of an orbit
to be equally spaced in a complex coordinate. In that coordinate
the same identity will bound eigenvalues on parallel lines. Which
of these lines are equivalent under translation by a period depends
on the side of \(z_c\) on which we work.
For \(z\ne z_c\) the double cover in~\eqref{eq:1} has discriminant
\[
 D(r)=(u-v)^2=(1+(z-1)r)^2-4zr^2(1-r),\qquad
 \operatorname{disc}_r D=16z^3(z^2-11z-1).
\]
There are no nonnegative roots, by
\(D(r)=(1-r-zr)^2+4zr(1-r)^2\).
Let \(r_0\) be the leftmost real root and put
\[
 C=\int_0^1\frac{dr}{\sqrt{D(r)}},\quad
 I_0=\int_{-\infty}^{r_0}\frac{dr}{\sqrt{-D(r)}},\qquad
 L=2I_0/C .
\]
The integral of \(dt=dr/[C(u-v)]\) from the point at infinity
\(O\) identifies the curve with a complex torus. We record the
details of the periods to avoid choosing the wrong real form.

On the smooth compact double cover the differential has no zeros
or poles, as the local coordinates at a finite branch point and at
infinity are \(\sqrt{r-r_j}\) and \(1/\sqrt r\), respectively.
Its local primitives give a flat metric without cone points.
The universal cover develops isometrically onto the plane. Indeed
straight segments lift for arbitrary length by completeness of the
lifted metric (the base is compact), so the developing map is a
covering of the plane and is one-to-one. Deck transformations are
translations, forming a lattice by compactness. Conjugation acts
as \(t\mapsto\bar t\) and the sheet interchange as \(t\mapsto-t\).

The map \(\tau\) preserves the differential, by differentiating
\(b=v/(zr^2)\) using~\eqref{eq:1}, which gives
\(db/(2zrb^2-1-(z-1)b)=dr/(u-v)\). Hence it is a translation.
In order its orbit of \(O\) is
\[
 O,\quad P=(0,1,0),\quad B=(1,0,z),\quad
 A=(1,z,0),\quad Q=(0,0,1),\quad O .
\]
For instance \(b\sim1\) at \(P\) and \(b\) has a double pole at
\(Q\). On the real oval through \(O\) these points, in order of
increasing \(t\), are \(O,B,Q,P,A,O\). Thus the spacing is one
fifth the real period, which equals 1 between \(B,Q\) by definition
of \(C\). The real period is 5 and \(\tau\) adds \(-2\).
Along the imaginary axis \(r\) runs from negative infinity to \(r_0\)
and back on the opposite sheet, giving the least purely imaginary
period \(iL\). Stability of the lattice under conjugation now leaves
only the rectangular lattice \(\langle 5,iL\rangle\) or its extension
by \((5+iL)/2\). In the former case the conjugation-fixed set has
two components, in the latter one (inspect \(2i\operatorname{Im}t\)
modulo the periods). The two cases thus apply for \(z>z_c\) and
\(0<z<z_c\), respectively, by the number of real roots of \(D\).

Both real forms thus admit the coordinate \(t\) on the plane with
imaginary period \(iL\). Every joint eigenvalue \(y(t)\) of \(Y\) satisfies
\begin{equation}\label{eq:6}
 y(t-2)y(t+2)=1+y(t),\qquad
 y(-\bar t)=\overline{y(t)},\qquad y(t+5)=y(t+iL)=y(t).
\end{equation}
Its only possible poles occur at translates of \(1,-1\) by the
full lattice, of order at most \(n\). It vanishes to order at least
\(n\) at \(0\). Indeed, at \(P,Q\) one of \(a,b\) can have pole
order two, absorbed by the two end weights of each corresponding
pair, which are disjoint for that orientation. At \(O\), \(r\)
has pole order two and \(a,b\) vanish to order one. If \(m\) columns
are occupied in a nonzero entry of~\eqref{eq:2} and \(j\) pairs of occupied
columns are adjacent then \(j\ge 2m-n\). The pole of \(T_X\) has
order at most \(2m-j\le n\), while \((r-1)^n\) has pole order \(2n\).
At \(t=2\), \(Y(2)=(-1)^n\) times a row shift. At \(t=1\) the
coefficient of \((t-1)^{-n}\) in \(Y(t)\) is \(H_n/(-Cz)^n\).

\subsection{Product coordinates and endpoint estimates}\label{sec:2.1}

Let \(\omega=iL\) for \(z>z_c\) and \(\omega=(5+iL)/2\)
for \(0<z<z_c\). With \(Q_0=\exp(2\pi i\omega/5)\), put
\[
 \vartheta(t)=\sin(\pi t/5)\prod_{k\ge1}
 (1-Q_0^k e^{2\pi it/5})(1-Q_0^k e^{-2\pi it/5}),
                    \qquad F=\vartheta(2)/\vartheta(1).
\]
The product converges normally on compact sets and gives simple
zeros precisely on \(\langle 5,\omega\rangle\). It is odd, real
on the real axis, positive on \((0,5)\), and changes sign
under translation by 5. Under translation by \(\omega\) its
multiplier is \(-\exp(-\pi i\omega/5-2\pi it/5)\), by shifting
indices. Matching zeros and poles and evaluating at 1 or 2
gives
\[
 r(t)=-F^{-1}\frac{\vartheta(t-2)\vartheta(t+2)}{\vartheta(t)^2},
 \qquad
 1-r(t)=F\frac{\vartheta(t-1)\vartheta(t+1)}{\vartheta(t)^2}.
\]
Indeed the quotients of the two sides are holomorphic and
nonvanishing on a compact torus. Substitution in
\(r(t)^2r(t-2)r(t+2)=(1-r(t))/z\) and differentiation of \(r\)
at 2 yield
\begin{equation}\label{eq:7}
     z=F^5,\qquad C=-r'(2)=
                F^{-1}\frac{\vartheta'(0)\vartheta(1)}
                                {\vartheta(2)^2}.
\end{equation}

In particular \(L\) has a finite upper bound on either interval
\(0<z\le z_0<z_c\) or \(z\ge z_1>z_c\). Indeed \(L\to\infty\)
would give \(Q_0\to0\), hence \(F\to2\cos(\pi/5)\) and
\(z\to z_c\). Also \(L\to0\) both for \(z\to0\) and for
\(z\to\infty\), since \(F\) stays bounded above and bounded
away from zero for \(L\) bounded away from zero. The integrals
defining \(L\) are continuous off \(z_c\), by the substitution
\(r=r_0-s^2\) at the simple left root and local domination by
\(C'/(1+s^2)\) after that substitution. At \(z_c\) the double
root is \((1-\sqrt5)/2\) and the remaining root lies to its
right, by direct substitution and the product of roots. The
integral \(I_0\) diverges on approach from either side. On
any compact interval strictly left of the double root the
integrand converges to its limiting value there, which has a
nonintegrable simple inverse-distance singularity at the double
root. Meanwhile \(C\) has a finite positive limit. Hence
\(L\to\infty\) at \(z_c\).

To study the other end of each interval it is convenient to use
the real parameter \(\xi=e^{-2\pi/L}\) and write
\[
 (\sigma,k)=
 \begin{cases}
    (\xi,1)& z>z_c,\\
    (-\sqrt{\xi},2)&0<z<z_c .
 \end{cases}
\]
For \(|s|<1\) define
\[
 \begin{aligned}
 Q(s)&=\prod_{j\ge1}(1-s^j),\\
 U(s)&=\prod_{j\ge1,\ j\bmod5\in\{0,2,3\}}(1-s^j),\qquad
 V(s)=\prod_{j\ge1,\ j\bmod5\in\{0,1,4\}}(1-s^j),\\
 P(w;s)&=(1-w)\prod_{j\ge1}(1-s^j w)(1-s^j/w)\qquad(w\ne0).
 \end{aligned}
\]
In product formulas through~\S\ref{sec:3} write \(Q_d=Q(\sigma^d)\) for positive \(d\) and
similarly for \(U,V\), dropping the subscript 1. Thus
\(UV=Q Q_5\). These \(U,V\) are \(Q\) times the two
Rogers--Ramanujan products of~\cite[(24)--(25)]{Assis}, respectively.

A convenient rescaling of \(\vartheta\) is
\[
             \Theta(t)=\xi^{k t^2/10-t/2}P(\xi^t;\sigma^5).
\]
Indeed the zeros coincide with those of \(\vartheta\)
in both cases. The multiplier for translation by 5 is \(-1\)
by \(P(sw;s)=-P(w;s)/w\) and \(\xi^5=(\sigma^5)^k\).
The multiplier for translation by \(iL\) is
\(-\exp(k\pi L/5-2k\pi it/5)\), also that of \(\vartheta\)
since \(iL=2\omega-5\) in the second case. Their ratio is
constant on the common rectangular cover. We have
\(\Theta'(0)=(-\log\xi)Q_5^2\), and the remaining values
in~\eqref{eq:7} are given by
\[
\begin{array}{c|cc}
 & \Theta(1)&\Theta(2)\\ \hline
 z>z_c &\xi^{-2/5}V/Q_5 &\xi^{-3/5}U/Q_5\\
 z<z_c &\xi^{-3/10}U/Q_5 &\xi^{-1/5}V/Q_5 .
\end{array}
\]
For instance when \(\sigma<0\) we have \(\xi=\sigma^2\),
so the arguments in \(P\) at 1 and 2 select residues
\(\pm2,\pm4\bmod5\). Consequently
\[
 \begin{array}{c|cc}
     & z & Cz/((-\log\xi)Q_5^3)\\ \hline
 z>z_c & U^5/(\sigma V^5) & U^2/V^3\\
 z<z_c & -\sigma V^5/U^5 & \xi^{1/2} V^2/U^3 .
 \end{array}
\]
In particular \(Cz\sim\log z\) at infinity. The signed parameter
\(\sigma\) runs once through \((0,1)\) above \(z_c\) and
\((-1,0)\) below. Continuity and the endpoint limits give
surjectivity, and the displayed formulas recover \(z\) uniquely
from \(\sigma\) on each interval.

\section{A spectral separation uniform in circumference}\label{sec:3}

The physical matrix is recovered from a pole of the commuting
family. A common normalization of its eigenvalues will separate
the modes that persist over many rows from those that decay.
Counting the former is only a first step towards counting phases,
since we still have to see which modes can be detected locally.

\begin{theorem}\label{thm:1}
There is a positive continuous scale \(K=K(z)\)
off \(z_c\) such that, for sufficiently large \(n\), the following
hold. In the upper interval require \(3\mid n\). The constants
\(c>0,\ q<1\) and the starting width can be taken uniformly on
either of the intervals in~\S\ref{sec:2.1}.
\begin{itemize}
\item Below \(z_c\) exactly one eigenvalue of \(H_n/K^n\) has modulus
  \(1+O(e^{-cn})\). It is the positive Perron eigenvalue.
\item Above \(z_c\) exactly three do, one in each row translation
  sector \(1,\exp(2\pi i/3),\exp(-2\pi i/3)\).
\item Every other eigenvalue has modulus at most \(q\).
\end{itemize}
\end{theorem}

Here and below, counts are with multiplicity. In particular the theorem
is about all row sectors, including sectors invisible to a constant
boundary vector.

\subsection{The bounded strips}\label{sec:3.1}

Let \(\rho=\operatorname{Re}t\) and denote by \(M_0,M_1\) the maxima
of \(|y|\) on \(\rho=0,5/2\), respectively. The maximum modulus
principle on the pole-free strips \(|\rho|\le1/2,\ |\rho-5/2|\le1/2\)
and~\eqref{eq:6} give
\[
 M_0^2\le1+M_1,\qquad M_1^2\le1+M_0.
\]
Indeed on the boundary \(\rho=2\),
\(|y(2+is)|^2=1+y(is)\), and on \(\rho=1/2\),
\(|y(1/2+is)|^2=1+y(5/2+is)\). Thus on both closed strips
\(|y|\le\varphi=(1+\sqrt5)/2\). Moreover on every smaller closed
strip about 0,
\begin{equation}\label{eq:8}
                         |y(t)|\le C_1 e^{-c_1 n}.
\end{equation}
Under a conformal map of the open strip to the disk sending \(0\)
to \(0\), the part of the smaller strip with
\(|\operatorname{Im} t|\le L/2\) stays in a compact subdisk since
\(L\) is bounded above. Schwarz's lemma to order \(n\) and periodicity
give the estimate. In the lower interval the
extra period gives~\eqref{eq:8} also about \(5/2\).

\subsection{The scale}\label{sec:3.2}

The bulk growth of the physical eigenvalues with the circumference
obscures the separation we seek. Since the possible poles have a common upper bound on their orders
for all the eigenvalues, a single harmonic
correction to their logarithms will remove this growth. On the strip
\(S=\{1/2<\rho<2\}\) with imaginary period \(iL\), let \(G(t)\) be
the sum of the positive Dirichlet Green functions
with logarithmic singularities \(-\log|t-t_j|\) at
\[
 t_1=1,\qquad t_2=3/2+iL/2\quad\text{(the second only below \(z_c\))}.
\]
For a source at \(a+ib\) this amounts to summing over its imaginary
translates the ordinary infinite-strip Green function
\(\log |(w-\overline{w_j})/(w-w_j)|\) with
\(w=\exp(i\pi(t-1/2)/(3/2))\) and \(w_j\) its value at the source.
This converges locally away from sources by geometric decay. On every
closed interior substrip \(G\) has a strictly positive lower bound
uniformly for bounded \(L\), by retaining a nearest translate of
the first source. We define
\begin{equation}\label{eq:9}
 g=\lim_{t\to1}\{G(t)+\log|t-1|\},\qquad K=Cz e^g.
\end{equation}
There is a holomorphic \(f\) on the unwrapped strip \(S\) with
\[
             |f|=|y|\exp(-nG),\qquad |f|\le\varphi .
\]
Indeed, exponentiating \(-nG\) with its harmonic conjugate gives
the desired factor. Each
singularity has integral multiplicity and becomes a zero cancelling
a possible pole of \(y\). The modulus is periodic and its bound
follows from the two boundary bounds. At \(1\) the value of
\(|f|\) is the corresponding eigenvalue modulus of \(H_n/K^n\).

To compute the scale explicitly put
\[
 [t]_3=\xi^{t^2/6-t/2}P(\xi^t;\xi^3),\qquad
 \mathcal B(t)=\frac{[t-1]_3}{[t]_3}
 \begin{cases}
 1 & z>z_c,\\[2pt]
 \displaystyle\frac{[t-3/2-iL/2]_3}{[t+1/2-iL/2]_3}
                                  & z<z_c .
 \end{cases}
\]
The bracket is odd, is antiperiodic under translation by 3
and has multiplier \(-\exp(\pi L/3-2\pi i t/3)\) for \(iL\).
Each ratio uses a zero and its mirror in the left edge, with
real period 3 for the ratio. Thus \(\mathcal B\) has the
prescribed simple zeros, no poles on the closed strip,
periodic modulus and unit modulus on both edges. The maximum
principle applied to \(\log|\mathcal B|+G\), with removable
singularities filled, gives \(|\mathcal B|=e^{-G}\).
In particular one may take \(f=y\mathcal B^n\).

Now \(e^g=1/|\mathcal B'(1)|\). The first factor contributes
\[
            \frac{[1]_3}{[0]'_3}
         =\xi^{-1/3}\frac{Q(\xi)}{(-\log\xi)Q(\xi^3)^3}.
\]
For \(z<z_c\) the remaining factor in \(e^g\) is
\[
 \begin{aligned}
 \left|\frac{[3/2-iL/2]_3}{[1/2-iL/2]_3}\right|
 &=\xi^{-1/6}
 \prod_{j\ge0}\frac{(1-\sigma^{6j+3})^2}
 {(1-\sigma^{6j+1})(1-\sigma^{6j+5})}\\
 &=\xi^{-1/6}\frac{Q_3^3 Q_2}{Q_6^3 Q}.
 \end{aligned}
\]
Here \(\xi^{iL/2}=-1\). Combining with~\S\ref{sec:2.1} gives the two
pressure products, in the normalization of~\cite[(26)--(29)]{Assis},
\[
 K=
 \begin{cases}
 \displaystyle \xi^{-1/3}\frac{U^3 Q_5^2}{V^2 Q_3^3}
                                       & z>z_c,\\[5pt]
 \displaystyle \frac{V^2 Q_5^3 Q_2^2 Q_3^3}{U^3 Q_6^6 Q}
                                       & z<z_c .
 \end{cases}
\]
Since the products tend to 1 as \(\sigma\to0\), this proves
\begin{equation}\label{eq:10}
                   K\longrightarrow1\quad(z\downarrow0),
 \qquad K/z^{1/3}\longrightarrow1\quad(z\uparrow\infty).
\end{equation}

\subsection{Excluding intermediate eigenvalues}\label{sec:3.3}

To exclude intermediate eigenvalues we need an estimate that also
controls the interior line used for the generator in~\S\ref{sec:9}.
Let \(L_0\) bound \(L\) from above on the chosen parameter interval and let
\[
 \mathcal K=\{9/16\le \rho\le31/16,\ |\operatorname{Im}t|\le L_0/2+1\}.
\]
For an individual eigenvalue suppose first that \(|f(a)|\ge1/2\)
somewhere in \(\mathcal K\). Although \(f\) may have zeros, the
area integral of \(\log(\varphi/|f|)\) over \(\mathcal K\) is bounded
by a constant depending just on \(L_0\). Indeed write
\[
 \begin{aligned}
 h(t)&=\exp(2\pi i(t-1/2)/3),&
 \psi_a(t)&=\frac{h(t)-h(a)}{h(t)-\overline{h(a)}},\\[3pt]
 R_0&=\max_{a,t\in\mathcal K}|\psi_a(t)|<1,&
 J_0&=\max_{a,t\in\mathcal K}|\psi'_a(t)|^{-2}<\infty.
 \end{aligned}
\]
The map \(\psi_a\) sends \(S\) onto the unit disk and \(a\) to zero.
In the disk the nonnegative superharmonic function
\(\log(\varphi/|f\circ\psi_a^{-1}|)\) has circular means about
zero at most \(\log(2\varphi)\). Integrating up to radius \(R_0\)
and changing variables gives the area bound
\(\pi J_0 R_0^2\log(2\varphi)\).

The second averaging takes place on the disk of radius \(1/16\)
about \(9/4+is\), for any \(|s|\le L/2\). At \(w\) in that disk,
\eqref{eq:6} gives
\[
 y(w)y(w-4)=1+y(w-2),\qquad
 |y(w-4)|=|y(4-\bar w)|.
\]
Now \(|y(w-2)|\le\varphi\) and \(u=4-\bar w\) belongs to
\(\mathcal K\), with \(27/16\le\operatorname{Re} u\le29/16\). On this last substrip
\(G(u)\ge g_0>0\) uniformly, by the nearest-source bound in
\S\ref{sec:3.2}. Thus almost everywhere on the disk
\[
 \log|y(w)|\le
 \log((1+\varphi)/\varphi)-ng_0+\log(\varphi/|f(u)|).
\]
Taking the area mean bounds \(\log|y(9/4+is)|\) from above
by \(-ng_0+\log((1+\varphi)/\varphi)
+256 J_0 R_0^2\log(2\varphi)\).
Reflection gives the same bound at \(11/4+is\).
Hence \(|y|\) is exponentially small everywhere in
\(9/4\le \rho\le11/4\), by periodicity and the maximum principle.
Together with~\eqref{eq:8} this gives
\[
 \sup_{\{|\rho|\le1/4\}\,\cup\,\{|\rho-5/2|\le1/4\}} |y(t)|
                                    \le \epsilon_n=C_2 e^{-c_2n}.
\]
In particular this implication holds on the upper interval,
where the center \(5/2\) lacks an imposed zero.

For all sufficiently large \(n\) we have \(\epsilon_n<1/2\), so
by~\eqref{eq:6} the boundary values of \(|f|^2\) on \(S\) belong to
\([1-\epsilon_n,1+\epsilon_n]\). Also \(y\) has no zeros
within distance \(1/4\) of either boundary. In fact~\eqref{eq:6}
centered near 0 or \(5/2\) has nonzero right side and neither
factor on the left has a pole there. Thus any zero of the
pole-removed \(f\) in \(S\), even one due to a deficient
pole order, can be translated by an imaginary period into
\(\mathcal K\). In the presence of such a zero \(b\), Schwarz's
lemma applied to \(f/\sqrt{1+\epsilon_n}\) in the coordinate \(\psi_b\)
gives \(|f(t)|\le R_0\sqrt{1+\epsilon_n}\) on \(\mathcal K\).
In the absence of zeros the maximum and minimum principles for the
periodic modulus give
\begin{equation}\label{eq:11}
                 1-\epsilon_n\le|f(t)|^2\le1+\epsilon_n
                               \quad(t\in S).
\end{equation}

If there was no point \(a\) with \(|f(a)|\ge1/2\) in \(\mathcal K\),
the small bound there already holds. Consequently for any
\(q\) strictly between \(\max(R_0,1/2)\) and 1, and all sufficiently
large widths uniformly in the indicated parameter interval,
each eigenvalue satisfies either~\eqref{eq:11} or
\[
                 |f(t)|\le q\quad(9/16\le \rho\le31/16).
\]
Here we used periodicity of the modulus once more.
The two alternatives are separated already at \(t=1\).
Continuity of the multiset of physical eigenvalues in each
translation sector and continuity of \(K\) make their counts
constant on each connected parameter interval in~\S\ref{sec:2.1}.

At \(z\downarrow0\), \(H_n\) tends to the rank-one projection
onto the empty row. At \(z\uparrow\infty\) with \(3\mid n\),
\(H_n/z^{n/3}\) tends to a three-cycle on the three perfect rows
and zero elsewhere. Indeed no three consecutive columns in a
compatible pair can all be occupied. Equality at \(2n/3\) occupied
columns requires pairs of occupied columns separated by one vacant
column, and the forbidden diagonal fixes their orientation. The three
row translations give exactly the stated sectors. This and~\eqref{eq:10}
prove Theorem~\ref{thm:1}. In the upper interval the phases of the three
eigenvalues also agree exactly with their limiting phases. To see
this note \(H_n^*=R^{-1} H_n\) for the shift convention
\((R\psi)(A)=\psi(R^{-1}A)\). This follows by comparing the two forbidden
overlaps. In each sector it fixes the argument modulo \(\pi\), and
the leading eigenvalue in that sector cannot pass through zero.\qed

\section{Counting the small eigenvalues on both intervals}\label{sec:4}

A gap by itself loses a factor exponential in the circumference
when taking traces. Rotating an alternating product, with the two
parameters differing by \emph{half the real period}, removes that
loss. In this section \(z>0,\ z\ne z_c\) is fixed.

\begin{theorem}\label{thm:2}
For all \(m,n\ge3\), with constants depending on \(z\),
\begin{equation}\label{eq:12}
 \sum_j |\lambda_j(H_n)/K^n|^{3m}
       \ \le\  \exp(C_5 m+C_5 n e^{-c_5 m}).
\end{equation}
In particular, subject to the circumference condition of Theorem~\ref{thm:1},
the sum over the eigenvalues outside the leading space to power
\(h\) is at most \(C_6 n^{C_6}q^h\) for \(h\ge C_6\log n\)
and large \(n\), possibly enlarging \(q<1\). Use \(m\) a sufficiently
large multiple of \(\log n\) rounded up and apply Theorem~\ref{thm:1} to the
remaining powers. The same estimate holds with the Perron eigenvalue
as denominator by slightly enlarging \(q\).
\end{theorem}

\subsection{Unequal parameters}\label{sec:4.1}

After rotation, two successive rows of the original product become
neighboring columns with different parameters. We therefore need a
version of~\eqref{eq:5} in which the parameter can vary from column
to column. For the trace estimate it will suffice to control matrix
norms, so simultaneous diagonalization is unnecessary here.

To distribute each site weight between the incident edges, we
introduce meromorphic functions \(e(t),d(t)=e(-t)\) satisfying
\begin{equation}\label{eq:13}
 e(t)d(t)=p r(t),\qquad
 e(t+2)/e(t)=c_0/r(t),\qquad d(t+2)/d(t)=r(t+2)/c_0.
\end{equation}
Their poles at the lattice of periods and their zeros at \(2,-2\),
respectively, modulo that lattice are simple. Explicitly,
\[
 e(t)=k_0\vartheta(t-2)/\vartheta(t),\qquad
             k_0^2=-p/F,\qquad c_0=-1/F .
\]
These give~\eqref{eq:13} by~\S\ref{sec:2.1}.
The possible common imaginary phase in \(e,d\) cancels under
conjugation of any product of an even number of these factors.

To the edge \(i\) from \(i\) to \(i+1\) we assign the argument
\(t_i=t+\delta_i\), where \(\delta_i\in\{0,5/2\}\) and the indices
are cyclic. A subscript denotes evaluation at \(t_i\). Each diagonal
uses only the argument \(t_i\) of its own edge, while a site receives
contributions from both incident edges. Thus in the analogue
of~\eqref{eq:2} the top and bottom site factors and the two diagonal
factors are, respectively,
\[
 x_i=e_i d_{i-1},\qquad y_i=d_i e_{i-1},\qquad
 a_i=r(t_i+2),\quad b_i=r(t_i-2).
\]
Thus \(a_i\) multiplies a top particle at \(i+1\) paired with
a bottom particle at \(i\), and \(b_i\) multiplies the opposite pair.
Let \(\mathcal T(t)\) be the resulting matrix and
\(\mathcal Y(t)=\mathcal T(t)/\prod_i(r_i-1)\).
The reciprocal multipliers of \(e,d\) give \(\mathcal Y\) imaginary
period \(iL\). Since \(e,d\) have period 5 and
\(-\delta_i=\delta_i\bmod 5\), we have
\(\mathcal Y(-\bar t)=\mathcal Y(t)^*\).
Each local edge factor is one of
\[
                  1,\quad e_i,\quad d_i,\quad
                  a_i d_i^2,\quad b_i e_i^2
\]
on allowed faces. Each has at worst a simple pole at \(t_i=0\)
modulo periods, as is immediate by cancellation in~\eqref{eq:13} or the
theta quotients. Consequently after division by \(r_i-1\)
each has at least a simple zero there, and possible simple poles
only at \(t_i=\pm1\).

We claim
\begin{equation}\label{eq:14}
              \mathcal Y(t+2)\mathcal Y(t-2)=I+\mathcal Y(t).
\end{equation}
In the gap decomposition of \(\mathcal T(t+2)\mathcal
T(t-2)\) the middle activity at \(l\) is now
\(w_l=(1-r_l)/(r_l r_{l-1})\), by~\eqref{eq:13}. The two outer site factors
relative to \(x_l,y_l\) are \(a_{l-1}/r_l,b_{l-1}/r_l\),
respectively. For a nonempty gap from \(i\) to \(j\), the left and right endpoint
multipliers of~\S\ref{sec:1.2} are evaluated on edges \(i\) and
\(j-1\), respectively. For a single type
at \(i\) the sum over a nonempty gap is
\[
 \left(\prod_{l=i+1}^{j-1}1/r_l\right)
 \big[r_{j-1}+(1-r_{j-1})R_j\big].
\]
Indeed the successive ratios of prefix partition sums with the
left multiplier, before inserting the right multiplier, are
\(1/r_l\), by \(1+w_l r_{l-1}=1/r_l\). The bracket gives
\(1/a_{j-1},1/b_{j-1},0\) as before. For a double-to-double gap
the sum is
\[
 (1-r_i)\prod_{l=i+1}^{j-2}(1-1/r_l).
\]
To see the cancellation, let \(P_l\) be the prefix without the right multiplier,
\(P_i=1,\ P_{i+1}=1+w_{i+1}r_i^2\).
The gap ending at \(j\) is \(P_{j-2}-P_{j-3}/r_{j-2}\)
for \(j\ge i+3\), so the recurrence
\(P_l=P_{l-1}+w_lP_{l-2}\) gives the product, starting with
the one-site gap \(1-r_i\) and two-site gap
\((1-r_i)(1-1/r_{i+1})\).
The double outer site factor at \(j\) is
\((1-r_{j-1})/(r_j r_{j-1})\). Thus all double types give
\(\prod_l(1-1/r_l)\) after telescoping. For no outer sites
the cyclic path matrix product has eigenvalue
\(\prod_l 1/r_l\) by the same prefix ratios, and second eigenvalue
\(\prod_l(1-1/r_l)\) by its determinant \(\prod_l(-w_l)\).
Together with the zero gaps as in~\S\ref{sec:1.2} this proves~\eqref{eq:14}.

\subsection{A trace in the other direction}\label{sec:4.2}

Suppose the \(2m\) columns have offsets \(0\) and \(5/2\), \(m\) of
each. On the two center lines the products in~\eqref{eq:14} are an operator
times its adjoint or the reverse. Applying the maximum principle
to each scalar matrix coefficient between unit vectors gives
the bounds of~\S\ref{sec:3.1} in operator norm for \(\mathcal Y\). On each
center line the matrix vanishes to order at least \(m\) at a
point of that line, respectively \(0,5/2\), by the local zeros. Thus
the Schwarz estimate holds at both lines, and the two boundary norms on \(S\) are
at most \(1+C e^{-cm}\). Removing the possible poles yields
\begin{equation}\label{eq:15}
 \|\mathcal Y(t)\|\le(1+C e^{-cm})
               \exp\!\left(mG(t)+mG(5/2-\bar t)\right) \qquad(t\in S).
\end{equation}

Indeed the poles of the second group are the reflections of
the first in the middle line of \(S\), since the full pole
set is invariant under \(t\mapsto-\bar t\).

Let \(t=5/4+is\). The parameter \(-\bar t\) is \(t+5/2\)
modulo the full lattice. Interchanging the coordinate indices on
the torus of sizes \(n,2m\) turns
\(\operatorname{tr}((Y(t)Y(t)^*)^m)\) into
\(\operatorname{tr}\mathcal Y(t)^n\), with alternating offsets.
Indeed each original vertex gets the product
\(p^2 r_i r_{i-1}=x_i y_i\), and the two diagonal orientations
are preserved by interchanging axes. The denominators also agree.
On this line \(5/2-\bar t=t\). The dimension of the rotated matrix is at most
\(2^{2m}\). By~\eqref{eq:15} and normality in the original direction,
\begin{equation}\label{eq:16}
                 \sum_j |f_j(5/4+is)|^{2m}
                   \le 2^{2m}\exp(C n e^{-cm}) .
\end{equation}

To return to \(t=1\) we apply the subharmonic bound for
\(\log |f_j|\) between \(\rho=1/2\) and \(\rho=5/4\). The right boundary has
harmonic measure of total mass \(2/3\), by linear interpolation.
If \(\nu\) is that boundary's harmonic measure normalized to a
probability, Jensen's inequality gives
\[
            |f_j(1)|^{3m}\le \varphi^m
                      \int |f_j(5/4+is)|^{2m}\,d\nu(s).
\]
For example this bound follows directly from the disk mean inequality
after mapping the substrip to a disk, with \(\log(|f_j|+\epsilon)\)
and then \(\epsilon\downarrow0\). Summation and~\eqref{eq:16} now give~\eqref{eq:12}.\qed

\contentsgroup{Uniqueness below the transition}
\section{Triangles with all boundary spins retained}\label{sec:5}

The trace estimate controls a partition sum in which opposite sides
have been identified. For an arbitrary exterior we need to know how
large a contribution can come from a given set of boundary words.
A triangle admits a useful comparison here, since its three sides can
be matched to reflected copies while retaining every boundary spin.

In~\S\S\ref{sec:5}--\ref{sec:8} fix \(0<z<z_c\). We normalize \emph{each unit
triangle} by \(K^{-1/2}\), give a triangle with \(k\) occupied
vertices weight \(z^{k/6}\) times this normalization for \(k\le1\),
and give it zero weight otherwise. In the plane six triangles
contribute at a vertex. For an equilateral lattice triangle of side
\(l\) with axes along the bonds, let \(F_l\) be the tensor of sums
over its interior, indexed by the words along the three sides.
Corner spins are copied to both incident sides, with inconsistent
values given weight zero. Let \(D_l=\|F_l\|_2\) be the Euclidean
norm over all boundary words and \(F_l(E)\) the tensor with the
indicator of an event \(E\) inserted.

\begin{lemma}\label{thm:3}
For some finite \(b,C>0\), \(D_l\le C l^b\).
Moreover if \(E\) concerns only the central triangle left after
cutting off strips of thickness \(\lceil A\log(l+2)\rceil\)
along all three sides, then
\begin{equation}\label{eq:17}
              \|F_l(E)\|_2\ \le\ C l^b
                     \mathbb P_{3l,3l}(E)^{1/72},
\end{equation}
where the probability is on the ordinary torus with both coordinate
periods \(3l\). Here \(A\) is a sufficiently large constant. The
event is placed in a specified one of the 18 triangles of side \(l\)
on this torus. No symmetry of \(E\) is required.
\end{lemma}

\begin{proof}
To compare the boundary norm with a probability on the torus, we
shall decompose the tensor into products of functions of the three
sides. The normalized partition sum \(Z\) on this torus is
\(1+O(e^{-c l})\) by~\eqref{eq:12} and Theorem~\ref{thm:1}, since it is
\(\operatorname{tr}(H_{3l}/K^{3l})^{3l}\). The constants may change
at each use. For \(h=\lceil A\log(l+2)\rceil\) and \(l>3h\)
the inner triangle has side \(l-3h\). Its surrounding frame splits
into three parallelograms of sides \(l-3h,h\) and corner pieces
of total boundary length \(O(h)\). Indeed, the endpoints of each
inner side can be extended to the outer side by \(h\) steps parallel
to one of the other sides.
In barycentric lattice coordinates \((i,j,k)\) with sum \(l\),
the strip adjoining \(i=h\) has \(0\le i\le h,\ j,k\ge h\).
Extending at constant \(j\) uses \(h\le j\le l-2h\).
Cyclic permutation gives the other two choices. At the corner
\(i=j=0\) the remaining piece is \(0\le j\le h,\ 0\le i\le 2h-j\),
with the cut along \(i=h\) shown below.

\par\smallskip\noindent
\begin{minipage}[c]{.43\linewidth}
\centering\small
\setlength{\unitlength}{1pt}%
\begin{picture}(170,90)
  \put(15,20){\line(1,0){128}}
  \qbezier(15,20)(31,47.71)(47,75.42)
  \put(47,75.42){\line(1,0){64}}
  \qbezier(111,75.42)(127,47.71)(143,20)
  \qbezier(79,20)(95,47.71)(111,75.42)
  \put(79,84){\makebox(0,0){\(C_1\)}}
  \put(141,51){\makebox(0,0){\(C_2\)}}
  \put(82,50){\makebox(0,0){\(C_3\)}}
  \put(15,10){\makebox(0,0){\(0\)}}
  \put(79,10){\makebox(0,0){\(h\)}}
  \put(143,10){\makebox(0,0){\(2h\)}}
  \put(161,10){\makebox(0,0){\(i\)}}
  \put(16,50){\makebox(0,0){\(i=0\)}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.54\linewidth}
\small
The words on \(C_1\) (\(j=h\)) and \(C_2\) (\(i+j=2h\))
are the short ends of the two adjoining strips. The word
on \(C_3\) (\(i=h\)) separates the rhombus from the small
triangle. Each cut has \(h+1\) spins. The two outer portions
on \(i=0\) and \(j=0\) have lengths \(h\) and \(2h\).
\end{minipage}
\par\smallskip\noindent
Each unit triangle belongs to one piece, with shared vertices
identified. Conditioning on the words along all cuts of length
\(O(h)\) and on the outer portions omitted from the three large
parallelograms leaves only \(\exp(O(h))\) choices for these data.

We need two elementary bounds for these tensors.
\begin{itemize}
\item The normalized weight of each corner piece with fixed boundary
  is at most \(\exp(O(h))\). To prove this, slice each convex
  lattice polygon into consecutive lattice rows.
  Each row endpoint and each top and bottom site costs at most a
  fixed factor. Each parallel-sided portion propagates with norm
  at most \(C K^w\) per step for a row of length \(w\), by padding
  the two rows with a vacant site and using~\eqref{eq:2} at \(t=1\)
  and Theorem~\ref{thm:1}. Rows with a change of length by a bounded amount
  use the union of the two intervals, padding vacant sites outside
  each interval. The number of unit triangles between these rows is
  \(2w+O(1)\), cancelling the bulk factor. This gives the bound
  in \(O(h)\) steps, including the norms of the end vectors.
  The finitely many polygon shapes can be split into convex pieces
  at additional cost \(\exp(O(h))\).
\item For a long parallelogram with its two short ends fixed, the
  matrix \(M\) from inner long side to outer long side satisfies
  \(\|M\|_{\rm HS}\le\exp(O(h))\). In fact, drop the end restrictions
  and embed the rows of length \(w+1\), \(w=l-3h\), into the cycle
  of length \(w+2\) by one empty site. Up to \(\exp(O(h))\) for
  boundary weights and the two extra columns, the entries are
  dominated by the corresponding submatrix of
  \((H_{w+2}/K^{w+2})^h\) or its transpose. Along the open long
  sides the noncorner weights are the half weights in \(H\), so
  this comparison costs nothing per unit length there.
  The Hilbert--Schmidt norm is bounded by~\eqref{eq:12} and Theorem~\ref{thm:1}
  for the chosen \(h\).
\end{itemize}

Consequently the tensor for the event can be written as a sum
of nonnegative simple tensors of unit factors
\begin{equation}\label{eq:18}
         F_l(E)=\sum_\alpha w_\alpha
              v_{\alpha 1}\otimes v_{\alpha 2}\otimes v_{\alpha 3},
        \qquad \sum_\alpha w_\alpha=B\le e^{C h}D_{l-3h}.
\end{equation}
For fixed cut words and inner boundary, the three side vectors
are columns of the long matrices extended by the prescribed outer
end words. Once their norms are absorbed into the weights,
Cauchy--Schwarz bounds the sum over the inner boundary by the inner
tensor norm times the product of the three Hilbert--Schmidt norms.
This gives~\eqref{eq:18} even with the corner consistency restrictions,
since zero terms may be omitted.

Reflections carry the triangle and its event to the whole \(3l\)
torus. To see that these copies agree along the sides, observe that
the coarse lattice vertices of coordinates
\((al,bl)\) have three labels \(a-b\bmod3\), and matching the
three vertex labels fixes the map of each triangle. Shared sides
are therefore the same tensor index on both sides, with the same
ordering by vertex labels. The dual graph has 9 up and 9 down
triangles, and every edge joins unlike types. There are no parallel
edges. For \(B>0\) let the triangles carry independent indices
with probabilities \(w_\alpha/B\), and write
\[
 W(\alpha,\beta)=\prod_{i=1}^3\langle v_{\alpha i},v_{\beta i}\rangle
 \in[0,1],\qquad
 \mathbb E W=\|F_l(E)\|_2^2/B^2.
\]
The partition sum with all events imposed is \(B^{18}\) times
the expectation of the product of the matching inner products.
We can add factors in \([0,1]\) to get a lower bound. In coarse
coordinates the up triangle labeled \((a,b)\) has vertices
\((a,b),(a+1,b),(a,b+1)\). Its partner is the down triangle in the
same unit parallelogram, and its down neighbors have labels
\((a,b),(a-1,b),(a,b-1)\) modulo three. Grouping each type by \(a\)
gives six triples arranged on a cycle. An up index \(b\) is adjacent
to \(\{b,b-1\}\) in one neighboring down triple and to \(\{b\}\) in
the other. Adding the missing link makes these two patterns agree.
Replacing each individual inner product by \(W\) and including
the extra factors can only decrease the product. The same kernel
now joins each up triple to either neighboring down triple, namely
\[
        K_3(\boldsymbol\alpha,\boldsymbol\beta)
           =\prod_{b\bmod3} W(\alpha_b,\beta_b) W(\alpha_b,\beta_{b-1}).
\]
With the product law on triples, both kernels act on the respective
probability spaces. Following the six links around the cycle thus
expresses the completed expectation as
\[
 \operatorname{tr}\big((K_3K_3^*)^3\big)
 \ge \|K_3\|_{\rm op}^6
 \ge \langle 1,K_3 1\rangle^6 .
\]
The adjoint accounts for traversing alternate links backwards.
The six factors in \(K_3\) themselves form a cycle, so by symmetry
of \(W\) we have
\(\langle 1,K_3 1\rangle=\operatorname{tr}(W^6)
\ge\langle 1,W1\rangle^6=(\mathbb E W)^6\).
The partition sum with all events is therefore at least
\(B^{18}(\mathbb E W)^{36}\).
The same partition sum is at most \(Z\mathbb P_{3l,3l}(E)\).
Thus
\begin{equation}\label{eq:19}
            \|F_l(E)\|_2^{72}
               \le Z\mathbb P_{3l,3l}(E)\, B^{54}.
\end{equation}
For the unrestricted tensor this gives
\(\log D_l\le(3/4)\log D_{l-3h}+O(\log(l+2))\).
Induction proves the polynomial bound, and substituting it into
\eqref{eq:19} proves~\eqref{eq:17}. The finitely many scales with
\(l\le3h\) are absorbed in the constants, since a legal filling
of one triangle extends to the torus by vacancies.
\end{proof}

\section{The plane limit and translation-invariant states}\label{sec:6}

The triangle estimate transfers small probabilities on a torus to
bounds that survive a change of boundary condition. We first apply
it to deviations of spatial averages. This will identify the torus
limit among translation-invariant states, leaving the behavior at a
prescribed site for the next two sections.

Throughout~\S\S\ref{sec:6}--\ref{sec:8} the activity is fixed in
\(0<z<z_c\). Total variation is the supremum over events. The square
\(Q_r=[-r,r]^2\) in lattice coordinates has boundary \(\partial Q_r\)
consisting of the sites of maximum coordinate norm \(r\).

\subsection{Separation on the torus and in its limit}\label{sec:6.1}

There is a plane limit \(\nu\) of the coordinate square tori. For
sets of sites in \(Q_r\) separated by a coordinate line with a gap
of \(d\) coordinate levels, the joint law under \(\nu\) differs from
the product of its marginals by at most
\begin{equation}\label{eq:20}
                         C(r+2)^b e^{-c d}
\end{equation}
in total variation. The constants need not be those of Lemma~\ref{thm:3}.
This bound applies also when one of the sets is a union of pieces
on its side of the gap.

To prove it, put \(P=H_n/\lambda_{\max}(H_n)\), and let
\(\Pi=v v^{\mathsf T}\) be the Perron projection, \(v>0\) of
unit length. Theorem~\ref{thm:2} gives
\(\|P^d-\Pi\|_{\rm HS}\le C n^b e^{-cd}\)
for \(d\ge C'\log n\). For a periodic string of \(N\) rows
with \(N\) comparable to \(n\), the normalization
\(\operatorname{tr}P^N\) differs from 1 by an exponentially small
quantity. When the kernel on a gap of \(d\) steps is replaced by
\(\Pi\), the sum of absolute changes of the unnormalized weights of
all observed row strings is at most
\[
   \sum_{a,b}|(P^d-\Pi)_{ab}|(P^{N-d})_{ba}
   \le \|P^d-\Pi\|_{\rm HS}\|P^{N-d}\|_{\rm HS}.
\]
Here the unobserved rows in the gap are summed first. If the
complementary length is macroscopic the last norm is bounded.
For a short observed string, first include enough neighboring
rows to span, say, a quarter of the shorter period. Both the
enlarged string and its complementary gap then have macroscopic
length. After replacing the gap, marginalize the extra rows,
which cannot increase total variation. After one replacement
the remaining product across a second gap has rank-one end data
with norm at most 1, so the same estimate applies. With two gaps
replaced the intervening strings are independent, each distributed
by the stationary row chain with probabilities \(v_a^2\) and
transition \(P_{ab}v_b/v_a\). The direction with coordinates
interchanged uses the same graph.

For the local convergence assertion, doubling one period while
keeping the other fixed changes the law in a central box of side
at most half the shorter period by \(O(e^{-c n})\) in total
variation. In both cases replace the long complementary gap by
\(\Pi\). Double alternately and sum the bounds. The limit is
independent of the starting period since we can change comparable
periods one at a time to match, by the same argument.
Thus the local law on each such box differs from that on the plane
by \(O(e^{-c n})\). This gives~\eqref{eq:20} using periods of size at least
\(8(r+2)\), with an enlarged polynomial to cover small \(d\).
The limit is translation invariant. To check DLR, fix the region,
its nearest exterior layer and the finite support of an exterior
test. For large periods they embed together in the torus, where
the DLR identity for this test holds. It passes to the local limit
and then to all exterior events by the monotone class theorem.

For \emph{bounded functions on fixed finite supports} one also has
exponential covariance decay without the polynomial in their
location. In the stationary row chain the centered transition
has operator norm at most \(q<1\) in \(L^2(v^2)\), by the diagonal
conjugation to \(P\). Conditioning on the two ends of the separating
gap bounds the covariance by \(q^d\) times the product of the
standard deviations. The bound passes to the plane in either coordinate.
In particular any two fixed local functions have exponentially
decaying correlation under relative translation, since graph
distance and maximum coordinate distance are comparable.

\subsection{Local averages}\label{sec:6.2}

For any fixed bounded real local observable \(g\) and fixed
\(\epsilon>0\), an average over the translates centered in a
coordinate square of side proportional to \(l\), placed well inside
a triangle of side \(l\), differs from \(\nu(g)\) by more than
\(\epsilon\) on the \(3l\) torus with probability at most
\(C e^{-c l}\). Here and below the constants for this assertion
can depend on the square proportion, \(g,\epsilon,z\).

For details, it suffices by a union bound to control vertical
segments one at a time. The preceding comparison replaces the
law of the necessary rows by the stationary chain with exponentially
small error. By dividing a segment into finitely many residue classes
we can ensure that the fixed row windows of \(g\) within a class
are disjoint. The average in each class is therefore an average
of observations on successive blocks of a stationary Markov chain. Conditioning on the last row of one block and
the first of the next gives a centered \(L^2\) transition norm
of at most \(q\) for the chain of blocks. Windows can be padded to full blocks.
The mean differs from \(\nu(g)\) by an exponentially small amount.

Here is an elementary concentration bound for the chain just used.
For a centered observation \(g_0\) bounded by \(M\), let \(D\)
be multiplication by \(\exp(tg_0/2)\) and \(U\) the transition.
Relative to the constants and their orthogonal complement, for
small \(|t|\) the norms of the four blocks of \(DUD\) are bounded
entrywise by the respective entries of
\[
 \begin{pmatrix}1+C t^2&C|t|\\ C|t|&q+C|t|\end{pmatrix}.
\]
This follows by Taylor expansion, using centering for the top left.
The norm of this numerical matrix is at most \(1+C' t^2\) since
\(q<1\). Bounding the moment generating function on \(k\) blocks by
\(\|D1\|_2^2\|DUD\|^{k-1}\), and using small fixed \(t\) of either
sign, proves exponential concentration. All constants are uniform
in the row length.

\begin{lemma}\label{thm:4}
The only translation-invariant DLR state is \(\nu\).
\end{lemma}

\begin{proof}
Suppose another such state \(\mu\) has a different
expectation of \(g\). In a fixed small central square in each large
up-triangle of side \(l\), consider the event that its translate
average differs from \(\nu(g)\) by more than half this discrepancy.
By boundedness and translation invariance its probability under
\(\mu\) is at least some \(\delta>0\). By~\eqref{eq:17} and the preceding
estimate, its restricted triangle tensor has norm at most \(e^{-c l}\)
for large \(l\).

A parallelogram of side \(Nl\) is tiled by \(2N^2\) such triangles,
half up. With the exterior fixed, the normalized weight of the event
that the deviation occurs in \(k\) specified up-triangles is bounded by
\[
                   e^{O(Nl)} (C l^b)^{2N^2}e^{-c l k}.
\]
Indeed, in the sum over boundary words there is one variable per
shared edge. Cauchy--Schwarz applies to the product of all up-tensors
and the product of all down-tensors, since the corner copies impose
exactly the matching constraints. Exterior indices
and the change between triangle and site weights cost only
\(\exp(O(Nl))\). For a lower bound on the unrestricted normalized
weight, erasing the seam rows and columns of a coordinate torus of
side \(Nl\), and if necessary one further layer, costs at most
\(1+z\) per vertex erased. The resulting lower bound \(e^{-O(Nl)}\)
is uniform in the exterior, since the sites adjacent to it are empty
and the change of normalization involves only boundary sites.

With \(l\) sufficiently large and fixed, we may now let \(N\to\infty\).
Even allowing a factor \(2^{N^2}\), the probability of at least
\(\delta N^2/2\) such events tends to zero. This contradicts their
expected count.
\end{proof}

We need the following consequence for \emph{averages of expectations}.
For a fixed local function \(g\), let \(g\circ\tau_v\) denote its
translate to \(v\). As the side of a square \(V\) tends to infinity,
\[
 \sup_{\xi\ {\rm DLR\ in}\ V}
 \left|\frac{1}{|V|}\sum_{v\in V}\xi(g\circ\tau_v)-\nu(g)\right|
 \longrightarrow 0 .
\]
There is no restriction on the law outside \(V\). If the assertion
failed, the averages of translates of a sequence of offending laws
over the corresponding squares would have a subsequential limit
on cylinder events by compactness. Translating the average by a fixed vector
changes only a vanishing fraction of its terms. Likewise, for any
fixed finite region, all but a vanishing fraction of the translates
satisfy its DLR equation. The limit is therefore translation invariant
and DLR, hence equals \(\nu\) by Lemma~\ref{thm:4}, a contradiction.
The same proof works for rectangles with both sides tending to infinity.
It gives no control at a prescribed site.

\section{Joining separated boundary segments}\label{sec:7}

We give the quantitative consequence of Lemma~\ref{thm:4} needed for
arbitrary DLR states. A connector will be revealed in blocks.
It is important to distinguish information \emph{on average over
positions} from information at an endpoint chosen by a boundary.

For distributions on binary strings use \(W(P,Q)\) for the minimum
expected Hamming distance in a coupling. We use natural logarithms
for Shannon entropy \(H\), relative entropy \(D(P\|Q)\), and mutual
information \(I\). All uses below involve finite alphabets.
We recall the elementary estimates used in the argument.
The chain rule for \(D\) follows by factoring joint probabilities
into conditional probabilities. Summing over a coordinate decreases
\(D\) by convexity of \(x\log x\). Consequently
\(\|P-Q\|_{\rm TV}^2\le D(P\|Q)/2\), by grouping the event
\(\{P>Q\}\) and its complement and using the second derivative
\(1/[x(1-x)]\ge4\) of binary relative entropy in its first
argument. If a variable of alphabet size \(M\) can be coupled
to another with error \(d\), its conditional entropy given the
other is at most \(h_2(d)+d\log M\), by recording the error
indicator, where \(h_2\) is binary entropy. Total variation error
\(d\) is attained by coupling the common mass first.

\subsection{Average cost on a row}\label{sec:7.1}

Let \(V\) be a \(k\)-by-\(k\) coordinate square with row words
\(X_1,\ldots,X_k\). Let \(B\) be its external neighbor layer.
For \(\nu\), write \(P_j\) for the row marginal and \(P_j^B\)
for the conditional marginal. Then
\begin{equation}\label{eq:21}
                 \frac1{k^2}\sum_j
                   \mathbb E_\nu W(P_j^B,P_j)\longrightarrow0.
\end{equation}

For \(d=\lceil A\log k\rceil\) with \(A\) sufficiently large,
the bound in~\eqref{eq:20} for separation \(d\) in the square is at
most \(k^{-10}\). Within any residue class \(J\) of row indices
modulo \(d\), the sum of the row entropies then exceeds the entropy
of the joint law by \(o(1)\), uniformly in the class.
Indeed the difference is the sum of mutual informations between
each row and its predecessors. Given the predecessors, maximally
couple the next row \(X_j\) to a copy \(X'_j\) with its unconditional
marginal. The copy is independent of the predecessors and the mean
probability of disagreement is at most \(k^{-10}\) by~\eqref{eq:20}.
Thus \(H(X_j)=H(X'_j\mid\text{predecessors})\) is at most
\(H(X_j\mid\text{predecessors})+H(X'_j\mid X_j)\), giving the
bound \(h_2(k^{-10})+k^{-10}k\log2\) on each mutual information.
Conditional subadditivity now gives
\[
 \sum_{j\in J} I(X_j;B)\le I((X_j)_{j\in J};B)+o(1)
                       \le H(B)+o(1)=O(k).
\]
In particular the mean \(I(X_j;B)\) is \(O(\log k)\).

On a single row retain successive blocks of length
\(b_k=\lceil\sqrt k\rceil\) (possibly a shorter last block)
separated by gaps of \(d\) sites. The total length omitted is
\(o(k)\). The same estimate in the other direction shows that
the relative entropy of the retained marginal with respect to the
product of its block marginals is \(o(1)\). For the conditional
law given \(B\), the expected relative entropy to that same
product is at most \(I(X_j;B)+o(1)\), by the chain rule.
For any law \(P\) on \(s\) blocks of length at most \(b_k\) and
any product law \(Q\), couple successively, each time using the
conditional next block of \(P\) and the fixed next marginal of \(Q\).
The expected Hamming cost is at most
\(b_k\sqrt{sD(P\|Q)/2}\) by Cauchy--Schwarz and the preceding
variation estimate. Coupling the two laws through the common product
and charging full cost for omitted sites gives~\eqref{eq:21} on
averaging over the row and \(B\), since
\(b_k\sqrt{(k/b_k+1)O(\log k)}=o(k)\).

Now let \(P,Q\) be \emph{any two laws satisfying DLR inside} a
coordinate rectangle of length \(M\) and width comparable to \(M\),
with arbitrary and possibly different exteriors. Let \(P_j,Q_j\)
denote corresponding row marginals along its length. Uniformly as
\(M\to\infty\) at any fixed positive aspect ratio,
\begin{equation}\label{eq:22}
                 \sum_j W(P_j,Q_j)=o(M^2).
\end{equation}
In a tiling by squares of side \(k\) separated by a one-site grid,
we leave a margin at the edges. Conditional on their complement
the squares are independent and their row marginals are given by the
\emph{same functions of \(B\)} as in~\eqref{eq:21}. For a given row
we can therefore couple separately in its squares through the
unconditional \(P_j\) of~\eqref{eq:21} at the appropriate row offset,
after coupling the complements arbitrarily. The coupling may depend
on the row. The omitted fraction costs \(O(1/k+k/M)\), and averaging
also over the \((k+1)^2\) placements of the grid counts each eligible
lower corner once. For fixed \(k\)
the cost \(\sum_j W(P_j^B,P_j)\) is a bounded local function of
the layer \(B\). Under each of the two laws the average of its
expectations over these corners tends uniformly to its \(\nu\)-mean
by the consequence of Lemma~\ref{thm:4} just proved.
After division by \((k+1)^2\), letting \(M\to\infty\) first and
then \(k\to\infty\) gives~\eqref{eq:22} in both coordinate directions
by~\eqref{eq:21}.

\subsection{A uniform comparison along a path}\label{sec:7.2}

We use two geometries.
\begin{itemize}
\item On the four sides of \(\partial Q_s\) keep the straight portions
  obtained by trimming \(R\) steps at both ends of each side,
  where \(s\ge 3R\). Call the retained sites \(B\). The remaining
  four corners are to be joined by paths between the retained ends,
  within distance \(R/4\) of the original sides.
\item With no prescribed sites use the whole boundary of \(Q_s\), set
  \(R=s\), and allow the same displacement.
\end{itemize}

In the first geometry fix the entire word on \(B\) identically
in both laws. In the second take \(B=\varnothing\). Suppose
both laws satisfy the specification throughout the band of width
\(R/2\) on either side of this boundary except on \(B\).
These are the only initial pins in the band. For every \(\epsilon>0\) and all sufficiently
large \(R\), there is a common rule for revealing paths that close
the boundary, such that the two laws \(P',Q'\) of the record
(locations and spins) satisfy
\begin{equation}\label{eq:23}
 P'\left\{\log\frac{dP'}{dQ'}>\epsilon R\right\}
                \le e^{-c_\epsilon R},\qquad
                1-\|P'-Q'\|_{\rm TV}\ge \tfrac12 e^{-\epsilon R}.
\end{equation}
Constants are independent of \(s\) and the particular laws and
pins. A rule may depend on the two laws. It must make the same
choice for matching histories and inspect only revealed spins.

Here are the details. For a deterministic set of sites away from
any noncommon pins or edge of the band, the admissible marginal
words have common support. They are exactly the independent words
compatible with immediately adjacent pins. Indeed any such word
can be installed by emptying its unpinned neighbors. For words
differing by insertion of one permitted particle, the ratio of
their probabilities is between \(z(1+z)^{-6}\) and \(z\), by
emptying at most six neighbors, then inserting the particle.
This argument still holds after any common observations. Deleting
the difference first and then inserting shows that the two log
probabilities are Lipschitz in Hamming distance with a fixed
constant \(C_z\). In particular for any such word laws \(P_0,Q_0\)
\begin{equation}\label{eq:24}
 D(P_0\|Q_0)\le D(P_0\|Q_0)+D(Q_0\|P_0)
    \le 2 C_z W(P_0,Q_0),
\end{equation}
by evaluating the difference of expectations of the log ratio in
an optimal coupling. The absolute log ratio of a word of length
\(l\) is at most \(2C_z l\), using the common support and
normalization.

We first choose a small \(\eta>0\), then a large integer \(M\)
which will remain fixed. On each missing straight run we reserve
\(O(M)\) sites near corners and ends. The rest consists of intervals
of \(M\) steps and a remainder which we also reserve. The path stays
on the original line on the reserved parts and at the endpoints of
each full interval. Within an interval the first and last
\(g=\lfloor\eta M\rfloor\) steps serve as margins. They allow the
middle section to run parallel to the original line at any offset
of magnitude at most \(\lfloor g/2\rfloor\), with transverse steps
and straight segments along the original line joining it to the
endpoints. We process the intervals in a prescribed order, counting
previously revealed endpoints only once. The central rectangle
of possible middle segments is free of all previous observations
and their neighbors if we reserve at least \(2M\) at turns
and shorten the middle by one site at each end when necessary. The paths are simple, meet consecutive
ones only at their ends, and the completed polygon separates
the inner and outer parts of the band. This follows also by
deforming the original sides inside their disjoint interval
rectangles, leaving the turns fixed. No lattice edge crosses
the polygon since all its edges are lattice edges.

At the current common history, the conditional laws are DLR in
the unused rectangle. By~\eqref{eq:22} some offset has middle-segment
cost \(o(M)\), uniformly for fixed \(\eta\). A minimizing offset,
with ties resolved by a fixed rule, depends only on the two laws
computed from the common past. In particular the choice precedes
any observation of the candidate spins. Once the middle words are
coupled at that offset, the remaining sites of the interval can be
filled at additional cost \(O(\eta M+1)\). By~\eqref{eq:24} the conditional
relative entropy of this step is \(o(M)+O(\eta M+1)\).
The runs total at most \(8R\) steps, with only \(O(M)\)
additional cost from reserved parts. Thus by taking \(\eta\) small
and subsequently \(M\) large we can bound the sum of the conditional
means of the log ratios by \(\epsilon R/2\) for large \(R\). Each step has
absolute log ratio \(O(M)\), and there are \(O(R/M+1)\)
steps. The centered increments have exponential moments bounded
by \(\exp(C t^2M^2)\) for \(|t|\le c/M\) by Taylor expansion.
The chain rule writes the record log ratio as the sum of these
step log ratios, since the next location is fixed by the past.
Iterating the conditional moment bounds gives a tail at most
\(\exp(-t\epsilon R/2+C't^2MR)\) for \(R\ge M\).
Taking \(t>0\) with \(tM<\min(c,\epsilon/(4C'))\) proves
the first part of~\eqref{eq:23}. On the complementary
event the common mass is at least \(e^{-\epsilon R}\) times
its \(P'\)-mass. This proves the second part.

For either law the event of any particular attainable record is
exactly the cylinder event specifying the recorded spins. Indeed
these values reproduce each successive choice of location, including
the decision to stop. Thus a matching record leaves the same
conditional law in any enclosed region governed by the finite
specification with the same remaining boundary data. This argument
uses a rule run on a single configuration. The joint exploration
in~\S\ref{sec:17.3} requires a separate marginal argument.

\section{From straight gaps to arbitrary Gibbs boundaries}\label{sec:8}

Even a very small effect of a typical boundary under \(\nu\) leaves
open the possibility that another Gibbs state concentrates on the
exceptional words. We shall show that such a state would have to
select successively rarer events on larger squares, at a rate
incompatible with the likelihood comparison.

\begin{theorem}\label{thm:5}
For every \(0\le z<z_c\) there is a unique DLR
state on the plane. Its local correlations decay exponentially.
\end{theorem}

\begin{proof}
The case \(z=0\) was treated in~\S\ref{sec:1}. For positive activity
we begin with the part of the boundary for which the straight-gap
estimate applies. Let \(B(s,R)\) denote the four retained segments
of~\S\ref{sec:7.2}.
If \(s\ge3R\) and \(U\) is any collection of spins inside
\(Q_{s-R}\), then under \(\nu\)
\begin{equation}\label{eq:25}
 \|\mathcal L(U,B)-\mathcal L(U)\otimes\mathcal L(B)\|_{\rm TV}
                   \le C(s+2)^b e^{-cR}.
\end{equation}
Indeed each of the four segments is separated from all the others
and \(U\) by a coordinate gap \(R\). Successive applications of
\eqref{eq:20} separate the segments in the joint law and in \(\mathcal L(B)\).

\paragraph{Typical effect of a closed boundary.}
Fix a local event \(A\) of positive \(\nu\)-probability and let
\[
 d(r)=\|\mathcal L_\nu(\partial Q_r\mid A)-
                          \mathcal L_\nu(\partial Q_r)\|_{\rm TV},
\]
where the notation denotes the laws of the boundary spins.
For \(A\) inside the square this is nonincreasing by the Markov
property. For \(A\) inside \(Q_{s-R-1}\) we claim
\begin{equation}\label{eq:26}
 d(s+R)\le (1-\delta)d(s-R)+
                \delta\,C_A(s+2)^b e^{-cR},
 \qquad \delta=\tfrac12 e^{-\epsilon R},
\end{equation}
for every fixed \(\epsilon>0\) and all large \(R\).

Let \(X,Y\) be the spins on \(\partial Q_{s-R}\) and
\(\partial Q_{s+R}\) respectively. Under the two laws, ordinary
and conditioned on \(A\), the distribution of \(B,Y\) given
\(X\) is the same. Given in addition the same \(B\), any two
values of \(X\) of positive conditional probability give laws of
\(Y\) at variation distance at most \(1-\delta\). Indeed, by
\eqref{eq:23} the two conditional laws admit a coupling of their path
records with probability of agreement at least \(\delta\).
For matching records the conditional exterior laws agree
because, under the single reference law \(\nu\), the finite
interior DLR kernel makes the inner data independent of the
exterior given the completed polygon. More explicitly, fix a
pair of inner words and use the same rule for that pair. If
\(H\) is a completed record including the pins \(B\), then
for either inner word \(x\) and any event \(F\) on \(Y\),
\[
 \nu(X=x,F\mid H)=\gamma_H(X=x)\,\nu(F\mid H),
\]
where \(\gamma_H\) is the finite interior kernel. Indeed the
event specifying \(H\) fixes just the polygon spins, as proved
in~\S\ref{sec:7.2}. For records of positive mass under both
conditionals one can divide by \(\gamma_H(X=x)>0\). No uniqueness
of an exterior specification is being assumed.

For completeness, a signed difference of laws on \((X,B)\)
has in each \(B\)-fiber positive and negative masses \(p_B,n_B\).
After the channel to \(Y\) at least
\(\delta\min(p_B,n_B)\) cancels, by the pairwise overlap just
proved and convexity. Summing over \(B\) gives the desired contraction,
since the original variation distance is \(d(s-R)\) and the sum of
the minima is this distance less the variation distance on \(B\) alone.
The latter is bounded by~\eqref{eq:25} divided by \(\nu(A)\). This proves
\eqref{eq:26}, even after forgetting \(B\).

For fixed \(k\) we can make the error multiplying \(\delta\)
in~\eqref{eq:26} of order \(O(r^{-k-1})\) while retaining enough
contraction to iterate. Indeed, for
\(R=\lceil D\log r\rceil\) with \(D\) sufficiently large,
\(C_A(r+2)^b e^{-cR}=O(r^{-k-1})\) uniformly for \(r/2\le s\le r\).
With \(D\) fixed, we choose \(\epsilon\) so that \(D\epsilon<1/2\).
Iteration in steps of \(2R\) from \(r/2\) to \(r\), with monotonicity
for the remainder, reduces the initial term to at most
\(\exp(-c' r^{1/2}/\log r)\), while the weighted errors sum to
\(O(r^{-k-1})\). Thus for every \(k\)
\begin{equation}\label{eq:27}
 \mathbb E_\nu |\nu(A\mid\partial Q_r)-\nu(A)|
                         =2\nu(A)d(r)=O_k(r^{-k}).
\end{equation}

\paragraph{Excluding selection of exceptional boundaries.}
Let \(\mu\) be an arbitrary DLR state. The likelihood assertion
in~\eqref{eq:23} allows us to replace an event \(E\) on \(Q_r\) with
\(\nu(E)\le e^{-a}\) by a much rarer event on a larger square while
losing little of its \(\mu\)-probability. For a large fixed \(D_1\)
let \(R=\lceil D_1a\rceil,\ s=r+3R+2\) and \(B=B(s,R)\).
Given \(B\), applying~\eqref{eq:23} to \(\mu,\nu\) with these common
pins gives, for all sufficiently large \(R\),
\begin{equation}\label{eq:28}
          \mu(E\mid B)\le e^{\epsilon R}\nu(E\mid B)
                                       +e^{-c_\epsilon R}.
\end{equation}
Indeed, at a fixed pin word let \(p(h),q(h)\) be the two
record probabilities. In both laws the conditional probability
of \(E\) for record \(h\) is the same interior kernel value
\(\gamma_h(E)\). In the sum of \(p(h)\gamma_h(E)\), the records
with \(p(h)\le e^{\epsilon R}q(h)\) contribute at most the first
term, and~\eqref{eq:23} bounds the remaining \(p\)-mass. Every admissible finite pin pattern
has positive probability under both states by emptying neighbors.
This proves~\eqref{eq:28} uniformly even for rare pin words. Let
\(E'=\{\nu(E\mid B)>e^{-a/2}\}\). Equation~\eqref{eq:25} and the
conditional-expectation formula for total variation imply
\begin{equation}\label{eq:29}
 \nu(E')\le 2C(s+2)^b e^{-cR+a/2},\qquad
 \mu(E')\ge\mu(E)-e^{\epsilon R-a/2}-e^{-c_\epsilon R} .
\end{equation}
Taking \(D_1\) large enough that \(cD_1>5\) and then \(\epsilon\)
small enough that \(\epsilon D_1<1/8\), we obtain constants
\(a_*,K_1,\eta_1>0\) such that for \(a\ge a_*+K_1\log(r+2)\),
\eqref{eq:29} gives
\begin{equation}\label{eq:30}
 \nu(E')\le e^{-2a},\qquad \mu(E')\ge\mu(E)-2e^{-\eta_1 a}.
\end{equation}
The same size condition holds with \(s,2a\) in place of \(r,a\),
increasing \(a_*\) if needed, since
\(\log(s+2)\le\log(r+2)+\log(1+C' a)\).

If some local \(A\) distinguishes \(\mu\) from \(\nu\), let
\(\Delta=|\mu(A)-\nu(A)|>0\). The event
\(E=\{|\nu(A\mid\partial Q_r)-\nu(A)|>\Delta/2\}\)
has \(\mu\)-probability at least \(\Delta/2\) by DLR, and by~\eqref{eq:27}
has \(\nu\)-probability smaller than any fixed inverse power of
\(r\) for sufficiently large \(r\). We may therefore begin the
iteration with \(a=a_*+K_1\log(r+2)\), taking \(r\) so large that
the losses in~\eqref{eq:30} sum to less than \(\Delta/4\) as \(a\)
doubles indefinitely. This gives events \(E_j\) in \(Q_{r_j}\) with
\[
 \mu(E_j)\ge\Delta/4,\qquad \nu(E_j)\le e^{-a_j},\qquad
 a_j=2^j a,\qquad r_j\le r+C''a_j .
\]
On the other hand, a full polygon at \(s=R=3r_j\) encloses
\(Q_{r_j}\), so~\eqref{eq:23} without pins gives
\(\mu(E_j)\le e^{3\epsilon' r_j-a_j}+e^{-3c_{\epsilon'} r_j}\).
For fixed \(\epsilon'>0\) with \(3\epsilon'C''<1\) the right side
vanishes as \(j\to\infty\), contradicting the positive lower bound.
Therefore \(\mu=\nu\). Correlation decay was proved in~\S\ref{sec:6.1}.
\end{proof}

\contentsgroup{The ordered states and their densities}
\section{The three leading vectors in the upper interval}\label{sec:9}

We now fix \(z>z_c\), take \(3\mid n\), and use the upper-interval
bounds of Theorem~\ref{thm:1}. We will need information about the leading
\emph{space}, not just its three eigenvalues.

\subsection{A local generator}\label{sec:9.1}

The local operator below is a hard-boson Hamiltonian of the
type studied in~\cite{Fendley}. Its role here is to make a change of
parameter local in the row, even though the row matrix is
dense on the space of independent sets.

On the binary chain let \(N_i\) be multiplication by the bit at
\(i\), \(P_i=1-N_i\), and \(X_i\) the bit flip. In terms of \(w=1/\sqrt z\)
the operator is
\begin{equation}\label{eq:31}
 \mathcal H_n(w)=\sum_i\{wP_{i-1}X_iP_{i+1}
                    +(1-w^2)N_i-N_i N_{i+2}\}.
\end{equation}
It preserves the independent-row subspace. On that subspace this
is \(z^{-1}\partial_r(T(t)R)|_{t=2}\). Since \(T(2)=R^{-1}\),
we can align the rows so that one unmatched particle costs \(pr\).
Each matched pair contributes \(v=1+(z-1)r+O(r^2)\), and
the multiplier for a distance-two pair is
\(a=(1-r)/v=1-zr+O(r^2)\). Two or more mismatches do not
contribute at first order.

On the independent-row subspace the three leading vectors of
Theorem~\ref{thm:1} are exactly the top three of~\eqref{eq:31},
separated from the rest of this spectrum by at least
\begin{equation}\label{eq:32}
                 g(w)=\frac{c}{1+|\log w|}
\end{equation}
uniformly for \(0<w\le w_0<1/\sqrt{z_c}\) and all large \(n\).
We fix \(w_0\) throughout the transport construction. Both \(c\)
and the starting width may depend on \(w_0\).
We verify the derivative assertion underlying this estimate.
For the top three, \S\ref{sec:3} gives \(|\log |f||=O(e^{-c n})\) on the
whole strip. For every eigenvalue, on \(\rho=2\)
\(\log|f|=\frac12\log(1+y(i\operatorname{Im}t))\).
The latter data and their first two derivatives are exponentially
small uniformly by~\eqref{eq:8} and Cauchy's estimate. There is a fixed
zero-free collar of \(\rho=2\) for all \(y\), by~\eqref{eq:6}.
The derivatives of \(\log|f|\) at this edge for the top three
are \(O(e^{-c n})\). For example subtract there the harmonic
extension \(\tfrac12\operatorname{Re}\log(1+y(t-2))\)
in the collar, reflect oddly across the edge, and use the disk
gradient estimate.

For every other eigenvalue, on the line \(\rho=15/8\)
we have \(|f|\le q<1\) by~\S\ref{sec:3.3}. The entire collar between
that line and \(\rho=2\) is zero-free by~\eqref{eq:6} and~\eqref{eq:8}.
After subtracting the same harmonic extension, the difference
is zero at \(\rho=2\) and at most \(-b\) at \(\rho=15/8\),
for some uniform \(b>0\). The maximum principle on the cylinder
bounds it above by \(-8b(2-\rho)\). Its outward derivative at
2 is therefore at least \(8b\), giving
\(\partial_\rho\log|f|(2)\ge c'>0\) for these eigenvalues.
The common scalar normalization of \(f\) does not affect derivative
differences. Since \(dr/dt=-C\) at 2, the corresponding gap in
\eqref{eq:31} is at least \(c''/(Cz)\), giving~\eqref{eq:32} by the estimate for \(Cz\) in~\S\ref{sec:2.1}.

To identify the action on the leading space we return to the
holomorphic normalization of~\S\ref{sec:3.2}. On the upper interval
\(\mathcal B(2)=1\) and \(\mathcal B\) is positive on \((1,2]\),
so it is convenient to write
\[
             V_n(t)=\left(\frac{\mathcal B(t)}{1-r(t)}\right)^n
                           T(t).
\]
The pole at 1 is removable. The normalized eigenvalue moduli are
\(|f|\). On the leading three-dimensional space
\begin{equation}\label{eq:33}
                 V_n(t)=R^{-1}+O(e^{-c n})
\end{equation}
for \(t\) in compact subsets of \(S\), and at \(t=2\).
Indeed the logarithmic derivative of each leading eigenvalue is
exponentially small on interior compact sets by the harmonic
gradient estimate on \(\log |f|\). The collar argument just
given controls the connection to 2. In~\eqref{eq:33} as elsewhere the
positive exponent can decrease. The full operator norm on \(S\)
is at most \(\varphi\). By the bracket multiplier in
\S\ref{sec:3.2} we have \(\mathcal B(t+iL)/\mathcal B(t)=\exp(2\pi i/3)\).

\subsection{Transport from perfect rows}\label{sec:9.2}

Two features of the gap estimate matter for quasiadiabatic
continuation~\cite{Hastings,Bachmann}. The bound used in the filter
tends to zero at the initial endpoint, and it holds only within the
legal subspace. In this section ``rapid''
means \(O_p(l^{-p})\) for every fixed \(p>0\) as an indicated
distance \(l\) tends to infinity. The following construction works
on the full binary chain, with the subspace of legal rows invariant.
Only this subspace needs a spectral gap.

There are real orthogonal operators \(U_n(w)\), commuting with
translations and reflection, which take the span of the three
perfect rows onto the three-dimensional space in~\eqref{eq:32}. They
transport local observables with rapid tails, uniformly for
\(0\le w\le w_0\). We spell out the construction, including
the finite-interval approximation we need.

For a smooth even cutoff \(\chi\) vanishing on \([-1/2,1/2]\) and
equal to one off \([-1,1]\), there is a real odd integrable function
\(\mathfrak f\) of arbitrarily fast power decay with
\(\int \mathfrak f(t)e^{iut}\,dt=i\chi(u)/u\).
Indeed, in the inverse Fourier transform the bounded sine integral
controls the \(1/u\) tail near \(t=0\), while away from zero we can
integrate by parts arbitrarily often. This filter gives the evolution
\begin{equation}\label{eq:34}
 \mathcal D_n(w)=i\int_{\mathbb R} \mathfrak f(g(w)t)
    e^{it\mathcal H_n(w)}\mathcal H_n'(w)e^{-it\mathcal H_n(w)}\,dt,
 \qquad U_n'=\mathcal D_n U_n,\quad U_n(0)=I .
\end{equation}
The generator is real skew-symmetric by oddness and reality.
For legal-row eigenvectors with eigenvalues \(E_a,E_b\) on opposite sides of the gap its
entry is \((\mathcal H_n')_{ab}/(E_b-E_a)\). Differentiating
the spectral projection in these entries verifies that the
top projection solves \(\Pi'=[\mathcal D_n,\Pi]\). We extend
\(\Pi\) by zero on the invariant orthogonal complement.
At zero, on legal rows, \eqref{eq:31} counts particles
whose next particle is at least three sites away. Equality at \(n/3\)
forces every spacing three. The top space tends to this space
for each fixed large \(n\), and~\eqref{eq:34} is integrable at zero.
This proves the transport statement.

Here are explicit locality estimates and their justification.
For a finite-interval sum of local skew generators \(\sum_Z D_Z(s)\)
write
\[
 J_p(s)=\sup_i\sum_{Z\ni i}|Z|(1+\operatorname{diam} Z)^p
                                  \|D_Z(s)\|.
\]
If \(J_p\) is integrable, conjugating an operator supported on
\(X\) and commuting it with one on a disjoint \(Y\) gives a
norm bound
\begin{equation}\label{eq:35}
 2\|A_X\|\|B_Y\|\, |X|\,(1+\operatorname{dist}(X,Y))^{-p}
                     \exp(2\int J_p).
\end{equation}
For details let \(U'=D(s)U\), \(D=\sum_Z D_Z\), and put
\(A(s)=U(s)^*A_X U(s)\), \(F(s)=[A(s),B_Y]\). Only terms
meeting \(X\) contribute to \(A'(s)\). With
\(\widetilde D_X(s)\) here denoting the conjugate by \(U\) of the sum
of those terms, Jacobi's identity gives
\[
       F'=[F,\widetilde D_X]+[A(s),[\widetilde D_X,B_Y]].
\]
The second term has norm bounded by \(2\|A_X\|\sum_{Z\cap X\ne\varnothing}
\|D_Z(s)\| C_B(Z,s)\), where \(C_B\) is the supremum of
\(\|[U(s)^*A_Z U(s),B_Y]\|\) over unit-norm \(A_Z\)
supported in \(Z\). The first term is removed by unitary conjugation. Iteration of the integral
inequality starts at \(2\|B\|\) for sets meeting \(Y\) and zero
elsewhere. Each chain of overlapping supports reaching \(Y\)
has product of the distance weights at least
\((1+\operatorname{dist}(X,Y))^p\). Summing the choices of an
intersection site at each step costs at most the factors
\(|Z|\) in \(J_p\). Ordered time integration gives the exponential.
For a bounded finite-range generator the same proof with weights
\(e^{\operatorname{diam} Z}\) gives
\(C|X|\|A_X\|\|B_Y\|e^{v|t|-\operatorname{dist}(X,Y)}\).
These arguments apply in either time direction.

For a local term at \(i\) in \(\mathcal H_n'\), let \(D_{i,\le l}\)
denote its contribution to~\eqref{eq:34} when the evolution is
restricted to the interval of radius \(l\ge2\) about \(i\). Only
whole interaction terms are retained. The error in this restriction
can be estimated by the Duhamel comparison. If the two skew generators
are \(D,E\) and \(U_D(t,s)\) denotes evolution from \(s\) to \(t\), then
for \(t\ge0\)
\[
 \begin{aligned}
 &\|U_D(t,0)^* A U_D(t,0)-U_E(t,0)^* A U_E(t,0)\|\\
 &\hspace{12mm}\le\int_0^t
   \|[D(s)-E(s), U_E(t,s)^* A U_E(t,s)]\|\,ds .
 \end{aligned}
\]
This follows by differentiating the conjugation by
\(U_E(t,s)U_D(s,0)\). In the Hamiltonian evolution only
a bounded number of omitted terms meet the truncation interval,
each at distance \(l-O(1)\) from the starting term. For
\(|t|\le l/(2v)\), the exponential bound from~\eqref{eq:35} gives error
\(O((1+l)e^{-l/2})\). For larger \(|t|\), use twice the norm
of the term. Integrating against \(|\mathfrak f(g(w)t)|\),
the error in a truncated generator term is bounded by
\[
           C_p(1+l)^{-p}(1+g(w)^{-1})^{p+2}.
\]
Indeed on the tail the factor \((2v|t|/l)^p\) is at least one,
and the filter has finite \(p\)-th absolute moment.

The local expansion of~\eqref{eq:34} consists of \(D_{i,\le2}\) and
the successive differences \(D_{i,\le l}-D_{i,\le l-1}\). We assign
each term the \emph{whole} interval of radius \(l\) as support, ending
with the full chain as soon as the interval covers the circle. At a
given radius there are at most \(2l+1\) centers per site and \(2l+1\)
sites per support. Thus the preceding estimate with decay exponent
\(p+5\) bounds every \(J_p\) of the interaction by
\(C_p(1+|\log w|)^{p+8}\), integrable uniformly in \(n\).
The symmetric assignment preserves reflection symmetry of the sum.
Moreover, each term commutes with every projector \(N_j N_{j+1}\)
onto a forbidden bond because a
flip always carries its two neighbor projectors. This remains
true upon restricting to collections of whole terms, and for
the evolutions and their inverses.

In particular, in any of these evolutions we can compute the
conjugate of a local \(A_X\) using just terms contained in
the \(l\)-neighborhood of \(X\), with error bounded by
\[
                     C_p\|A_X\|(1+|X|)^2(1+l)^{-p} .
\]
In the Duhamel comparison the omitted supports \(Z\) fall into two
classes according to \(d=\operatorname{dist}(X,Z)\).
At distance \(d\) there are at most \(2|X|\) possible closest
sites in \(Z\) on a line or circle. If \(d<l/2\), an omitted
support has diameter at least \(l/2\), so the sum of its
possible norms per closest site is at most
\(J_{p+2}(s)(1+l/2)^{-p-2}\). Here the trivial commutator bound
suffices. For \(d\ge l/2\), \eqref{eq:35} with exponent \(p+2\)
allows us to sum the interaction norms per closest site. Summation
over \(d\) and integration give the claim. A ball support
in a circle can be counted by its radius as above even if a
shorter distance is available through the other side.

All terms with fixed assigned radius agree in sufficiently
large volumes. It follows that the conjugated local observables
have norm limits on the infinite chain, uniformly in \(w\).
Here a local operator acts as identity on all factors outside
its support, and the infinite spin algebra means the norm
completion of such operators. The two conjugations by \(U_n\)
and \(U_n^*\) induce inverse maps on this algebra, as one sees
by approximating the first conjugate by a fixed local operator
before applying the second. We will use the limiting matrix
elements on the three perfect backgrounds.

The three vector sequences
\begin{equation}\label{eq:36}
                  \Omega_{p,n}=U_n(w)|p\rangle,\qquad
       |p\rangle=\mathbf{1}_{\{\text{row occupied exactly at } i=p\bmod3\}}
\end{equation}
are cycled by translation and permuted by reflection.
Here \(p\) as a phase index ranges over \(0,1,2\), distinct
from the earlier scalar \(\sqrt z\). For each fixed \(p\), correlations
of local observables in the limit of \(\Omega_{p,n}\) decay rapidly, by
truncating the two conjugates to disjoint sets in the product
state. Matrix elements between different phases of a fixed
local observable tend rapidly to zero by the same truncation.

\subsection{Cutting the transport at specified sites}\label{sec:9.3}

Changing the activity transports the background along the entire
row. At a cut, however, we need only compare that transport with
the evolution of the two sides separately. The difference of their
generators is localized near the cut, which allows us to pass to
infinite intervals without assuming that the full \(U_n\) converge
as operators on the space of background perturbations.

On an infinite interval the Hilbert space has as orthonormal basis
the binary strings differing from the given perfect row on a finite
set. For a finite set of cut sites \(D\), the terms of~\eqref{eq:34}
supported wholly inside a single component of the complement generate
an evolution \(U^{\rm sep}\) leaving the cut spins alone.
On finite chains let \(W_D=(U^{\rm sep})^*U\). For fixed \(D\) this
\emph{relative} operator converges in norm to a unitary in the infinite
spin algebra. Indeed its generator consists of the omitted terms
conjugated by \(U^{\rm sep}\).
Before conjugation the terms meeting a cut or straddling it
have summable norms with rapid tails about that cut. This follows
by counting at most \(O(l+1)\) choices of the center at radius \(l\)
per cut, using the interval supports of~\S\ref{sec:9.2}.

For a truncation distance \(l\) we retain only omitted terms of
assigned radius \(r\le l/4\). A term meeting a cut has its center
within \(r\) of the cut, so its \emph{whole} support lies within
\(2r\le l/2\). Conjugating by the separated evolution restricted to
the radius-\(l\) neighborhood of that cut therefore leaves a buffer
of at least \(l/2\) in the local approximation of~\S\ref{sec:9.2}. Its factor \((1+|X|)^2\) is summable
against the integrated term norms per cut, by the bounds on
\(J_p\) for all \(p\). Terms with \(r>l/4\) already have rapid
integrated tails before conjugation. Each term meeting several cuts
is assigned to just one of them. By unitarity the resulting
error in \(W_D\) is at most the integrated generator error,
hence at most \(|D|C_p(1+l)^{-p}\) for every \(p\).

For fixed \(D,l\) the truncated operator stabilizes as the
volume grows, proving the norm limit. When cuts are more than
\(4l\) apart the retained generators at distinct cuts have
disjoint supports and commute even at different times. The
truncated evolution then factors into the product of the
single-cut truncations with the same error bound.
These assertions apply also when one further
site is removed from an already separated interval. Truncation by
whole terms and evolutions preserves both real orthogonality and
legality.

Fix the perfect background, with its period three. At one cut
site \(j\), let \(\Xi_j=W_{\{j\}}|p\rangle\). In the separated
representation write the conditional Schmidt expansion
\begin{equation}\label{eq:37}
 \Xi_j=\sum_i d_{j,i}\ L_{j,i}\otimes|a_i\rangle\otimes R_{j,i},
 \qquad d_{j,i}>0,\quad \sum_i d_{j,i}^2=1.
\end{equation}
There is a separate singular value decomposition for each
spin \(a_i=0,1\). The vectors on each side are orthonormal
within a spin value, and real bases may be used. This expansion
is just the spectral decomposition of a positive trace-class
operator, equivalently a limit of finite singular value
decompositions. The mass \(\sum_{i:a_i=1}d_{j,i}^2\) is the
physical row occupation probability at \(j\), since separated
evolution does not touch \(j\). The lists depend continuously
in squared-sum norm on \(w\) when sorted within each spin and
padded with zeros. In fact the relative unitary is norm
continuous by the uniform truncations and integrability at
zero. For singular values one may first use convergence of
each value by the min-max characterization, then convergence
of the sum of squares.

We will use these expansions at consecutive sites. In the
representation with both \(j,j+1\) cut, the two-site vector has
the expansion
\begin{equation}\label{eq:38}
 \Xi_{\{j,j+1\}}=\sum_{i,h} m_{ih}
       L_{j,h}\otimes|b_h,a_i\rangle\otimes R_{j+1,i},
 \quad b_h=\text{spin at }j,\quad a_i=\text{spin at }j+1.
\end{equation}
Here \(i\) indexes the cut at \(j+1\) and \(h\) the cut at \(j\).
To see why the two decompositions are compatible, write \(U_D\)
for the evolution separated at \(D\). In finite volume,
\[
 W_{\{j,j+1\}}W_{\{j\}}^*=U_{\{j,j+1\}}^* U_{\{j\}} .
\]
The full evolution cancels. On the line the evolution left of
\(j\) cancels as well, so this change acts only to the right of
\(j\). Equivalently, take the norm limit of the localized
relative changes above. Starting instead at \(j+1\) gives a
change acting only to its left. We denote the resulting right
and left vectors by \(\widehat R_{j,h}\) and
\(\widehat L_{j+1,i}\).

Let \(P_L\) project onto the closed span of
\(L_{j,h}\otimes|b_h\rangle\) on sites up to \(j\), and
\(P_R\) onto that of \(|a_i\rangle\otimes R_{j+1,i}\) on
the remaining sites. Each family is orthonormal because its
spin is included. By the two changes of representation the
two-cut vector is fixed by both \(P_L\otimes I\) and
\(I\otimes P_R\). Their product projects onto the tensor
product of the two spans, proving~\eqref{eq:38}. Taking partial
inner products in turn gives
\begin{equation}\label{eq:39}
 \begin{aligned}
 m_{ih}&=d_{j,h}\langle a_i,R_{j+1,i}\mid
                         \widehat R_{j,h}\rangle\\
       &=d_{j+1,i}\langle\widehat L_{j+1,i}\mid L_{j,h},b_h\rangle .
 \end{aligned}
\end{equation}
In particular \(\sum_{i,h}|m_{ih}|^2=1\) by Parseval. No
orthogonality of the half-chain vectors across different spin
values is needed.

\section{Two unitary boundaries of the strip}\label{sec:10}

To compare the weights at the ends of a cut we need an open row
whose propagation has norm one on the edges of \(S\). The two
directions of propagation will then give complementary bounds.
The appropriate gauge is expressed in terms of \(\vartheta,F\)
of~\S\ref{sec:2.1} with \(\omega=iL\) and \(F^5=z\).

For a face with upper bits \((a,b)\) and lower bits \((c,d)\)
in left-to-right order, weights are zero when neighbors on the
square are both occupied. For the seven remaining faces use the
following weights, including a common factor
\(\beta(t)=\mathcal B(t)/(1-r(t))\) omitted from the table.
With \(\eta=(2-t)/(3/2)\) the entries are
\begin{equation}\label{eq:40}
 \begin{array}{c|c}
 \text{occupied corners}&\text{weight before multiplication by } \beta(t)\\ \hline
 \varnothing &1\\
 a\ \text{or}\ d & e=-F^{(1+\eta)/2}\vartheta(t-2)/\vartheta(t)\\
 b\ \text{or}\ c & f= F^{1-\eta/2}\vartheta(t+2)/\vartheta(t)\\
 b,c & u_0=F^{1-\eta}\vartheta(t-1)/\vartheta(t)\\
 a,d & v_0=F^\eta\vartheta(t+1)/\vartheta(t).
 \end{array}
\end{equation}
Here \(ef=\sqrt z\,r,\ u_0=a(t)f^2,\ v_0=b(t)e^2\),
with \(a(t),b(t)\) as in~\S\ref{sec:1}. Thus the full row product is exactly
\(V_n(t)\). The weights are holomorphic on a neighborhood of the
closed strip, by reflection and the cancellation at 1.

On \(\rho=2\), for fixed \(b,c\), \eqref{eq:40} is a unitary gate from
\(d\) to \(a\) on the legal alternatives. On \(\rho=1/2\), for
fixed \(a,d\), it is a unitary gate from \(c\) to \(b\).
For the first assertion the nontrivial block before scalar
normalization is \(\left(\begin{smallmatrix}1&e\\e&v_0\end{smallmatrix}\right)\).
The one-dimensional cases have entries \(f,u_0\).
On \(\rho=2\) we have \(e+\bar e v_0=0\),
\(|v_0|=1\), \(|f|=|u_0|=|1-r|\), and
\(1+|e|^2=|1-r|^2\).
On \(\rho=1/2\) the analogous relations hold after swapping
\(e,f\) and \(u_0,v_0\). These follow by conjugating the products,
using \(\vartheta(5-t)=\vartheta(t)\) and
\begin{equation}\label{eq:41}
 F^2\vartheta(1+h)\vartheta(1-h)=
   \vartheta(2+h)\vartheta(2-h)-F\vartheta(h)^2.
\end{equation}
For~\eqref{eq:41} the difference is even, has common theta multipliers
of degree two and vanishes at \(0,1,-1\). A nonzero such
function has just two zeros per parallelogram by integrating
its logarithmic derivative round the boundary (opposite sides
cancel except for the derivative of the exponential multiplier).
On the first edge \(h\) is imaginary, while the second edge
corresponds to translating \(h\) by \(5/2\). Since \(|\mathcal B|=1\) on both edges,
the identity proves unitarity. At 2 the gate is exactly
\(\mathbf{1}_{a=d}\) on admissible faces.

For a segment of \(m\) faces denote by \(T_{ac;bd}^{[m]}(t)\)
the matrix between its two strings of interior spins with
upper endpoints \(a,c\) and lower endpoints \(b,d\), respectively.
Here the endpoint letters are newly assigned. At \(\rho=2\)
the block matrix from \((\text{lower interior},d)\)
to \((a,\text{upper interior})\) with \(b,c\) fixed has norm
one as the right-to-left sweep of the first gates.
At \(\rho=1/2\) the reverse sweep has \(a,d\) fixed and includes
\(b,c\) among the variable indices. On the strip each fixed
endpoint matrix has norm at most one by the three-lines
principle. To check vertical periodicity of the moduli, under
\(t\mapsto t+iL\) the face factors \(e,f\) acquire reciprocal
unit multipliers, that of \(e\) being
\[
                    \gamma=e^{4\pi i/5} F^{-iL/3},\qquad i=i_{\rm im}=\sqrt{-1}.
\]
The double occupations have the corresponding squared
multipliers. For \(3\mid m\) the scalar \(\beta(t)^m\) is unchanged.
Only the endpoints survive, giving the segment multiplier
\(\gamma^{a-b-c+d}\).

\section{Spacing of the cut spectrum}\label{sec:11}

Moving a cut by one site changes the Schmidt expansion on both
sides of that site. The two unitary descriptions of an open row
constrain how the old and new weights can fit together. We shall
see that these constraints, combined with the imaginary period,
restrict the ratios of the weights at a single cut.

\begin{theorem}\label{thm:6}
Fix any one of the three backgrounds and any cut.
For any two positive entries of~\eqref{eq:37},
\begin{equation}\label{eq:42}
 \frac{d_{j,i}^2}{d_{j,h}^2}
    \in S_0^{\,a_i-a_h}\,(x^3)^{\mathbb Z},
 \qquad x=e^{-2\pi/L},\qquad S_0=x^{-6/5}F^{-1}.
\end{equation}
\end{theorem}

We obtain the necessary norm estimates on finite segments and pass to
the limit in the cut vectors. No limit of a corner matrix raised to a
complex power is needed.

\subsection{A matrix on pairs of cut labels}\label{sec:11.1}

The idea is to reconstruct a circle from identical intervals. A
matrix element for the whole circle then becomes a trace of a power
of one interval matrix. Varying the number of intervals will give
information on this matrix even though the cut labels are summed out.

Let \(m\to\infty\) through multiples of 3. On a circle of \(k m\)
sites we approximate~\eqref{eq:36} by separating at the sites \(j+lm\).
The single-cut \(W\)'s truncated to radius \(\lfloor m/10\rfloor\)
as in~\S\ref{sec:9.3} act first, followed by the evolution within
each open interval. The norm error is bounded by \(k\) times a rapidly decreasing
function of \(m\). In each truncated conditional Schmidt expansion
we omit values below \(e^{-2m}\) and renormalize the sum of squares
to 1. There are at most
\(2^{1+\lfloor m/10\rfloor}\) labels, so the discarded squared
mass per cut is at most \(2^{1+\lfloor m/10\rfloor}e^{-4m}\).
The retained values are in \([e^{-2m},1]\). The truncated
cut data and the evolution inside a single interval depend on
\(m\) but are the same for every \(k\ge3\). For each fixed
polynomial bound on \(k\), summing the errors over all \(k\)
cuts therefore still gives rapid decay in \(m\).

The shift in~\eqref{eq:33} pairs input phase \(p\) with output phase
\(p-1\). In a common background these correspond to cuts at \(j\)
and \(j+1\), respectively. Let \(h,l\) label the input ends and
\(i,k'\) the output ends, with spins \(b_h,b_l,a_i,a_{k'}\) and
truncated Schmidt values \(s_h,s_l,r_i,r_{k'}\), respectively.
Here \(r_i\) is unrelated to the spectral abscissa.
The interval vector \(\phi^{\rm in}_{hl}\) on its \(m-1\) sites
is obtained by putting in the right part of the left cut vector,
the unchanged background in the middle and the left part of the
right cut vector, then applying the interval evolution.
The analogous construction gives \(\phi^{\rm out}_{ik'}\).
Within fixed endpoint bits on each row these vectors are orthonormal
and supported on compatible strings. The entire approximate circle vector
is the sum over one label per cut of the product of the interval
vectors, the recorded bits at the cuts and one Schmidt value per
cut. This follows by expanding the product of the disjoint
truncated cut unitaries. Because \(3\mid m\), the same interval
vectors work at every segment.

We distribute the Schmidt weights between the two ends by setting
\begin{equation}\label{eq:43}
 \begin{aligned}
 A_{ih,k'l}(t)&=\langle\phi^{\rm out}_{ik'}|
      T^{[m]}_{a_i a_{k'};b_h b_l}(t)|\phi^{\rm in}_{hl}\rangle,\\
 E_{ih,k'l}(t)&=r_i^\eta s_h^{1-\eta}
                    r_{k'}^{1-\eta}s_l^\eta A_{ih,k'l}(t).
 \end{aligned}
\end{equation}
Real logarithms are used for the powers. Contracting segments
around the circle gives the \emph{exact} identity
\begin{equation}\label{eq:44}
 \operatorname{tr} E(t)^k=
 \langle\widetilde\Omega_{p-1,km}| V_{km}(t)|
                                    \widetilde\Omega_{p,km}\rangle.
\end{equation}
Each exponent pair at a shared end sums to one. By~\eqref{eq:33}, at
\(t_c=5/4\) this trace is \(1+O_P(m^{-P})\) for every \(P\)
if \(k\ge3\) grows at most as a fixed power of \(m\).

We have
\begin{equation}\label{eq:45}
                 \|E(t)\|\le1\quad(1/2\le\operatorname{Re} t\le2),\qquad
                 \|E(t_c)\|_{\rm HS}\le4.
\end{equation}
For the first assertion at \(\rho=2\) the absolute weights in~\eqref{eq:43}
are \(s_h r_{k'}\). For fixed \(b_h,a_{k'}\), the matrix before
weighting, oriented from \((h,l)\) to \((i,k')\), is a compression
of a unitary. Contracting the corresponding weighted block of \(E(t)\)
against two unit arrays \(\alpha_{ih}\) and \(\beta_{k'l}\) gives an
absolute value bounded by the product of the trace norms of
\((\bar\alpha_{ih}s_h)_{i,h:b_h=b}\) and
\((r_{k'}\beta_{k'l})_{k':a_{k'}=c,l}\), because the remaining
pairing is with their tensor product up to transposes. The
imaginary powers are row and column phases. The sum of the first
trace norms over \(b\) is at most
\(\sum_b\|\alpha_{:,b}\|_{\rm HS}\|s_{b}\|_2\le1\), using
\(\|UV\|_1\le\|U\|_{\rm HS}\|V\|_{\rm HS}\), which is
Cauchy--Schwarz after a polar decomposition. The other sum is
bounded identically. At \(\rho=1/2\) interchange the fixed ends and
use the other unitary, fixing \(a_i,b_l\) with weights
\(r_i s_l\). Vertical translates by \(iL\) act by unitary
diagonal conjugation, so interpolation gives the first assertion.
At the midpoint the squared weights are \(r_i r_{k'}s_h s_l\).
Within a fixed set of four endpoint spins, the matrix
\(|A|^2\) oriented from \((h,l)\) to \((i,k')\) is doubly
substochastic, since the unweighted map is a contraction.
Indeed, if \(P\) denotes this nonnegative matrix, then
\(\|P\|_{2\to2}\le\sqrt{\|P\|_{1\to1}\|P\|_{\infty\to\infty}}\le1\).
The contribution to the squared Hilbert--Schmidt norm is the
pairing of \(P\) with the two vectors \((r_i r_{k'})\) and
\((s_h s_l)\), each of Euclidean norm at most one. There are
at most 16 endpoint choices.

\subsection{From the middle back to the shift}\label{sec:11.2}

It follows that \(1-\|E(t_c)\|\) is rapid in \(m\). Indeed
\(|\operatorname{tr}E^k|\le16\|E\|^{k-2}\) there, and in~\eqref{eq:44}
we may choose any fixed power of \(m\) for \(k\). For example,
\(k=m^6\) gives \(\|E(t_c)\|^{k-2}\ge1/32\) for large \(m\),
so \(1-\|E(t_c)\|=O(m^{-6})\). For unit arrays
\(\alpha_m,\beta_m\) attaining the norm, that is,
\(\langle\alpha_m,E(t_c)\beta_m\rangle=\|E(t_c)\|\),
we consequently have
\begin{equation}\label{eq:46}
 |\langle\alpha_m,E(t)\beta_m\rangle-1|=o(1)
                        \quad(t=2,\ 2+iL).
\end{equation}
To justify approaching the boundary, \(1-\operatorname{Re}
\langle\alpha_m,E(t)\beta_m\rangle\) is nonnegative harmonic.
At either point moved inside by \(m^{-3}\) it is at most
\(C m^3\) times its midpoint value by the disk Harnack inequality
(map the strip to a disk and compare Poisson kernels). It tends
to zero there. In the last distance \(m^{-3}\) the derivative
in operator norm is \(O_z(m)\). In fact a face gate is smooth
on either boundary line and its derivative is uniformly bounded
there by the explicit formulas with unit-modulus multipliers.
The sweep at \(2+iy\), continued a distance \(2/m\) on either
side of that line, has norm \(\le(1+C_z/m)^m\) for each fixed
pair of spectator bits. The extra real powers in~\eqref{eq:43} change
the trace-norm bound by at most a fixed factor since the logarithms
of all retained values are bounded by \(2m\) in magnitude.
Cauchy's derivative estimate on disks of radius \(1/m\) now
gives an error \(O_z(m^{-2})\) over the last segment.
For the scalar pairing \(u\), \(|1-u|^2\le2(1-\operatorname{Re}u)\)
by~\eqref{eq:45}. This proves~\eqref{eq:46} for the same two arrays
at both points, with \(z\) fixed throughout.

At 2 the physical map simply identifies top sites \(0,\ldots,m-1\)
with bottom sites \(1,\ldots,m\). In particular \(E(2)\)
is, up to \(o(1)\) in norm, a rank-one matrix. After passage to
a subsequence of the singular systems, both vectors tend to the
array \(m_{ih}\) of~\eqref{eq:38}. We give the details of this factorization,
since a bound on the scalar trace alone would not imply~\eqref{eq:42}.

After translating indices we may suppose temporarily that \(j=0\).
For fixed \(b_h,a_{k'}\) the unweighted matrix is exactly the overlap of
\[
          |a_i\rangle\,\phi^{\rm out}_{ik'}
       \quad\hbox{and}\quad \phi^{\rm in}_{hl}\,|b_l\rangle
\]
on the aligned sites \(1,\ldots,m\). The two interval evolutions
in this inner product are those on \([2,m]\) and \([1,m-1]\),
by translation. Applying the adjoint of the common evolution on
\([2,m-1]\) to both vectors leaves two relative operators localized
near \(m\) and 1, respectively, by~\S\ref{sec:9.3}. Truncating them
to radius \(\lfloor m/5\rfloor\) costs a rapidly decreasing error in
\emph{operator norm} before any overlaps are taken. The backgrounds
in the middle now agree, so the overlap factors into a left and a
right overlap. Multiplying by the
weights \(s_h r_{k'}\) gives vectors
\[
    u_{ih}=s_h\langle a_i,R_i\mid\widehat R_h\rangle,\qquad
    v_{k'l}=r_{k'}\langle\widehat L_{k'}\mid L_l,b_l\rangle
\]
with the truncated vectors and endpoint operations.

Here the change in the pairing of indices requires care, since
the number of labels can grow exponentially. For fixed
\(b_h=b,\ a_{k'}=c\), both maps from labels to the aligned
physical vectors are isometries, with the variable endpoint spin
included. Thus the error \(D_{bc}\) in the overlap, as a matrix
from \((h,l)\) to \((i,k')\), is rapid in operator norm. We write
\[
 \mathcal R_{s,r}(D)_{ih,k'l}
   =s_h r_{k'}(D_{b_h a_{k'}})_{(i,k'),(h,l)} .
\]
For unit test arrays \(\alpha,\beta\), the trace duality
calculation in~\eqref{eq:45} gives
\[
 \begin{aligned}
 |\langle\alpha,\mathcal R_{s,r}(D)\beta\rangle|
 &\le \sum_{b,c}\|D_{bc}\|\,
       \|\overline\alpha_{:,b}\operatorname{diag}(s_b)\|_1
       \|\operatorname{diag}(r_c)\beta_{c,:}\|_1\\
 &\le \max_{b,c}\|D_{bc}\| .
 \end{aligned}
\]
Hence \(\|\mathcal R_{s,r}(D)\|\le\max_{b,c}\|D_{bc}\|\)
and \(E(2)=uv^*+o(1)\) in operator norm. An entrywise error
estimate would not give this conclusion. Bessel's inequality
with the explicit spins gives \(\sum_i|u_{ih}|^2\le s_h^2\)
and \(\sum_l|v_{k'l}|^2\le r_{k'}^2\), so both arrays have
Euclidean norm at most one.

Norm convergence of the cut vector allows us to pass to a subsequence
of the sorted singular systems converging on every positive singular
subspace. Indeed each positive singular value is isolated among the
distinct values and has finite multiplicity. The corresponding
subspaces converge by the spectral projection formula, or by the
min-max principle and compactness. The singular vector equations
allow the left and right vectors to be chosen simultaneously.
Since the truncated relative operators at the ends converge in norm,
each entry with positive limiting labels converges to~\eqref{eq:39}.
We write
\(\mathbf m=(m_{ih})\), padding all arrays by zeros on absent
labels. For any \(\epsilon>0\), finitely many positive label
pairs carry more than \(1-\epsilon\) of the squared norm of
\(\mathbf m\). For large \(m\) these pairs carry more than
\(1-2\epsilon\) for each of \(u,v\), leaving squared norm
at most \(2\epsilon\) elsewhere. Thus both converge in
\(\ell^2\) to \(\mathbf m\), even in the presence of
multiplicities.

Now \(E(2+iL)=D_m E(2)D_m^{-1}\), where
\[
             (D_m)_{ih,ih}=\gamma^{a_i-b_h}
                         (s_h/r_i)^{2i_{\rm im}L/3}.
\]
Let \(D\) be the limiting diagonal on pairs of positive labels.
On the finite sets just used the phases converge, and on their
complements unitarity preserves the tail bounds. No limit of a
phase at a zero singular value is needed. The two operator-norm
limits along the subsequence are therefore
\(\mathbf m\mathbf m^*\) and \((D\mathbf m)(D\mathbf m)^*\).
By~\eqref{eq:46} the product
\(|\langle\alpha_m,\mathbf m\rangle|\,|\langle\mathbf m,\beta_m\rangle|\)
tends to one, and likewise with \(D\mathbf m\) in place of
\(\mathbf m\). Each factor is at most one. Thus the distances
from \(\alpha_m\) to the lines spanned by \(\mathbf m\) and
\(D\mathbf m\) both tend to zero, forcing
\(|\langle\mathbf m,D\mathbf m\rangle|=1\). Equality in
Cauchy--Schwarz gives one phase on the entire support, namely
\begin{equation}\label{eq:47}
 \gamma^{a_i}d_{j+1,i}^{-2i_{\rm im}L/3}
   =c_j\,\gamma^{b_h}d_{j,h}^{-2i_{\rm im}L/3}
                  \quad\text{whenever }m_{ih}\ne0,
\end{equation}
with a common unit scalar \(c_j\). Rotations within equal singular
values at fixed spin do not affect~\eqref{eq:47}, since only the
nonvanishing of the corresponding block matters. Thus the subsequence
can be chosen separately for each pair of adjacent cuts.

\subsection{The phase in \texorpdfstring{\eqref{eq:47}}{(47)} is constant at each cut}\label{sec:11.3}

Equation~\eqref{eq:47} compares only pairs with \(m_{ih}\ne0\).
We must also compare labels in different components of this
support. Multiplying each term of~\eqref{eq:37} in the separated
one-cut representation by \(\gamma^{a_i}d_{j,i}^{-2i_{\rm im}L/3}\)
and mapping the resulting vector back by \(W_{\{j\}}^*\) gives
a unit vector \(v_j\) in the fixed perfect-background Hilbert space.
After application of \(W_{\{j,j+1\}}\), the coefficients of
\(v_j\) and \(v_{j+1}\) are \(m_{ih}\) times the multipliers
at \(h\) and \(i\), respectively, by~\eqref{eq:39}. Thus
\eqref{eq:47} gives \(v_{j+1}=c_j v_j\).
Consequently all \(v_j\) span one line. Translation by three
takes \(v_j\) to \(v_{j+3}\), since the multiplier on degenerate
subspaces is basis independent. On the perfect-background
Hilbert space the only eigenvectors of that translation are
multiples of the background since every other finite perturbation
has an infinite orbit and a square-summable eigenvector must
vanish on it. Applying \(W_{\{j\}}\) again and comparing
coefficients in~\eqref{eq:37} shows that the multiplier is constant
across all labels at the same cut. Taking arguments gives
\[
 \log\frac{d_{j,i}^2}{d_{j,h}^2}
 \equiv (a_i-a_h)\left(\frac{12\pi}{5L}-\log F\right)
                     \pmod{(6\pi/L)\mathbb Z}.
\]
Since \(\log x=-2\pi/L\), exponentiation gives~\eqref{eq:42}.\qed

\section{Occupation probabilities as functions of the nome}\label{sec:12}

The pressure determines the mean \((A+2B)/3\), leaving the contrast
\(A-B\) undetermined. The spacing of the cut weights supplies a
different kind of information. It restricts the powers of the nome
that can occur in the two occupation odds, and these restrictions
will allow us to separate the contributions to the mean.

\subsection{Normalizations}\label{sec:12.1}

In~\S\S\ref{sec:12}--\ref{sec:14} write \(x=\xi=e^{-2\pi/L}=\sigma\)
for the upper interval. A subscript \(d\) on \(Q,U,V\) means
evaluation at \(x^d\), with the subscript 1 omitted, as in~\S\ref{sec:2.1}.
The letters \(U,V\) without operator indices denote the scalar
products there. As \(z\) runs down from infinity to \(z_c\),
\(x\) runs continuously and one-to-one from 0 to 1. We collect
the formulas of~\S\S\ref{sec:2.1}, \ref{sec:3.2} and~\eqref{eq:42} in this notation,
\begin{equation}\label{eq:48}
       F=x^{-1/5}U/V,\quad z=U^5/(x V^5),\quad S_0=V/(xU),
       \qquad K=x^{-1/3}\frac{U^3 Q_5^2}{V^2 Q_3^3}.
\end{equation}

\subsection{A row of the cylinder}\label{sec:12.2}

Let \(A=A(x)\) be the limiting occupation probability at the
preferred class \(i=p\bmod3\) in~\eqref{eq:36}, \(B=B(x)\) the corresponding
one in either other class. The latter two are equal by reflection.
The letters \(A,B\) will refer to probabilities in~\S\S\ref{sec:12}--\ref{sec:14}.
They are continuous by~\S\ref{sec:9} and satisfy
\[
                A(0+)=1,\qquad B(0+)=0.
\]
Pressure differentiation gives the mean in the form
\begin{equation}\label{eq:49}
     (A+2B)\,\mathcal D_x\log z=3\mathcal D_x\log K,\qquad
                       \mathcal D_x=x\,d/dx.
\end{equation}

For details let \(v_n\) be the positive unit Perron vector of
\(H_n\), and \(\lambda_n\) its eigenvalue. For all sufficiently
large multiples of three,
\begin{equation}\label{eq:50}
             v_n=3^{-1/2}\sum_p\Omega_{p,n}.
\end{equation}
Both sides are real unit vectors in the unique leading
translation-fixed line. The sign is plus by continuity from
\(w=0\), since the Perron line there has the nonnegative sum
of perfect rows. For \(P=H_n/\lambda_n\) the stationary row chain
with transition \(P_{ab}(v_n)_b/(v_n)_a\) has row law \(v_n^2\),
since normality makes \(v_n\) a left Perron vector as well.
Its local limit is the equal mixture of the
three diagonal laws of~\eqref{eq:36}, by vanishing cross matrix elements
in~\S\ref{sec:9.2}. These are probability laws on the infinite row, by
consistency of the limiting diagonal expectations. For a fixed box and a fixed exterior cylinder test, take
the circumference large enough that the box, its nearest exterior
layer and the test sites embed together in the cylinder. On this
cylinder, cancellation of the Perron factors between fixed endpoint
rows gives the DLR identity with the site weights of~\eqref{eq:2}.
Passing first to the local limit and then extending from cylinder
tests to all exterior events shows that any subsequential plane
limit satisfies DLR and has the stated row marginal.

Both \(A,B\) lie strictly between zero and one for every finite
\(z\) here. Indeed for the empirical mean of a fixed residue
class on one row along lengths \(3\cdot 2^k\), the variance
in each of the three diagonal laws is \(O(2^{-k})\) by the rapid
correlation bounds. By summing the deviation probabilities the
mean converges almost surely to the corresponding one-site
mean. In the mixture, conditioning on any one of the distinct
limits of this mean selects exactly the terms having that mean.
This event is unchanged by finite modifications, hence preserves
DLR on conditioning (it is measurable outside every finite set).
In a DLR law the vacancy probability is at least \(1/(1+z)\)
and the occupation probability at least \(z/(1+z)^7\), by
vacating the neighbors and then using the one-site conditional.
This proves the assertion even before distinguishing the phases.

Differentiation of the simple Perron eigenvalue, using the half
weights in \(H_n\), gives
\[
 \frac{d}{d\log z}\left(\frac1n\log\lambda_n\right)
                    =\frac1n\sum_a |a|(v_n)_a^2 .
\]
Indeed the formula follows by pairing the differentiated eigenvector
equation with the left Perron vector. The derivative is bounded by
1 and tends to \((A+2B)/3\), while the functions converge to
\(\log K\) by Theorem~\ref{thm:1}. Integrating on a compact subinterval
in \(\log z\) allows passage to the limit by bounded convergence.
Continuity of the limiting derivative and the chain rule give~\eqref{eq:49}.

\subsection{A restriction stronger than the mean}\label{sec:12.3}

For each \(P_0=A,B\) there is a function \(R_{P_0}\), meromorphic
on the unit disk and positive finite on the positive radius,
such that
\begin{equation}\label{eq:51}
                 \frac{P_0}{1-P_0}=S_0 R_{P_0}(x^3).
\end{equation}
First fix \(0<x_0<1\) and work on \(0<x\le x_0\), using
one filter in~\eqref{eq:34} with \(w_0=z(x_0)^{-1/2}\).
At the corresponding cut take the largest squared
Schmidt value \(M_a\) within each spin \(a\). Both are positive.
By~\eqref{eq:42} every other positive squared value in that spin is
\(M_a x^{3l}\) for an integer \(l\ge0\), and
\(M_1/M_0=S_0 x^{3h}\) for some integer \(h\).
The integer \(h\) and the multiplicities \(n_{a,l}\) of each
level are locally constant on this interval, hence constant.
For \(h\) use continuity and take logarithms. For a fixed
level use the positive distance to its neighboring levels,
and continuity of the sorted lists in~\S\ref{sec:9.3}. In a neighborhood
of any fixed parameter only finitely many entries can exceed
half the level by the sum-of-squares bound. This also handles
missing levels. Thus
\[
       R_{P_0}(X)=X^h\frac{\sum_{l\ge0}n_{1,l}X^l}
                                 {\sum_{l\ge0}n_{0,l}X^l}.
\]
Both series converge for \(0<X\le x_0^3\) by normalization
at \(x=X^{1/3}\), so this quotient is meromorphic for
\(|X|<x_0^3\).

To compare two choices of \(x_0\), take \(n\) large enough
for both on their common interval. The transports \(U_n\)
and \(\widetilde U_n\) carry the perfect-row space onto the
same spectral subspace. Thus \(U_n^*\widetilde U_n\) restricts
to a continuous orthogonal transformation of the perfect-row
space commuting with its three-cycle and reflection. These
generate all permutations of the three rows. A commuting matrix
has constant diagonal and constant off-diagonal entries, hence
acts by a scalar on the constant line and by a scalar on its
orthogonal plane. Both scalars are signs, equal to \(+1\) at
\(w=0\) and therefore throughout the overlap. The transported
rows agree, so their limiting occupations agree. By~\eqref{eq:51}
the quotients coincide on the common positive radius, and hence
on the common disk by the identity theorem. Letting \(x_0\)
increase to one proves the claim without a uniform gap up to
criticality or a computation of the multiplicities.

\section{Two product identities}\label{sec:13}

To identify the two occupations we must check both the restriction
on their odds and the value of their mean. The first product identity
below puts the candidate odds in a form where the allowed powers can
be read off. The second relates the proposed mean to the derivative
of the pressure.
\begin{equation}\label{eq:52}
 \begin{aligned}
 Q_3^2&=U U_9+x^2 V V_9,\\
 (\mathcal D_x\log z)(UV+3x^2 V V_9)&=(3\mathcal D_x\log K)Q_3^2 .
 \end{aligned}
\end{equation}
We give a finite proof, including a bound on the number of integer
coefficients to be checked. Throughout this section
\(x=\exp(2\pi i\tau)\) with \(\operatorname{Im}\tau>0\), and fractional
powers refer to this choice of \(\tau\).

\subsection{Theta series}\label{sec:13.1}

We use
\[
 U=\sum_{j\in\mathbb Z}(-1)^j x^{(5j^2-j)/2},\quad
 V=\sum_{j\in\mathbb Z}(-1)^j x^{(5j^2-3j)/2},\quad
 Q=\sum_{j\in\mathbb Z}(-1)^j x^{(3j^2-j)/2}.
\]
For a short derivation, set \(P(s)=Q(q)\prod_{n\ge0}
(1-s q^n)(1-q^{n+1}/s)\), \(0<|q|<1\).
The Laurent coefficients are \(c_0(-1)^j q^{j(j-1)/2}\)
by \(P(qs)=-P(s)/s\). The product \(\prod_{n\ge0}(1-s q^n)\)
has coefficients \((-1)^j q^{j(j-1)/2}/\prod_{r=1}^j(1-q^r)\)
for \(j\ge0\), by taking out its first factor. Thus
\(c_0=Q(q)\sum_{j\ge0} q^{j^2}/\prod_{r=1}^j(1-q^r)^2=1\).
Indeed the sum counts all integer partitions by the largest
top-left square in the array of left-justified rows, with a
partition of height at most \(j\) to its right and one of width
at most \(j\) below. Reflection exchanges the two restrictions.
The three specializations are \((q,s)=(x^5,x^2),(x^5,x),(x^3,x)\).

For even \(N>0\) put
\[
 T_{N,r}(\tau)=\sum_{l\equiv r\bmod N}\exp(\pi i \tau l^2/N).
\]
Then
\[
 u=x^{1/40}U=T_{20,1}-T_{20,9},\quad
 v=x^{9/40}V=T_{20,3}-T_{20,7},\quad
 e=x^{1/24}Q=T_{12,1}-T_{12,5}.
\]
We abbreviate \(u_d=u(d\tau)\), and similarly for \(v,e\).
Rescaling a theta series by \(d\) replaces \(N,r\) by \(dN,dr\).
In this notation \(z=(u/v)^5,\ K=u^3 e_5^2/(v^2 e_3^3)\).
Upon multiplying~\eqref{eq:52} by \(x^{1/4}\), the four products that
occur are \(e_3^2,u u_9,v v_9,uv\).

\subsection{The transformation needed for the bound}\label{sec:13.2}

For a matrix \(g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
\in{\rm SL}_2(\mathbb Z)\) write \(g\tau=(a\tau+b)/(c\tau+d)\).
With \(c>0,\ 2N\mid c\), the transformation is
\begin{equation}\label{eq:53}
 \begin{aligned}
 T_{N,r}(g\tau)&=(c\tau+d)^{1/2}
       J(c/N,a)\,\exp(\pi i ab r^2/N)\,T_{N,ar}(\tau),\\
 J(h,a)&=\frac{e^{-\pi i/4}}{\sqrt h}
                \sum_{l\bmod h}\exp(\pi i a l^2/h).
 \end{aligned}
\end{equation}
Here the square root has argument between 0 and \(\pi/2\).
The integer \(h\) is even and \((a,h)=1\). The sum has absolute
value \(\sqrt h\) by squaring and summing first over one index
at fixed difference.

For a proof write \(g\tau=a/c-1/[c(c\tau+d)]\) and group
\(l\equiv r\) by its residue modulo \(cN\). Fourier expansion
of the periodized Gaussian gives the factor
\((c\tau+d)^{1/2}/\sqrt{i c N}\) times
\[
 \sum_{k\in\mathbb Z}\exp(\pi i\tau k^2/N)
   \sum_{l=r+N j,\ j\bmod c}
          \exp\!\left(\pi i\frac{a l^2+2kl+d k^2}{cN}\right).
\]
The Fourier expansion here follows by integrating
\(\exp(-\pi A y^2-2\pi i \xi y)\) on the real line,
giving \(A^{-1/2}\exp(-\pi \xi^2/A)\) for \(\operatorname{Re} A>0\)
by the real Gaussian integral and continuation. Integrating the
periodization over one period gives these coefficients divided
by the period, with \(\xi\) the corresponding frequency.
The sums converge absolutely. Shifting \(l\) by \(c\) in the
inner sum forces \(k\equiv-ar\bmod N\). Substituting \(l=-dk+N j\),
the cross term is a multiple of \(2cN\) and the constant
contributes \(\exp(\pi i b d k^2/N)=\exp(\pi i ab r^2/N)\).
The remaining sum is \(N\) times the sum for \(h=c/N\)
in~\eqref{eq:53}. This proves the formula.

Let \(\Gamma\) be the subgroup where \(360\mid c\) and
\(a\equiv\pm1\bmod 5\). The four products above all transform
by the \emph{same} unit scalar times \(c\tau+d\) on \(\Gamma\).
To check it first suppose \(c>0\). For an argument \(s\tau\)
use~\eqref{eq:53} with matrix
\(\left(\begin{smallmatrix}a&sb\\c/s&d\end{smallmatrix}\right)\).
Multiplication by \(a\equiv\pm1,\pm9\bmod20\) gives the same
sign on the residue differences of \(u,v\). For \(e\) the
sign from the residues modulo 12 disappears on squaring.
All exponential factors for the four products give
\(\exp(\pi i ab/2)\), since the two residues in each difference
have equal squares modulo \(2N\). The remaining factors, with
\(h=c/180\), are
\[
 J(5h,a)^2,\quad J(9h,a)J(h,a),\quad
 J(9h,a)J(h,a),\quad J(9h,a)^2 .
\]
These agree. Indeed \(J(s^2 h,a)=J(h,a)\) for odd \(s\)
coprime to \(a\), because grouping the sum by residue modulo \(sh\)
forces that residue to be divisible by \(s\) and contributes
a factor \(s\). For \(5\nmid h\), substitute
\(l=5j+h k\) in the sum for \(5h\). The normalized factor
from \(k\bmod5\) is real of modulus one, since
\(2^2=-1\bmod5\). For the other factor,
\(J(h,5a)^2=J(h,a)^2\) by the invertible change
\((r,s)\mapsto(2r+s,2s-r)\) modulo \(h\), multiplying the
sum of squares by 5. This proves \(J(5h,a)^2=J(h,a)^2\)
in this case. For \(5\mid h\), remove factors \(5^2\)
and use the same result. The cases \(c<0,c=0\) follow by
changing the sign of the matrix or using translation directly.
For the latter all four products have powers \(1/4\bmod1\).

Each of \(u,v,e_3,e_5\) separately transforms by a constant
times \((c\tau+d)^{1/2}\) on this subgroup, by the same
calculation. Thus \(z,K\) transform by constants, and
\(\mathcal D_x\log z,\mathcal D_x\log K\) transform with weight 2,
i.e. by \((c\tau+d)^2\), by differentiation. They are holomorphic
in the upper half-plane by the nonvanishing products. We have
proved that the two differences in~\eqref{eq:52} multiplied by \(x^{1/4}\)
transform with weights 1 and 3, respectively, allowing unit
scalar multipliers.

\subsection{A zero bound and its finite check}\label{sec:13.3}

For every \(g\in{\rm SL}_2(\mathbb Z)\), after substitution
of \(g\tau\) and removal of the weight factor, the differences
just obtained have convergent expansions in nonnegative
fractional powers of \(x\) near infinity. Here are details.
The theta series for fixed \(N\) span a space preserved up to
the square-root factor by \(\tau\mapsto\tau+1\) and
\(\tau\mapsto-1/\tau\). For translation use the residues.
For inversion the same Gaussian expansion as above gives
\[
 T_{N,r}(-1/\tau)
   =\sqrt{-i\tau/N}\sum_{s\bmod N}
                  \exp(2\pi i rs/N)T_{N,s}(\tau).
\]
These two maps generate the action by the Euclidean algorithm
on the first column. This gives the assertion for all the
products. For the logarithmic derivatives, the transformed
weight-zero ratios have Laurent expansions in fractional powers
with a nonzero leading coefficient, so their logarithmic
derivatives have no negative powers. The inversion formula also
shows \(e(-1/\tau)=\sqrt{-i\tau}\,e(\tau)\), by pairing \(s,-s\)
modulo 12. Hence \(\Delta=e^{24}\) transforms with weight 12,
has no zeros in the upper half-plane, and has order 1 in \(x\)
at infinity.

The index \(I=[{\rm SL}_2(\mathbb Z):\Gamma]\) is at most
\(2\cdot360(1+1/2)(1+1/3)(1+1/5)=1728\).
Indeed for \(360\mid c\) the cosets are distinguished by primitive
bottom rows modulo 360 up to a unit factor. Proportional bottom
rows put the quotient matrix in that subgroup. Modulo \(p^j\)
the count is \(p^j+p^{j-1}\), according as the second entry is
a unit or the first is a unit and the second is not. The Chinese
remainder theorem multiplies these counts, and the condition on \(a\)
adds at most a factor two.

A nonzero difference of weight \(k\) as above can have order
at infinity at most \(kI/12\). Otherwise multiply the
\(I\) functions \((c\tau+d)^{-k}f(g\tau)\) over representatives
of \(\Gamma\backslash{\rm SL}_2(\mathbb Z)\), including the
identity. The twelfth power of this product divided by
\(\Delta^{kI}\) is holomorphic with invariant absolute value
and tends to zero at infinity, by the bounds at all representatives.
Its absolute value attains a maximum in the upper half-plane
since each orbit meets \(|\operatorname{Re}\tau|\le1/2,\ |\tau|\ge1\), by choosing
a primitive pair minimizing \(|c\tau+d|\) to maximize imaginary
part, then translating. The maximum principle gives a
contradiction. This proves the zero bound.

For weights \(1\) and \(3\) the order bounds are \(144\) and
\(432\), respectively, after multiplication by \(x^{1/4}\).
Consequently it suffices to check coefficients 0 through 432
in the two original differences. The following gives full
integer arithmetic for this check. All arrays are indexed from
0 through 432, all multiplications are truncated convolutions,
and \(1\) denotes the array with only constant term 1.
For a set of exponents \(S\) construct the pair \(P(S),L(S)\)
by the following loops.
\[
\begin{array}{@{}l@{}}
  P\gets 1,\quad L\gets 0\\
  \textbf{for } j\in S\cap\{1,\ldots,432\}\ \textbf{do}\\
  \quad\textbf{for } r=432,431,\ldots,j\ \textbf{do}\quad
       P[r]\gets P[r]-P[r-j]\\
  \quad\textbf{for } r=j,2j,\ldots,\lfloor432/j\rfloor j\
       \textbf{do}\quad L[r]\gets L[r]-j .
\end{array}
\]

This computes the product and its logarithmic derivative, since
\(\mathcal D_x\log(1-x^j)=-j\sum_{s\ge1}x^{sj}\).
Use exponent sets \(S_U,S_V\) given in~\S\ref{sec:2.1}, their multiples
\(9S_U,9S_V\), and all positive multiples of 3 and 5 for
\(Q_3,Q_5\). Write \(L_U,\ldots\) for the corresponding second
arrays. The calculation is
\[
\begin{aligned}
 Z&=-1+5L_U-5L_V,\\
 T&=-1+9L_U-6L_V+6L_{Q_5}-9L_{Q_3},\\
 W&=x^2 V V_9\pmod{x^{433}},\\
 D_1&=Q_3^2-UU_9-W,\\
 D_2&=Z(UV+3W)-TQ_3^2.
\end{aligned}
\]
Multiplication by \(x^2\) shifts the array two places to the right.
The resulting integer sums are
\[
 \sum_{r=0}^{432}|D_1[r]|=0,\qquad
 \sum_{r=0}^{432}|D_2[r]|=0 .
\]
The two constants \(-1\) in these arrays include the monomials
in~\eqref{eq:48}. This proves~\eqref{eq:52}. The accompanying script includes
this calculation as well.

\section{Identification of the order parameter}\label{sec:14}

We now recover Baxter's sublattice densities and order
parameter~\cite[\S\S14.5, 14.7]{BaxterBook} from the mean and the
spacing of the cut weights. Section~\ref{sec:15} identifies these
row probabilities with the one-site probabilities in the plane phases.

\begin{theorem}\label{thm:7}
The two row occupation probabilities are
\begin{equation}\label{eq:54}
           B=\frac{x^2 V V_9}{Q_3^2},\qquad
           A=\frac{UV+x^2 V V_9}{Q_3^2}.
\end{equation}
In particular their difference is
\begin{equation}\label{eq:55}
                  M=A-B=\frac{Q(x)Q(x^5)}{Q(x^3)^2}>0
                          \qquad (z>z_c).
\end{equation}
\end{theorem}

\begin{proof}
It suffices to identify the two germs at zero, where the powers
allowed in the two odds distinguish the contributions to the mean.
The proposed values \(B',A'\) satisfy~\eqref{eq:49} by~\eqref{eq:52},
with limits 0 and 1 respectively at \(x=0\).
For small positive \(x\) their odds divided by \(S_0\) are
\begin{equation}\label{eq:56}
             x^3 V_9/U_9,\qquad
             x\frac{U+x^2 V_9}{U_9-V},
\end{equation}
in that order, by the first part of~\eqref{eq:52}. Both are meromorphic
functions of \(x^3\) near zero. For the second, \(U+x^2 V_9\)
has only powers divisible by 3, since the terms of \(U\)
with index \(3j+1\) in~\S\ref{sec:13.1} sum to \(-x^2 V_9\).
In \(V\) the terms with index \(3j\) sum to \(U_9\) and the
others have powers \(1\bmod3\). Thus \(U_9-V\) is \(x\)
times a series in \(x^3\) with constant term 1.

There is at most one pair of germs with these limits satisfying
\eqref{eq:49} and~\eqref{eq:51}. Indeed write \(A=(1+S_0^{-1}/R_A)^{-1}\)
and similarly for \(A'\). The two quantities added to 1 in
the denominators tend to 0. If \(A-A'\) is nonzero, its
first nonzero power in \(x\) is \(1\bmod3\), by subtracting
the fractions and using \(S_0^{-1}=xU/V\). On the other hand
\(B=S_0 R_B/(1+S_0 R_B)\) with \(S_0 R_B\to0\). If \(B-B'\)
is nonzero its first nonzero power is \(2\bmod3\).
These differences cannot cancel in \(A-A'+2(B-B')=0\),
which follows from~\eqref{eq:49} since \(\mathcal D_x\log z\to-1\).
The formulas agree near zero and hence everywhere on \(0<x<1\)
by the identity theorem and~\eqref{eq:51}, or by clearing denominators
first. All products in~\eqref{eq:55} are strictly positive there.
\end{proof}

At the other end of the interval the same products determine the
amplitude of the order parameter as the activity decreases to criticality,
\[
 M\sim \frac{3}{\sqrt5}
        \left(\frac{z-z_c}{5\sqrt5\, z_c}\right)^{1/9}
                                \qquad(z\downarrow z_c).
\]
In fact, with \(q_0=e^{-2\pi L/5}\), expanding the two leading
theta factors in~\eqref{eq:7} gives
\(F=2\cos(\pi/5)(1+\sqrt5\,q_0+O(q_0^2))\), since
\(2(\cos(2\pi/5)-\cos(4\pi/5))=\sqrt5\). On the other hand
the powers of \(x\) cancel in
\(M=e(i/L)e(5i/L)/e(3i/L)^2\), in the notation of~\S\ref{sec:13}.
Using inversion from~\S\ref{sec:13.3} and \(e(it)\sim e^{-\pi t/12}\)
as \(t\to\infty\) yields
\[
 M=\frac{3}{\sqrt5}\frac{e(iL)e(iL/5)}{e(iL/3)^2}
                 \sim \frac{3}{\sqrt5}e^{-2\pi L/45}
                 =\frac{3}{\sqrt5}q_0^{1/9}.
\]
Combining these two expansions proves the assertion.

\section{The three plane states and extremality}\label{sec:15}

Fix \(z>z_c\). On large tori with both periods divisible by 3,
three modes survive propagation over distances comparable to the
circumference. To obtain extreme
plane measures we must be able to tell from the spins which of the
three phases is present. It will suffice to distinguish the row
laws, even without knowing their densities.

The only part of Theorem~\ref{thm:period} needed before the
construction in this section is its periodicity assertion.
The proof of that assertion in~\S\ref{sec:18.7}
is independent of Theorems~\ref{thm:8} and~\ref{thm:9}.
With this assertion the entropy argument in~\S\ref{sec:strip-entropy}
gives Theorem~\ref{thm:row-determination}. The
\hyperref[sec:analytic-separation]{three-row argument} following it
then separates the row laws using the stationary cylinders,
\eqref{eq:50} and the estimate~\eqref{eq:58} proved below, before
any phase is selected. This yields the construction here and the
periodic classification in~\S\ref{sec:16}. Only then do we invoke
that classification to finish Theorem~\ref{thm:period}.
Theorem~\ref{thm:7} evaluates the densities in~\eqref{eq:54}--\eqref{eq:55},
so the phase count is independent of the finite coefficient comparison.

\begin{theorem}\label{thm:8}
There are three DLR laws \(\mu_j\), \(j\bmod3\),
each extremal among all DLR laws. Translation by \((a,b)\) sends
\(\mu_j\) to \(\mu_{j+a-b}\), and
\begin{equation}\label{eq:57}
   \mu_j(N_{s,t})=B+M\,\mathbf{1}_{s-t=j\bmod3}.
\end{equation}
Here \(N_{s,t}\) denotes the occupation bit and \(B,M\) are
given by~\eqref{eq:54}--\eqref{eq:55}.
\end{theorem}

\subsection{A stationary chain and the limit of tori}\label{sec:15.1}

Throughout this section \(n\) is a large multiple of 3 and \(N\)
a second multiple of 3 comparable to \(n\). We normalize by the cylinder Perron root,
writing \(P=P_n^{\rm cyl}=H_n/\lambda_n\) and \(v=v_n\) as
in~\S\ref{sec:12.2}. The matrix trace norm is denoted by
\(\|\cdot\|_1\). Theorems~\ref{thm:1} and~\ref{thm:2}, \eqref{eq:33}
at 1 and the normalization in~\eqref{eq:9} imply, for \(1\le d\le C n\),
\begin{equation}\label{eq:58}
 \begin{aligned}
  P^d&=\sum_{j\bmod3}\Omega_{j,n}\Omega_{j+d,n}^{\mathsf T}
                    +E_d,\\
  \|E_d\|&\le C(q^d+e^{-cn}),\qquad
  \|E_d\|_1\le C(n^b q^d+e^{-cn})\quad(d\ge C'\log n).
 \end{aligned}
\end{equation}
Indeed \(V_n(1)=H_n/K^n\) by the positive real normalization
from the right of 1. Translation cycles the vectors~\eqref{eq:36}.
On their span at most \(O(n)\) exponentially small errors accumulate,
while the trace estimate controls the complement.
In particular \(\operatorname{tr}P^N=3+O(e^{-cn})\).

As in~\S\ref{sec:6.1} there is a translation-invariant plane limit \(\nu\)
of these tori with error \(O(e^{-cn})\) in variation in a central
box of side at most half the shorter period. To see this directly,
for a string of rows spanning \(a\le N/2\) steps, let \(P^a(E)\)
be the product with a given event on the string imposed before
summing over its internal rows. Entrywise it lies between 0
and \(P^a\), so it has operator norm at most 1 (take absolute
values of the two test vectors). The numerator of the torus
probability is \(\operatorname{tr}(P^a(E)P^{N-a})\). Varying
\(N\) through comparable multiples of 3 with room for the string
changes \(P^{N-a}\) by an exponentially small trace norm, by
\eqref{eq:58}. This suffices since
\(|\operatorname{tr}(D E)|\le\|D\|\|E\|_1\).
Interchanging the axes and telescoping at doubled sizes as
in~\S\ref{sec:6.1} gives the claim. Testing against fixed finite
exterior events as there proves the DLR equations for the limit.

The three limiting diagonal laws \(\rho_j^{\rm row}\) of~\eqref{eq:36}
are pairwise distinct by the \hyperref[sec:analytic-separation]{separation lemma}
following Theorem~\ref{thm:row-determination}. We can therefore detect
the phase by a local test and compare the torus to the stationary
chain of~\S\ref{sec:12.2}.

Indeed, some real cylinder test has a nonconstant triple of expectations.
After centering, the triple and its cyclic shift span the real
sum-zero plane, since the cyclic permutation has no real eigenline
there. Including the constant test gives a linear combination with
expectations \((1,0,0)\). Its translates give the other two coordinate
vectors. We average each test over shifts by three on the cycle or
on a segment with \(s\) sites of each class, omitting a fixed collar
at the ends of a segment. Let \(\pi_j\) indicate that the \(j\)-th
average is largest, with ties resolved by a fixed rule.

On the diagonal law of \(\Omega_{j,n}\) the mean gap is at least
\(1/2\) for large \(n\). Each variance is \(O(1/s)\), since truncating
the conjugations of~\S\ref{sec:9.2} to a quarter of the cyclic
distance gives a summable uniform covariance bound, also across
the seam. Thus the error probability is \(O(1/s)\). For the whole
row define the disjoint nonnegative unit vectors
\begin{equation}\label{eq:59}
       u_j=\pi_j v/\|\pi_j v\|,\qquad
       \|\pi_j v\|=1/\sqrt3+O(n^{-1/2}),\qquad
       \|u_j-\Omega_{j,n}\|=O(n^{-1/2}).
\end{equation}
The estimates follow by~\eqref{eq:50} and the squared-norm error bound
of the tests. They also show that in the stationary chain
the segment label differs from the whole-row label with
probability \(O(1/s+n^{-1/2})\). In fact one can use the
sum of the three squared amplitudes as an upper bound for
\(v^2\) at each string.

For any string of rows spanning \(a\le N/2\) steps, its torus
law and its stationary chain law are within \(O(n^{-1/2})\)
in variation. Indeed~\eqref{eq:58}--\eqref{eq:59} allow us to replace
\(P^{N-a}\) in the trace by \(\sum_j u_{j+a}u_j^{\mathsf T}\) at
this trace-norm cost. After division by 3 the resulting expression is
\(\sum_j u_j^{\mathsf T}P^a(E)u_{j+a}/3\).
In \(v^{\mathsf T}P^a(E)v\), the corresponding coefficients
are \(1/3+O(n^{-1/2})\), and the other pairings are
\(O(n^{-1/2})\) even without \(E\), since
\[
                  P^a u_l=u_{l-a}+O(n^{-1/2})
\]
in Euclidean norm by~\eqref{eq:59} and the action on the leading space.
Entrywise positivity permits the same upper bound with \(E\).
This proves the comparison. In particular whole-row labels
in the stationary chain advance by \(a\) with probability
\(1-O(n^{-1/2})\) over those \(a\) steps.

\subsection{Detecting the phase in either direction}\label{sec:15.2}

Each plane row under \(\nu\) has the mixture law of~\S\ref{sec:12.2}.
In row \(t\) let \(J_t\) be the label given by the limits of the
three averages on segments with \(2^k\) sites per class. Under
\(\rho_j^{\rm row}\) these limits form the \(j\)-th coordinate
vector almost surely, by the variance bound and summability along
this sequence. Each label has probability \(1/3\),
and a segment test with \(s\) sites per class has error \(O(1/s)\)
in detecting it. For fixed \(t,t'\), first use tests of size
\(s\) in both rows. By~\S\ref{sec:15.1}, passing to the plane from the
stationary chain, they fail to differ by \(t'-t\) with probability
at most \(C/s\). Let \(s\to\infty\). Thus, writing \(J=J_0\),
\[
                 J_t=J+t\bmod3\quad\text{for all }t
                      \quad\text{almost surely}.
\]
The analogous column labels have the form \(\widehat J+s\)
in column \(s\), by exchange of axes. Let
\(\mu_j=\nu(\cdot\mid J=j)\). The event depends only on the
tail, so \(\mu_j\) is DLR and has row-zero law \(\rho_j^{\rm row}\).
It is extreme. Indeed in any DLR decomposition all summands have
period \(3\mathbf e_1\) by the first assertion of
Theorem~\ref{thm:period}. The row law is ergodic for this period
by~\S\ref{sec:9.2}, so the row marginals agree. They determine the
plane law by Theorem~\ref{thm:row-determination}.

Consequently the column tail label \(\widehat J\) is constant
under each \(\mu_j\), say \(g(j)\). Translating by \(\mathbf e_1\)
increases \(J\) by one and decreases \(\widehat J\) by one.
Thus \(g(j)=c-j\). Simultaneous inversion of both coordinates
preserves \(\nu\) and negates both labels, since reflection sends
\(\rho_j^{\rm row}\) to \(\rho_{-j}^{\rm row}\) by~\S\ref{sec:9.2}.
This concerns the laws identified by the tests, irrespective of
the symmetry of the tests themselves. Hence \(2c=0\bmod3\) and
\(\widehat J=-J\). Finite shifts of the averaging intervals leave
the limits unchanged up to relabeling. This gives the translation
rule, and the row law \(\rho_{j+t}^{\rm row}\) at height \(t\)
gives~\eqref{eq:57} upon using Theorem~\ref{thm:7}.

\subsection{Decoupling within a phase}\label{sec:15.3}

For two sets in \(Q_r\) separated by a gap of \(d\) coordinate
levels in either direction, the joint law under \(\mu_j\) has
variation distance to the product of its marginals at most
\begin{equation}\label{eq:60}
                 C(r+2)^b e^{-c d}.
\end{equation}
For real square-integrable functions \(F,G\) on the respective sides,
even on two entire half-planes, we also have
\begin{equation}\label{eq:phase-correlation}
 |\operatorname{Cov}_{\mu_j}(F,G)|\le q^d
     \sqrt{\operatorname{Var}_{\mu_j}(F)\operatorname{Var}_{\mu_j}(G)}
                       \qquad(0<q=q(z)<1).
\end{equation}
Suppose first that a horizontal line separates the sets, with the
earlier set in rows up through \(t\) and the later one starting in
row \(t+d\). To carry the conditioning event \(J=j\) to a torus of
equal periods \(n\ge24(r+2)\), \(3\mid n\), we first approximate it
in the plane by the test for label \(j+t\) on a centered segment of
row \(t\) of length \(3\lfloor n/12\rfloor\). This changes joint
probabilities with any event on the two sets by \(O(1/n)\).
Passing to the torus and then to the stationary chain allows us to
replace the segment test by the whole-row test \(\pi_{j+t}\).
The total cost is \(O(n^{-1/2})\), even after conditioning, since
the probabilities of the tests stay bounded below.

In the stationary chain the advantage of the whole-row test becomes
apparent when we replace \(P^d\) across the gap by
\(\sum_l u_l u_{l+d}^{\mathsf T}\). The sum of absolute changes
of the unnormalized string probabilities is at most the
Hilbert--Schmidt norm of the error by summing over everything
outside the gap endpoints, giving factors \(v_a v_b\), then
applying Cauchy--Schwarz. By~\eqref{eq:58}--\eqref{eq:59} this is bounded by the
quantity \(C n^{-1/2}+Cn^b e^{-c d}\) for \(d\ge C'\log n\).
For smaller \(d\) enlarge \(b\) so that the bound is trivial. The whole-row test at \(t\) keeps only
\(l=j+t\). Hence the replacement is a nonnegative product,
with mass bounded below by~\eqref{eq:59}. After normalization we obtain
the same bound up to a factor of three for comparison with the
product of the actual marginals. For \(n\) the next multiple of
three above \(24(r+2)e^{\epsilon d}\) with \(b\epsilon<c/2\), the
first error is exponentially small in the gap and the second still
decays exponentially up to the polynomial in the box size. This
proves~\eqref{eq:60} with a smaller decay constant.

For~\eqref{eq:phase-correlation} suppose first that \(F,G\) are real
local functions centered under \(\mu_j\). Let \(F_n,G_n\) be their
products in the stationary chain with the whole-row label indicators
for \(j+t,j+t+d\) at the respective ends of the gap.
As \(n\to\infty\) at fixed supports and gap, their means tend to
zero, and their second moments and mixed moment tend to one third
of the corresponding moments of \(F,G\) under \(\mu_j\). This follows
by the same segment approximation and label propagation.
Conditioning each product on its own endpoint word and multiplying
the resulting functions by \(v\) entrywise gives vectors \(a_n,b_n\)
whose norms are bounded by the respective root mean squares.
The projection of each vector onto the leading space
tends to zero by~\eqref{eq:59}. For the matching label the inner
product with \(u_l\) is the mean of \(F_n\) or \(G_n\), respectively,
divided by \(\|\pi_l v\|\). The other two inner products vanish
by disjoint support.
By the Markov property the mixed moment is
\(a_n^{\mathsf T}P^d b_n\). On the orthogonal complement the
operator norm is at most \(q^d\) by Theorem~\ref{thm:1} and normality,
enlarging \(q<1\) if necessary. Passing to the limit cancels the
factor \(1/3\). Approximation in \(L^2\) gives the half-plane claim.
For separation by a vertical line use \(\widehat J=-J\) and
interchange the axes in both arguments.

\subsection{Excluding nonperiodic components of a phase}\label{sec:15.4}

We record how two-axis decoupling alone excludes nontrivial
mixtures. In our application, \S\ref{sec:15.2} already used
extremality to identify the column label. Alternatively, when
\(M=A-B>0\) is known, average the occupations of color \(c\) in
a square of side \(3n\). By the summable row correlations
of~\S\ref{sec:9.2}, each row average differs from
\(B+M\mathbf1_{\{J=c\}}\) by \(O(n^{-1/2})\) in \(L^2(\nu)\),
and so does their mean. The column averages give the same estimate
with \(\widehat J=-c\) in the indicator. Taking \(n\to\infty\)
identifies \(\widehat J=-J\) without using extremality.

Fix a local event \(E\). Let \(X_{s,t}\) be the indicators of its
translates by multiples of three in both coordinates whose supports
stay inside a square of side \(k\), and let \(Y\) be the external
layer of that square.
Under \(\mu_j\) we claim
\begin{equation}\label{eq:61}
                       \sum_{s,t} I(X_{s,t};Y)=o(k^2).
\end{equation}
Here \(I\) is mutual information as in~\S\ref{sec:7}. We group the
translation positions by their two residues modulo \(D\), where
\(D\) is a multiple of three of size \(C_0\log k\), chosen sufficiently
large that gaps of \(D\) less the fixed support diameter in
\eqref{eq:60} give error at most \(\delta=C k^{-1/2}\). There are at
most \(D^2\) groups. In one group regard each horizontal row
of indicators as one word. The sum of the entropies of these
words exceeds their joint entropy by at most
\[
             (\#\text{words})\,h_2(\delta)
                         +(\#\text{indicators})\,\delta\log 2,
\]
by separating each word from all previous words in~\eqref{eq:60}
and using the coupling entropy bound of~\S\ref{sec:7}. Within a word
the same estimate separating each bit from its predecessors
adds at most \((\#\text{indicators})(h_2(\delta)+\delta\log 2)\).
The sum of the individual mutual informations with \(Y\) is
at most this total entropy excess plus \(H(Y)=O(k)\) per group,
by conditional subadditivity. Summing proves~\eqref{eq:61}.

Suppose \(\mu_j=\alpha \sigma+(1-\alpha)\sigma'\) for two
DLR laws and \(0<\alpha<1\). If \(\sigma(E)\ne\mu_j(E)\),
for every square containing the support of \(E\), the expected
absolute conditional deviation
\[
             \mathbb E_{\mu_j}|\mu_j(E\mid Y)-\mu_j(E)|
                    \ \ge\ \alpha|\sigma(E)-\mu_j(E)|
\]
follows from the common finite specification. Indeed, integrate
the absolute deviation over the \(\alpha\sigma\) part alone
and move the absolute value outside the integral. For a translate
by \(v=(s,t)\) inside a given square, first apply the inequality
to the unshifted event in the square shifted by \(-v\). Translating
back requires only periodicity of \(\mu_j\), with no assumption of
invariance on \(\sigma\). The variation inequality of~\S\ref{sec:7}
and Jensen now give
\[
 I(X_{s,t};Y)\ge 2\alpha^2|\sigma(E)-\mu_j(E)|^2 .
\]
This contradicts
\eqref{eq:61}, since the number of those translates is of order \(k^2\).
Consequently \(\sigma=\mu_j\) on all local events. This proves
extremality and completes Theorem~\ref{thm:8}.\qed

\section{Classification of periodic Gibbs measures}\label{sec:16}

We first classify laws invariant under some finite-index sublattice.
Section~\ref{sec:18} will establish the required invariance for an
arbitrary Gibbs measure.

\begin{theorem}\label{thm:9}
For \(z>z_c\), every periodic DLR law is a convex
combination of the three laws in Theorem~\ref{thm:8}.
\end{theorem}

\begin{proof}
We first show that the equal mixture \(\nu\) in~\S\ref{sec:15}
is the only law invariant under \emph{all} translations and satisfying
DLR. The tensor argument in Lemma~\ref{thm:3} remains valid in this
interval. The unrestricted normalization of the \(3l\)-by-\(3l\)
torus is now \(3+O(e^{-cl})\) by~\eqref{eq:58} and Theorem~\ref{thm:1}.
When embedding open strips or pieces into cycles in that lemma
use one to three vacant columns so the circumference is divisible
by three. This changes the exponential-in-\(h\) bounds by at
most another such factor. Thus the polynomial bounds and~\eqref{eq:17}
are unchanged up to constants.

We need exponential concentration of \emph{ordinary} local translate
averages as in~\S\ref{sec:6.2}, despite the three leading modes.
The point is to sample at a spacing coprime to 3. Over three such
steps the leading modes cycle through all three labels, so that
centering cancels their first-order contribution up to a vanishing
error.

Fix a bounded real local function \(f\). Its stationary chain mean
\(m_n\) tends to \(\nu(f)\) by~\S\ref{sec:15.1}. Let \(b\) be an
integer larger than the vertical span of the support and coprime
to 3. Grouping consecutive translates along a column by their centers
modulo \(b\) gives, in each class, blocks of \(b\) steps starting at
the lowest row of the corresponding support. After omitting at most
two incomplete end blocks we obtain the following matrix \(J(t)\)
on the row endpoints. Each product of \(b\) transitions \(P\) is
weighted by \(\exp(t(f-m_n))\) on the block and summed over its inner
rows. Then \(J(0)=P^b\),
\[
        |J'(0)|\le C P^b,\qquad
        \|J(t)-P^b-tJ'(0)\|\le C t^2\quad (|t|\le1),
\]
where the first bound is entrywise. These bounds follow by
positivity, Taylor expansion and \(\|P\|=1\).

Let \(\Pi\) project onto the leading space with its ordered real
basis \(\Omega_{j,n}\). In that
basis \(\Pi P^b\Pi=S+O(e^{-cn})\), \(S_{j,l}=\mathbf{1}_{l=j+b}\).
The compression of \(J'(0)\) has the form
\(\operatorname{diag}(\delta_j) S+o(1)\), where the \(\delta_j\)
are uniformly bounded and \(\sum_j\delta_j=o(1)\). Indeed the
off-pattern entries are \(o(1)\) by~\eqref{eq:59} and
\[
           |u_j^{\mathsf T}J'(0)u_l|
                  \le C u_j^{\mathsf T}P^b u_l=o(1)
                       \quad(l\ne j+b).
\]
The sum assertion follows from~\eqref{eq:50} and
\(v^{\mathsf T}J'(0)v=0\). Since \(P\) preserves both spaces
and \(S\) is a three-cycle,
\[
             \|\Pi (J(t)^3)'|_{t=0}\Pi\|=o(1)
\]
by adding the three cyclic conjugates of the diagonal part.
In the decomposition by \(\Pi,1-\Pi\) the four block norms
of \(J(t)^3\) are therefore bounded by the entries of
\[
          \begin{pmatrix}
            1+o(1)|t|+Ct^2&C|t|\\
            C|t|&q^{3b}+C|t|
          \end{pmatrix}.
\]
Here the upper left constant term uses the contraction itself.
For small \(|t|\) this gives
\(\|J(t)^3\|\le1+o(1)|t|+C' t^2\), by the two-dimensional
eigenvalue formula. The errors are uniform over block locations
by translation invariance.

On the \(3l\) torus use this estimate in a string of \(k\)
such blocks with \(k\) proportional to \(l\) and \(kb\) at
most half the period, as needed in a small central square.
The moment numerator is
\(\operatorname{tr}(J(t)^k P^{3l-kb})\), where \(n=3l\).
The last factor has bounded trace norm by~\eqref{eq:58}, and up to
two leftover factors of \(J(t)\) have bounded norm. The
denominator \(\operatorname{tr}P^{3l}\) tends to 3.
For either sign of small fixed \(t\) the exponential Markov
bound gives probability at most \(C e^{-c l}\) for a fixed
positive deviation of the block average. Taking a union over
classes and columns gives the concentration assertion of~\S\ref{sec:6.2}.

We can now use the tiling proof of Lemma~\ref{thm:4} verbatim for a
fully translation-invariant DLR law, with the large tiling
parameter \(N\) a multiple of three in the lower bound there.
It gives the asserted uniqueness under all translations.
The finite average of translates of any periodic DLR law
\(\sigma\) over its period quotient is therefore \(\nu\).
If the quotient has size \(d\), its identity term gives
\(\sigma\le d\nu\). Thus every label of positive \(\sigma\)-mass
retains a positive contribution from \(\sigma\) after conditioning.
Upon conditioning this finite convex decomposition of \(\nu\) on
each event \(J=j\) of~\S\ref{sec:15.2}, all positive-weight conditional
terms are DLR since the event is measurable off finite sets.
By Theorem~\ref{thm:8} each such term equals \(\mu_j\). Applying this
to the identity translate gives
\(\sigma=\sum_j \sigma(J=j)\mu_j\), as claimed.
For an infinite translation orbit a limiting spatial average
need not retain any positive weight on the original measure.
\end{proof}

\contentsgroup{Arbitrary exterior conditions}
\section{A uniform finite-volume bound below the threshold}\label{sec:17}

We return to the finite-volume assertion of
Theorem~\ref{thm:A}\textup{(i)}. Uniqueness from Theorem~\ref{thm:5}
controls a fixed window as the boundary recedes. Here a single
coupling must work at every depth in a region that may have holes.
We shall explore inward from the exterior, measuring depth by
\(d_\Lambda(v)\), the maximum-norm distance from \(v\) to \(\Lambda^c\).

\begin{theorem}\label{thm:10}
For each \(0\le z_0<z_c\) there are \(C,c,\delta>0\) with the
following property. On any finite \(\Lambda\subset\mathbb Z^2\)
give the sites activities \(z_v\in[0,z_0]\) satisfying
\(|z_v-z_w|\le\delta\) on each edge in \(\Lambda\).
Any two laws satisfying this same specification in \(\Lambda\)
admit a coupling \((X,Y)\) such that
\begin{equation}\label{eq:depth}
       \Pr(X_v\ne Y_v)\le C e^{-c d_\Lambda(v)}
                        \qquad(v\in\Lambda).
\end{equation}
In particular these activities on the whole plane give a unique
Gibbs measure.
\end{theorem}

Here a filling has weight equal to the product of its occupied
site activities. The bound concerns distance to the entire
complement, including common pins. Summing over any window bounds
the total variation of its joint laws. For \(Q_d\) and any fixed
\(0<\theta<1\) this gives an exponential bound on
\(Q_{\lfloor\theta d\rfloor}\). We first work at a constant
\(0<z<z_c\). Only two finite comparisons will be needed for the
coupling, which allows the extension to varying activities.

\subsection{Long rectangles}\label{sec:17.1}

To stop disagreements from advancing through a corridor we shall
try to match a whole crossing. Its length grows with the scale of
the construction and may be much larger than the width of the
unobserved strip around it. We therefore need a comparison on long
rectangles, including rectangles consisting of a single row segment.

Let \(A_t\) denote a coordinate rectangle \(A\) enlarged by \(t\)
in the maximum norm, with inner boundary \(\partial A_t\).
For \(b\ge1\) let \(\mathcal P(b)\) be the following assertion. For every
fixed \(C_0,p>0\) and all rectangles of side lengths at most
\(C_0 S^b\), every law \(\xi\) satisfying DLR in \(A_S\) obeys
\begin{equation}\label{eq:62}
                 \|\xi|_A-\nu|_A\|_{\rm TV}\le C_p S^{-p}.
\end{equation}
Here \(\nu\) is the unique plane law of Theorem~\ref{thm:5}. Constants
in this section may depend on \(z,b,C_0,p\).

We first reduce \(\mathcal P(b)\) to a likelihood estimate.
For \(Y\) the spins on \(\partial A_{\lfloor 3S/4\rfloor}\)
it suffices that for every fixed \(\alpha>0\)
\begin{equation}\label{eq:63}
 \xi\left\{\log\frac{\xi(Y)}{\nu(Y)}>\alpha S\right\}
                          \le C_p S^{-p} \qquad\text{for all }p>0.
\end{equation}
Here and below a probability evaluated at a random word means
its probability mass at that word. In~\eqref{eq:63} one may also replace
the boundary by any of the adaptive circuits of~\S\ref{sec:7.2} enclosing
\(A_{\lfloor S/2\rfloor}\) inside \(A_S\), using the probability
of the entire record.

For the reduction, let \(U\) be the spins of \(A\) and put
\[
 d_U(t)=\|\mathcal L_\nu(U,\partial A_t)
              -\mathcal L_\nu(U)\otimes\mathcal L_\nu(\partial A_t)
                                                        \|_{\rm TV}.
\]
For \(S/8\le t\le S/2\), trimming \(R\) from each end of
each side as in~\S\ref{sec:7.2} gives the same four gaps provided \(R<t/3\).
There are still at most \(8R\) missing steps. The separated-set
bound~\eqref{eq:25} becomes \(C S^{B_0}e^{-c R}\) for a fixed \(B_0\)
by~\eqref{eq:20}. This works for any inner set in \(A_{t-R}\).
The path construction in~\eqref{eq:23} uses just the missing steps
and free rectangles along them, so all its constants for
these four gaps remain independent of the lengths of the
retained segments.

Applying the signed-measure argument of~\eqref{eq:26} conditionally
on \(U=u\) and averaging with weights \(\nu(U=u)\), we see that
the average variation distance for the retained segments alone is their
joint-to-product distance with \(U\). Thus
\[
 d_U(t+R)\le(1-\delta)d_U(t-R)
                    +\delta C S^{B_0}e^{-cR},\qquad
                 \delta=\tfrac12 e^{-\epsilon R}.
\]
There is no factor for the number of inner words. Iterating with
\(R=\lceil D\log S\rceil\) exactly as for~\eqref{eq:27}, from \(S/8\)
to \(t_0=\lfloor S/4\rfloor\), gives \(d_U(t_0)=O_p(S^{-p})\)
for every \(p\). This is the mean variation distance of the
conditional law of \(U\) given \(\partial A_{t_0}\) to its
marginal. For fixed \(p>0\) let \(E_0\) be the set of these
boundary words for which the distance exceeds \(S^{-p}\).
For any fixed \(B_1>0\), \(\nu(E_0)\le e^{-a_0}\) for large
\(S\), where \(a_0=B_1\log S\), by using a large enough power
in the mean bound.

As in~\eqref{eq:28}--\eqref{eq:30}, we construct events \(E_j\) on \(A_{t_j}\) with
\[
 a_{j+1}=2a_j,\qquad R_j=\lceil D_1a_j\rceil,\qquad
                       t_{j+1}=t_j+3R_j+2 .
\]
The only geometric changes are the rectangle in place of the
square and the bound \(C S^{B_0}e^{-cR_j}\) in place of
\eqref{eq:25}. In particular the four sides are still mutually separated
after trimming. Taking \(c D_1>5\), then
\(\epsilon D_1<1/8\), and \(B_1\) sufficiently large gives
\[
       \nu(E_{j+1})\le e^{-a_{j+1}},\qquad
       \xi(E_{j+1})\ge\xi(E_j)-2e^{-\eta_1 a_j}.
\]
Only the finite DLR equations within \(A_S\) are needed since
the paths remain in the free band and the interior law given
each recorded polygon is common. Stop at the first \(J\) with
\(a_J\ge\kappa S\), where \(0<\kappa<1/[16(3D_1+5)]\).
Then \(a_J<2\kappa S\) and
\[
 t_J\le S/4+(3D_1+5)\sum_{j<J}a_j
     < S/4+2(3D_1+5)\kappa S < S/2 .
\]
Since \(R_j\le(t_{j+1}-t_j)/3\), the bands of half-width
\(R_j/2\) about \(\partial A_{t_{j+1}}\) lie in \(A_S\). Choosing
\(B_1\) so that \(B_1\eta_1>p+1\) makes the total loss
\(O(S^{-p})\). By~\eqref{eq:63} with \(\alpha=\kappa/2\), and the
common conditional inside the record,
\(\xi(E_J)\le e^{\alpha S-a_J}+O(S^{-p})\).
Hence \(\xi(E_0)=O(S^{-p})\). The common DLR law given
\(\partial A_{t_0}\) now gives~\eqref{eq:62}.

For \(b=1\) the adaptive circuit allowed in~\eqref{eq:63} can be
obtained by the unpinned construction of~\S\ref{sec:7.2} on the
boundary at \(\lfloor 3S/4\rfloor\). Its length is at most \(C S\),
with at least \(S/5\) room on each side for large \(S\).
The construction uses displacements \(O(M)\) for its fixed
block length \(M\). In the argument following~\eqref{eq:24} we
can thus allow an entropy cost per unit length of less than
\(\alpha/(4C)\). Reserving \(O(M)\) steps at each
corner and each remainder still costs \(O(M)\). The same
bounded-increment estimate gives an exceptional probability
\(e^{-c_\alpha S}\). This proves \(\mathcal P(1)\).

Now \(\mathcal P(b)\) implies \(\mathcal P(b+1/2)\).
We prove~\eqref{eq:63} on the fixed boundary for the larger rectangles.
Splitting each side into runs of length at most \(\lfloor S^b\rfloor\)
and counting each corner once gives \(O(S^{1/2})\) runs. In a run
of \(m>S^{1/8}\) remaining sites the middle is revealed first,
leaving \(\lfloor\eta m\rfloor\) sites at either end, for fixed small
\(0<\eta<1/4\). The same rule applies recursively at each end until
the remaining run has size at most \(S^{1/8}\), when it is revealed
all at once. This deterministic order visits each site only once.

For every common past, the middle in a nonterminal step has
a free buffer at least \(\lfloor c_\eta m^{1/b}\rfloor\).
Indeed earlier observations on the same or perpendicular
sides are separated from it by the end lengths, the opposite
side is at distance at least \(S\), and the outer edge is
at distance at least \(S/5\). The bound \(m\le S^b\)
allows a fixed small \(c_\eta>0\). By \(\mathcal P(b)\) and
the triangle inequality the two conditional middle laws have
variation distance less than any fixed inverse power of \(S\)
for large \(S\), since \(m>S^{1/8}\). For distributions
\(P_0,Q_0\), the \(P_0\)-probability that their log ratio
exceeds 1 is at most
\(\|P_0-Q_0\|_{\rm TV}/(1-e^{-1})\). Thus, except on an event
smaller than any inverse power even after summing over the
polynomially many steps, every such middle log ratio is at most 1.
Terminal log ratios are at most \(C S^{1/8}\) by~\eqref{eq:24}.
There are at most \(C S^{b\log 2/\log(1/\eta)}\) steps in
a run by the binary recursion. With \(\eta\) small enough that
the exponent is below \(1/8\), the chain rule bounds the total
log ratio outside the exceptional event by \(O(S^{3/4})\).
This gives~\eqref{eq:63} and proves the implication. In particular
\(\mathcal P(3)\) holds.

\subsection{Joining two already matched squares}\label{sec:17.2}

Consider a straight gap \(I\) of \(m\) sites between two
parallel faces with common observed spins, at a location
where the transverse distance to any other observations or
noncommon exterior data is at least \(m\). The two laws
satisfy DLR in this free corridor. The conditional laws on
the gap can be coupled to agree on the entire gap with
probability at least
\begin{equation}\label{eq:64}
                   \exp(-C(1+\log m)^\beta),\qquad
                      \log 2/\log 3<\beta<1.
\end{equation}
Here \(\beta\) may be fixed once. The observations on the two
faces include the immediate neighbors along the faces of the
two endpoints of the crossing.

For a remaining run of length \(l\) above a large fixed cutoff
\(l_0\), a maximal coupling of the middle leaves
\(\lceil l^{1/3}\rceil\) sites at each end. On agreement the same
construction applies successively to the two ends, with the first
included in the conditioning for the second. On failure we complete
the sampling with the respective conditionals. Each middle has a free buffer of width
\(\lfloor l^{1/3}/2\rfloor\). Previous observations along the line
are beyond the two ends, and the original transverse clearance
is at least \(m\). Thus \(\mathcal P(3)\) and the triangle inequality
give conditional probability at least \(1/2\) of matching the middle,
uniformly over past values. A terminal run can be matched on the
all-vacant word with probability at least \((1+z)^{-l_0}\), by
successive vacancy conditionals. This last argument also works if
one of the two laws forces a site vacant.

The negative log of the guaranteed success probability therefore
satisfies the upper recursion
\[
       D_l\le\log 2+2D_{\lceil l^{1/3}\rceil}\qquad(l>l_0).
\]
Only conditional probabilities along successful histories are
multiplied. Induction gives~\eqref{eq:64} since \(2/3^\beta<1\).
The sampling order may equivalently be fixed in advance, using
the same recursive partition regardless of the outcomes.

\subsection{An exploration from the exterior}\label{sec:17.3}

A single crossing may have a small chance of success. To allow
many trials while keeping room around each, we place large squares
at the vertices of a grid and leave a narrow gap between neighboring
squares. For a large fixed odd \(m\) let \(a=m^2\), \(L=2a+m+1\).
The grid has spacing \(L\) and the origin is a cell center. Its
vertices are lattice sites since \(L\) is even. At each vertex \(v\)
the test region is \(v+Q_a\), leaving \(m\) sites on each parallel
straight crossing between neighboring squares.

Let \(\xi,\zeta\) be two laws satisfying DLR in a finite region
\(\Lambda\). We regard the cells as closed squares in the coordinate
plane. A cell is initially reached if its closed \(2L\)-neighborhood
in the maximum norm contains a lattice site outside \(\Lambda\).
Only finitely many cells remain unreached, and all tests incident
to these cells, including their buffers, lie inside \(\Lambda\).

An unexamined edge separating a reached cell from an unreached one
is tested as follows.
\begin{itemize}
\item The endpoint squares are coupled one at a time, skipping
  any already tested. A vertex failure means that the two words
  at that square differ.
  At every such test the conditional failure probability
  is at most \(\epsilon\), as small as desired by choosing
  \(m\) large. Indeed the square has a free buffer of
  \(\lfloor m/4\rfloor\), so~\eqref{eq:62} for \(b=3\) applies.
  Other vertex squares are at least \(m+1\) away. A previous
  crossing incident to the vertex would already have required
  its test, and nonincident crossings stay far away by the
  offsets below.
\item If either endpoint failed, the edge fails. Otherwise the
  candidate crossings lie in the middle half of the facing sides,
  at transverse offsets of absolute value at most \(a/2\) and
  separated by \(3m\). We try them \emph{in order from the reached
  cell toward the unreached cell}, stopping at the first entirely
  matching word. There are at least \(c m\) possible
  trials. Each gap has the buffer in~\S\ref{sec:17.2}. The
  endpoints lie at least \(a/2\) from the corners of matched
  faces, previous trials on this edge are at least \(3m\) away,
  and strips for different edges stay apart by at least \(a/2\)
  outside the vertex squares. Even if previous trials disagree,
  every neighbor of this gap is free or commonly prescribed.
  Conditional on the history, the probability all trials
  fail is at most
\[
             \big[1-\exp(-C(1+\log m)^\beta)\big]^{c m}
                        \le\epsilon
\]
  for \(m\) sufficiently large. This follows by multiplying
  successive conditional bounds since
  \(m\exp(-C(1+\log m)^\beta)\to\infty\). Failure of all trials
  counts as one crossing failure. A matching crossing makes the edge succeed.
\item A failed edge brings the cell on the other side into the reached
  set. The exploration ends when no unexamined edge separates the two sets.
\end{itemize}

There is a small point concerning the marginals. The next available
edge is chosen by a deterministic rule on the joint history. Thus a
history need not be a cylinder event for either configuration alone.
At each square or crossing trial we maximally couple the two word
laws, computing each from that configuration's own recorded values.
This distinction is essential for preserving the marginals.

Indeed, for a bounded test \(f\) of the first configuration, let
\(C_h\) be the cylinder specifying its recorded values at history
\(h\) and let \(M(h)=\xi(f\mid C_h)\) under the original law. At a
nonterminal \(h\) the next site set \(S=S(h)\) is fixed. If \(K_h(u,v)\)
is the joint kernel of the next two words and \(h(u,v)\) the extended
history, the first marginal of this kernel gives
\[
 \begin{aligned}
 \sum_{u,v} K_h(u,v) M(h(u,v))
 &=\sum_u \xi(\omega_S=u\mid C_h)
                \,\xi(f\mid C_h,\omega_S=u)\\
 &=M(h).
 \end{aligned}
\]
Only positive-mass terms are needed. Thus \(M\) is a martingale
on joint histories, starting at \(\xi(f)\). There are finitely
many possible tests and none is repeated. At termination the coupling
of the remaining cylinder conditionals described below gives first
conditional expectation \(M(h)\). Averaging recovers \(\xi(f)\), and
the same calculation gives the second marginal \(\zeta\).

\paragraph{Where disagreements can occur.}
At termination all edges between reached and unreached cells
have succeeded. We describe the separating curves explicitly,
since a region can have several boundary components. A deformation
of the grid preserves its incidence relations and, outside the vertex
squares, moves each separating edge to its matching crossing while
leaving the other edges fixed. More precisely, in the strip between
two squares an increasing piecewise linear change of transverse
coordinate sends zero to the chosen offset and fixes all coordinates
of absolute value at least \(3a/4\). The strips of change are disjoint.
Inside each vertex square the boundary homeomorphism extends radially
from its center, linearly along each ray. The resulting homeomorphism
of the plane moves points by at most \(a/2\) in maximum norm.

The image of the interface is covered by matched vertex squares
and matched crossings. For a lattice path the whole square acts as
a barrier. A lattice edge meeting a closed vertex square has
an endpoint in it, since the sides have integer coordinates and
each coordinate changes by at most one. Outside the squares the crossings are lattice edges,
which no other lattice edge crosses. Thus a path from an unreached
cell to a reached cell in the deformed grid must visit an observed
agreement. Every failed vertex square is incident to a reached cell
and no separating edge, so all its incident cells are reached.
Failed trials on a separating edge are on the reached side of the
matching crossing, by the order of trials. On an examined edge
that no longer separates, both cells are reached. These facts put
all discordant observations on the reached side.

Given each configuration's own recorded values, every unobserved
connected component on the unreached side lies in \(\Lambda\) and
has a common observed boundary. Its conditional law is therefore
the same finite Gibbs kernel in the two configurations. Sampling
these components identically before completing the two conditional
laws gives the terminal coupling in the martingale argument and
ensures agreement simultaneously at all sites on the unreached side.

\paragraph{Cost of reaching a site.}
If a site \(v\) with \(d_\Lambda(v)>10L\) disagrees, some reached
cell in the original grid lies within \(2L\) of it. There are
boundedly many candidate cells. One has a simple dual path of
failed edges to an initially reached cell of length
\(l\ge d_\Lambda(v)/(2L)\), by the definition of the initial set
and the displacement bound. For a prescribed path, at least
\(l/4\) distinct failures occurred among its crossing tests and
incident vertex tests, since a vertex accounts for at most four
edges. There are at most \(3l\) candidates, counting the family of
trials on an edge as one crossing test. For any fixed set of \(k\)
tests we may stop just before the next member is performed.
Its conditional failure probability is at most \(\epsilon\), and
if the exploration ends before all \(k\) tests occur, the event
in question is impossible. Iteration thus bounds the probability
that all occur and fail by \(\epsilon^k\), without summing over
orders. There are at most \(4^l\) paths per starting cell, each
contributing at most \(2^{3l}\epsilon^{l/4}\). The resulting sum
gives~\eqref{eq:depth} for \(32\epsilon^{1/4}<1\), after increasing
\(C\) for small depths.

\subsection{Uniformity and varying activities}\label{sec:slow}

The path count requires only the preceding choice of \(\epsilon\).
All dependence on the activity enters through the probabilities of
matching a vertex square and the middle of a run, together with the
elementary vacancy bound at the ends. For fixed \(l_0,m\) the first
two comparisons involve finitely many rectangles. In each case we
maximize the total variation distance between the indicated word
laws over pairs of legal boundary conditions on the buffered rectangle.
\begin{itemize}
\item For a vertex square with its \(\lfloor m/4\rfloor\) buffer,
the maximum must be less than \(\epsilon\).
\item For the middle of each run \(l_0<l\le m\) with its
\(\lfloor l^{1/3}/2\rfloor\) buffer, it must be less than \(1/2\)
in both orientations.
\end{itemize}
These tests suffice even after observations outside the buffer,
by mixing over exterior words. The terminal runs have a uniform
success bound \((1+z_0)^{-l_0}\). Thus the bound on failure of all
trials depends only on \(z_0,l_0,m\) and falls below \(\epsilon\)
for \(m\) sufficiently large after \(l_0\) has been fixed.

For each constant \(z\in[0,z_0]\), the two strict tests hold for
suitable \(l_0\) and all sufficiently large odd \(m\), by
\(\mathcal P(3)\) or, at zero, by vacancy. For any such pair of
sizes large enough also for the trials, the maxima are continuous
in the finitely many activities, since the empty filling gives
a denominator at least one and there are finitely many boundary
words. Hence the same sizes work for constant activities in a
neighborhood of \(z\). A finite subcover gives~\eqref{eq:depth}
with uniform constants for \emph{constant} activities in
\([0,z_0]\).

Applying this uniform estimate to the buffered rectangles themselves
and summing over their target sites bounds the errors
by \(C(2m^2+1)^2 e^{-c' m}\) and \(Cl e^{-c'l^{1/3}}\), respectively.
We can now choose a \emph{single} cutoff \(l_0\) and mesh parameter
\(m\) for the whole interval with strict slack in both tests.
By uniform continuity the tests still hold if on each buffered
rectangle the activities are sufficiently close to some constant
in the interval. These rectangles have bounded internal graph
diameter, so a sufficiently small edge oscillation \(\delta\)
ensures this condition, using the activity at any one of their
sites. The constant may differ from one rectangle to the next.
The same exploration proves~\eqref{eq:depth}. Exhaustion by boxes
gives existence by compactness and uniqueness by summing the bound
on each fixed window. This proves Theorem~\ref{thm:10}.\qed

For the plane law of Theorem~\ref{thm:10} and bounded tests \(f,g\)
on finite nonempty sets \(F,G\) at maximum-norm distance \(d\ge1\),
\[
 |\operatorname{Cov}(f,g)|\le
 2C\min\{|F|,|G|\}\|f\|_\infty\|g\|_\infty e^{-cd}.
\]
Conditioning outside the \((d-1)\)-neighborhood of \(F\) suffices.
The conditional mean of \(f\) has oscillation at most
\(2C|F|\|f\|_\infty e^{-cd}\) by~\eqref{eq:depth}, while \(g\)
is exterior-measurable. Interchanging the sets gives the other bound.

\section{Periods of arbitrary Gibbs measures}\label{sec:18}

To apply the averaging argument of~\S\ref{sec:16} we need a
finite translation orbit. We will prove that every Gibbs measure
has two prescribed periods. Let \(S_t=\partial Q_t\) and
\(\Delta=\mathbf e_1+\mathbf e_2=(1,1)\). If an extreme measure and its translate were different,
the spins on \(S_t\) would distinguish the two with error tending to
zero. We will find arbitrarily large \(t\) for which the two laws of
the \emph{entire} boundary have a common part of mass bounded away
from zero.
The argument up to the first conclusion in~\S\ref{sec:18.7}
is independent of the identification of the ordered phases.

\begin{theorem}\label{thm:period}
For every finite \(z\ge z_c\), each DLR law is invariant under
\(\mathcal L\). For \(z>z_c\), each has a unique representation
\[
           \mu=\sum_{j=0}^2 p_j\mu_j,\qquad
           p_j\ge0,\qquad \sum_{j=0}^2p_j=1,
\]
where the \(\mu_j\) are the states of Theorem~\ref{thm:8}.
\end{theorem}

To compare the two boundaries we place one halfway across an
annulus of fixed thickness. On the top side, translation by
\(\Delta\) changes the depth of the test from \(m\) to \(m+1\)
and shifts its transverse index by one. On the bottom side the
depth changes to \(m-1\). We first show how to make either
change in a cyclic strip while preserving convergence of a
nonnegative matrix element to zero. The endpoint weights of a
general Gibbs law need not have bounded norms. We will handle
them by restricting the comparison to a set of endpoint pairs
of uniformly positive probability.

\subsection{The strip normalization at criticality}\label{sec:18.1}

Fix a finite \(z\ge z_c\). As \(n\) runs through multiples of
three we retain the bulk normalization, so that inserting a row
will not introduce a circumference-dependent Perron factor.
Here \(\mathsf R\) is the cyclic shift of~\S\ref{sec:1} and \(p=\sqrt z\).
In this notation
\[
 H=H_n,\qquad P=P_n^{\rm bulk}=H/K^n,\qquad P^{\mathsf T}=\mathsf R^{-1}P,\qquad
 \mathcal U(h)=V_n(2-h)\mathsf R,
\]
where \(V_n\) is the normalized transfer of~\S\ref{sec:9.1}.
The transpose is algebraic even at complex arguments. We use
Euclidean operator norms. The properties needed here are
\begin{equation}\label{eq:strip}
 \begin{gathered}
 V_n(t)=(-1)^n\mathcal B(t)^nY(t),\qquad
 \|V_n(t)\|\le\varphi\quad (t\in S),\\
 V_n(1)=P,\qquad V_n(2)=\mathsf R^{-1},\qquad
 \mathcal U(0)=I,\qquad \mathcal U(1)=P\mathsf R ,
 \end{gathered}
\end{equation}
with \(S=\{1/2<\operatorname{Re}t<2\}\). All these matrices and
their transposes have a common orthonormal eigenbasis. For
\(z>z_c\) these facts follow from~\S\S\ref{sec:1.1},
\ref{sec:3.1}--\ref{sec:3.2} and~\ref{sec:9.1}.

Here is the extension to \(z=z_c\). As \(z\downarrow z_c\),
\(L\to\infty\) by~\S\ref{sec:2.1}, and the upper-interval functions
have the limits
\[
 r(t)\longrightarrow
 -\varphi^{-1}\frac{\sin(\pi(t-2)/5)\sin(\pi(t+2)/5)}
                       {\sin^2(\pi t/5)},\qquad
 \mathcal B(t)\longrightarrow
 \frac{\sin(\pi(t-1)/3)}{\sin(\pi t/3)} .
\]
Indeed the first limit follows directly from the product for
\(\vartheta\). For the second, the bracket \([t]_3\)
of~\S\ref{sec:3.2} is a constant multiple of
\[
 \sin(\pi t/3)\prod_{j\ge1}
 (1-e^{-2\pi jL/3}e^{2\pi it/3})(1-e^{-2\pi jL/3}e^{-2\pi it/3}).
\]
Their zeros and the multipliers under \(3,iL\) coincide, so their
ratio is constant. The products converge locally uniformly, also
on a disk about \(2\). In particular \(K=Cz/\mathcal B'(1)\)
has a positive finite limit, which defines \(K\) at \(z_c\).
The simple zeros of \(\mathcal B\) and \(1-r\) cancel at \(1\).

For fixed \(n\) the shifted abscissas \(a(t)=r(t+2)\) and
\(b(t)=r(t-2)\) give convergence in~\eqref{eq:2} off possible
singularities. At \(2\) the paired form used below
in~\eqref{eq:paired-entry} removes the singularity. Equivalently,
apply Cauchy's formula on small circles about the removable points.
This gives~\eqref{eq:strip} at criticality, including commutation
with adjoints by passage to the limit. The same circle argument
at \(0\) preserves the zero of order at least \(n\) of \(Y\)
and its bound \(\varphi\) on \(|\operatorname{Re}t|\le1/2\).
Thus for some fixed \(\delta_0>0\) and \(\theta<1\),
\[
             \|Y(-h)\|\le\varphi\theta^n
                  \qquad (|h|\le 2\delta_0).
\]
Indeed Schwarz's lemma to order \(n\) applies on a disk of radius
strictly between \(2\delta_0\) and \(1/2\). Since this is a disk
estimate, the diverging imaginary period causes no loss.

We also need the bulk scale for a free square of side \(l\)
with \(l^2\) sites. Its partition sum satisfies
\begin{equation}\label{eq:free}
           \log Z_l^{\rm free}=l^2\log K+O(l).
\end{equation}
First take \(z>z_c\) and \(6\mid l\). Closing the rows with a
horizontal shift gives the partition sum
\(\operatorname{tr}((HH^{\mathsf T})^{l/2})\) at width \(l\),
since \(H^{\mathsf T}=\mathsf R^{-1}H\). This lies between
\(\|H\|^l\) and \(2^l\|H\|^l\). Emptying seam rows and columns
changes the logarithm by at most \(O(l)\log(1+z)\), since erasing
any \(k\) free spins costs at most \((1+z)^k\) on summing over
preimages. Theorem~\ref{thm:1} therefore gives the limit
\(l^{-2}\log Z_l^{\rm free}\to\log K\) along these sizes.

Now tile a square of side \(N\), a multiple of \(6l\), by
\(l\)-squares for any \(l\). Dropping the seam constraints gives
the product upper bound. Emptying the sites along those seams
gives the reverse bound at a cost of at most
\((1+z)^{C_0 N^2/l}\) for an absolute \(C_0\). After division of
the logarithms by \(N^2\) and passage to the limit \(N\to\infty\),
the error in~\eqref{eq:free} is bounded by \(C_0l\log(1+z)\), so the
same formula holds at \(z_c\) by continuity for fixed \(l\).
This passage uses no gap at criticality.

\subsection{A uniform bound across the shift}\label{sec:18.2}

On the real axis \(\mathcal B\) is real, and it has unit modulus
on \(\operatorname{Re}t=2\). Hence
\(\mathcal B(2-h)\mathcal B(2+h)=1\) near \(h=0\), first on the
imaginary axis and then by analyticity. Since
\(Y(t)^{\mathsf T}=Y(-t)\), the two shifts cancel and
\eqref{eq:5} yields
\begin{equation}\label{eq:pair}
 \mathcal U(h)\mathcal U(-h)^{\mathsf T}
 =Y(2-h)Y(-2-h)=I+Y(-h).
\end{equation}
We may decrease \(\delta_0\) so this identity holds on
\(|h|\le2\delta_0\). The right side is exponentially close to the
identity there. Each factor alone may be large on one side of the
line. Multiplication by a fixed number of physical rows controls
that growth.

More precisely, there is an integer \(\ell\ge2\), independent of
\(n\), for which \(P^\ell\mathcal U(h)\) is holomorphic and
uniformly bounded on a connected open neighborhood of \([0,1]\)
for all sufficiently large \(n\). To prove this, let \(v(t)\)
be an eigenvalue of \(V_n(t)\) in the common basis. The reality
of the entries for real arguments means that
\(V_n(t)^{\mathsf T}=V_n(\bar t)^*\). Thus~\eqref{eq:pair} gives
\[
  \tfrac12\le |v(2-h)|\,|v(2+\bar h)|\le2
                     \qquad(|h|\le2\delta_0)
\]
for large \(n\). In particular \(\log|v|\) is harmonic on that
disk about \(2\).

Suppose \(v(1)\ne0\), and put \(g(t)=\log(\varphi/|v(t)|)\)
on \(S\). Under the map \(\psi_1\) of~\S\ref{sec:3.3}, each
circular mean about zero of the transported nonnegative
superharmonic function is at most \(g(1)\). The derivative
of the map is bounded away from zero on the part of the closed
\(2\delta_0\)-disk in \(\overline S\), for small \(\delta_0\).
Integrating the circular means to radius one gives
\[
      \int_{S\cap\{|t-2|<2\delta_0\}} g(t)\,d^2t\le C g(1).
\]
On this half of the disk, \(\big|\log|v|\big|\le g+\log\varphi\).
Reflection by the preceding product bound now bounds its integral
on the full disk by \(C'(1+g(1))\). Taking harmonic means on
smaller disks gives
\(\log|v(2-h)|\le C''(1+g(1))\) for \(|h|<\delta_0\).
For \(\ell>C''\) the product \(|v(1)|^\ell |v(2-h)|\) is thus
uniformly bounded, and it vanishes when \(v(1)=0\). The common
basis gives the desired bound near \(h=0\), while~\eqref{eq:strip}
covers the rest of the interval.

Either factor may be transposed, or both. Indeed
\[
 (P^{\mathsf T})^\ell=\mathsf R^{-\ell}P^\ell,\qquad
 P^\ell\mathcal U(h)^{\mathsf T}
       =\mathsf R^\ell(P^\ell\mathcal U(h))^{\mathsf T}.
\]
These operations also preserve entrywise positivity whenever
the original product has it.

\subsection{Positivity after two physical rows}\label{sec:18.3}

We claim that \(P^2\mathcal U(h)\) has strictly positive entries
for all sufficiently small real \(|h|\), in a range independent
of \(n\). The difficulty is that \(T(2-h)\) itself can have
negative entries. The normalization near \(2\) is positive and
\(\mathsf R\) permutes the columns, so it suffices to consider \(H^2T(t)\).

For fixed outer words \(A,B\) the matrix element is a sum over
intermediate words \(C,D\) in that order. With \(D_*=\mathsf R^{-1}B\)
and \(v_0\) denoting the coordinate \(v\) in~\eqref{eq:1}, the last factor is
\begin{equation}\label{eq:paired-entry}
 T(t)(D,B)=\mathbf1_{\{D\cap B=\varnothing\}}\,
 (pr)^{|D\triangle D_*|}v_0^{|D\cap D_*|}a^{|D\cap \mathsf R B|}.
\end{equation}
Indeed each pair \(D_i=B_{i+1}=1\) absorbs \(p^2r^2 b=v_0\).
Here \(a=(1-r)/v_0\) and \((r,v_0,a)=(0,1,1)\) at \(2\).
For the two intermediate bits \((c_i,d_i)\) at column \(i\),
define the matrix from \((c',d')\) at \(i-1\) to \((c,d)\) at \(i\)
by
\begin{equation}\label{eq:column}
 \begin{aligned}
 M_i((c',d'),(c,d))
   &=\mathbf1_{\{c'c=d'd=cd=d'c=A_ic=A_{i+1}c=dB_i=0\}}\\
   &\quad{}\cdot z^c p^d(pr)^{|d-B_{i+1}|}
                    v_0^{dB_{i+1}}a^{dB_{i-1}} .
 \end{aligned}
\end{equation}
The condition \(d'c=0\) comes from \(C\cap \mathsf R D=\varnothing\).
Consequently \((H^2T(t))(A,B)=p^{|A|}\operatorname{tr}\prod_i M_i\).

At \(t=2\) call a state at \(i\) good if \(d=B_{i+1}\)
and either \(c=0\), or \(c=1\) with
\(A_i=A_{i+1}=B_i=B_{i+1}=0\). Let \(o_i\) denote the good
state with \(c=0\). Every block of two or three matrices has
only good output columns with nonzero entries, since the preceding
\(d'\) in the last step is forced to be \(B_i\). From any good
input to any good output there is a positive term, obtained by
setting all intervening \(c\)'s to zero and taking the forced
\(d\)'s. All entries are nonnegative.

At each cut use the following basis of row vectors, with \(o=o_i\),
\[
 e_o-\delta\sum_{j\ {\rm bad}}e_j,\qquad
 e_j\ (j\ {\rm good},\ j\ne o),\qquad
 e_j+e_o\ (j\ {\rm bad}).
\]
There are finitely many block types. For a common sufficiently
small \(\delta>0\), each input basis vector maps to a row strictly
positive on every good output and zero elsewhere. Such a row has
strictly positive coordinates in the output basis, since with
\(q\) bad indices
\[
 e_o=\frac{(e_o-\delta\sum_{j\ {\rm bad}}e_j)
                  +\delta\sum_{j\ {\rm bad}}(e_j+e_o)}{1+q\delta}.
\]
Thus all the transformed blocks are strictly positive at \(2\)
and, by continuity, throughout a common real neighborhood.
For any partition of the cycle into blocks of two and three, the
changes of basis cancel in the trace, proving the claim. Additional ordinary
rows preserve positivity since every row of \(P\) has a positive
entry.

\subsection{Inserting and removing a row}\label{sec:18.4}

The five-step identity controls a pairing in which the two spectral
arguments vary together. To insert a row we must be able to vary
one of them alone. As the circumference grows the vectors lie in
spaces of different dimensions, but only scalar pairings enter the
comparison. We can therefore record each coordinate by its mass and
a pair of normalized analytic functions.

Suppose \(a_n(h),b_n(h)\) are holomorphic on a fixed disk about
zero, with uniformly bounded Euclidean norms, and are entrywise
nonnegative for real \(h\) there. Their common dimension at each
\(n\) may grow. If \(a_n(s)^{\mathsf T}b_n(s)\to0\) for every
sufficiently small real \(s\), then
\begin{equation}\label{eq:unpair}
          a_n(s)^{\mathsf T}b_n(t)\longrightarrow0
             \qquad\text{for all sufficiently small real }s,t .
\end{equation}
For coordinate \(j\) let \(c_j^2\) be the mean of
\(|a_{n,j}|^2+|b_{n,j}|^2\) on a circle of radius \(\rho\) strictly
inside the disk. Coordinates with \(c_j=0\)
vanish identically, and the sum of the \(c_j^2\) is bounded.
By Cauchy's formula the remaining pairs
\((a_{n,j}/c_j,b_{n,j}/c_j)\) are uniformly bounded on
\(|h|\le3\rho/4\) and have compact closure in the uniform norm on
\(|h|\le\rho/2\). Giving each pair mass \(c_j^2\) defines a sequence
of finite measures from which every subsequence admits a further
weakly convergent subsequence. In any such limit the integral of
\(f(s)g(s)\) vanishes at every rational \(s\) sufficiently near zero.
By nonnegativity almost every pair satisfies these countably many
equalities simultaneously. Analyticity implies that \(f\) or \(g\) vanishes
identically in the smaller disk. Thus the integral of \(f(s)g(t)\)
is zero there, which proves~\eqref{eq:unpair}.

\begin{lemma}\label{lem:insert}
Set \(m=2\ell\) with \(\ell\) as in~\S\ref{sec:18.2}. For bounded
sequences of nonnegative vectors \(u,v\), suppose
\(u^{\mathsf T}P^m v\to0\) as \(n\to\infty\). Then
\begin{equation}\label{eq:changes}
       u^{\mathsf T}P^{m+1}\mathsf R v\to0,\qquad
       u^{\mathsf T}P^{m-1}\mathsf R^{-1}v\to0 .
\end{equation}
The assertion also holds with \(P,\mathsf R\) replaced by
\(P^{\mathsf T},\mathsf R^{-1}\), and with every matrix tensored with
the identity on any finite auxiliary space, allowed to vary with \(n\).
\end{lemma}

\begin{proof}
Dividing the physical strip into two equal parts allows us to
vary the spectral parameter separately on either side of the cut.
With identity factors on the auxiliary space understood, the two
vectors in~\eqref{eq:unpair} are
\[
 a_n(h)=(P^\ell\mathcal U(h))^{\mathsf T}u,\qquad
 b_n(h)=P^\ell\mathcal U(-h)^{\mathsf T}v .
\]
Sections~\ref{sec:18.2}--\ref{sec:18.3} give the required bounds and
positivity. By~\eqref{eq:pair} the pairing at equal arguments is
\(u^{\mathsf T}P^m(I+Y(-h))v\). The identity term tends to zero
by hypothesis. The remainder does too, since \(\|P^m\|\le\varphi^m\)
and \(\|Y(-h)\|\) is exponentially small. Thus~\eqref{eq:unpair}
with second argument zero gives
\[
              u^{\mathsf T}P^m\mathcal U(h)v\longrightarrow0
\]
for small real \(h\). These scalar functions are uniformly bounded
and holomorphic on the connected neighborhood of \([0,1]\) in
\S\ref{sec:18.2}. Every locally uniformly converging subsequence
there has zero limit by the identity theorem. Normal family
compactness therefore gives convergence to zero at \(h=1\).
Setting the first argument to zero and the second to \(-h\)
gives the same conclusion for the transpose.

Let \(W=P\mathsf R=\mathcal U(1)\). Since \(W,W^{\mathsf T}\) are
nonnegative, bounded and commute with \(P\) and each other, either
can be absorbed into \(v\) in a further application of the argument.
Induction on monomials followed by linearity gives
\[
       u^{\mathsf T}P^m F(W,W^{\mathsf T})v\longrightarrow0
               \qquad\text{for every fixed polynomial }F .
\]
Taking \(F=W\) gives the first assertion. Removing a row calls for
an approximate inverse of \(D=WW^{\mathsf T}=PP^{\mathsf T}\).
For \(L_0>\varphi^2\) the polynomial \(p_k(x)=(1-(1-x/L_0)^k)/x\),
with its removable value at zero, satisfies
\[
 P^m W^{\mathsf T}p_k(D)
    =P^{m-1}\mathsf R^{-1}\big[I-(I-D/L_0)^k\big].
\]
By normality the error in approximating \(P^{m-1}\mathsf R^{-1}\) is
bounded in norm by
\[
        \sup_{0\le x\le\varphi^2} x^{(m-1)/2}(1-x/L_0)^k
                         \longrightarrow0 .
\]
For each fixed polynomial we may first let \(n\to\infty\), and
only then \(k\to\infty\) in this uniform error bound. In particular
we never invert a matrix at a possible zero eigenvalue. Transposing
the scalar pairings gives the other orientation. The estimates use
Euclidean norms and positivity in the coordinate basis throughout,
so they apply with the auxiliary identities as well.
\end{proof}

In a product of finitely many bounded nonnegative matrices we
can make the replacements in~\eqref{eq:changes} one at a time.
At each step all other factors can be absorbed into the two test
vectors. In particular a diagonal event projection may couple all
the auxiliary coordinates without commuting with the row matrices.

\subsection{Weights on the two boundary rings}\label{sec:18.5}

For an arbitrary Gibbs exterior the weights at the two ends of the
strip need not have uniformly bounded norms. We shall restrict the
endpoint pairs in such a way that a positive fraction of the mass
remains and the restricted sum admits bounded test vectors. The
quantity to control is the difference of two logarithmic weights.

With \(m\) as above and \(r\) a large integer let \(s=r+2m\),
\(t=r+m\). Let \(\lambda\) be any law satisfying the specification
in \(Q_{s+1}\) and \(\pi_i\) its marginal on \(S_i\). We identify
a word with the occupied sites of its ring. For \(r<s\) let
\(L_{rs}(x,y)\) be the sum over admissible
fillings of the closed annulus with endpoint words \(x,y\),
giving each filling weight
\[
 K^{-4(s^2-r^2)}
 z^{(|x|+|y|)/2+\sum_{r<i<s}|x_i|},
\]
where \(x_i\) are the intervening words. Each \(S_i\) has \(8i\)
sites. The exponent of \(K^{-1}\) thus counts the intervening sites
and half of each endpoint ring. These kernels compose because an
edge changes the square radius by at most one.

Let \(\alpha_i(x)\) be the partition sum strictly inside \(S_i\)
with boundary \(x\), multiplied by \(z^{|x|/2}K^{-(4i^2+1)}\).
Here \((2i-1)^2+4i=4i^2+1\). With
\(\beta_i(x)=\pi_i(x)/\alpha_i(x)\), the DLR equation inside
\(S_s\) and \(\alpha_r^{\mathsf T}L_{rs}=\alpha_s^{\mathsf T}\)
give the endpoint law
\begin{equation}\label{eq:endpoints}
              \pi_{rs}(x,y)=\alpha_r(x)L_{rs}(x,y)\beta_s(y).
\end{equation}
For an event in the annulus, inserting its indicator in the
kernel gives the corresponding joint probabilities. We write
\[
 w_i(x)=\log\frac{\alpha_i(x)}{\sqrt{\pi_i(x)}},\qquad
 F_i=\mathbb E_\lambda w_i(N|_{S_i}).
\]
For \(i=r,s\) every internally admissible word has positive mass,
and \(|w_i(x)|\le C(i+1)\) uniformly. For \(\alpha_i\), use
\eqref{eq:free} and empty the sites adjacent to the ring. For
\(\pi_i\), impose the word and vacancies on both neighboring
layers at a cost of at most \(\exp(C(i+1))\) by the finite
specification. This explains the extra layer in \(Q_{s+1}\).

We compare the annulus with four cyclic strips. On each side
keep \(i\in I=[-r+4,r-4]\cap\mathbb Z\) and \(0\le j\le2m\).
The second column below lists the sites at depth \(j\). The last
two columns give the row orientation and the change of depth on
translating by \(\Delta\).
\begin{equation}\label{eq:sides}
\begin{array}{c|c|c|r}
 \text{side }a & \text{site} & P_a & \epsilon_a\\ \hline
 \text{top}    &(i,r+j)  &P& 1\\
 \text{right}  &(r+j,i)  &P& 1\\
 \text{bottom} &(i,-r-j) &P^{\mathsf T}&-1\\
 \text{left}   &(-r-j,i) &P^{\mathsf T}&-1
\end{array}
\end{equation}
The transverse index increases by one on every side. On the top
and right the diagonal changes \(i\) by \(-1\) as \(j\) increases,
and on the bottom and left by \(+1\). The four strips have no
mutual edges. There are only \(O_m(1)\) omitted sites, since each
layer at depth \(j\) omits \(8j+28\) sites.

An endpoint word is padded if it vanishes outside the four
retained intervals. Adding four to six consecutive sites to each
interval makes it a cycle of length \(n\) divisible by three.
The endpoint words extend by zeros on the added sites. With these
embeddings we write
\[
              \mathsf M=\bigotimes_{a=1}^4 P_a^m .
\]
For padded \(x,y\), uniformly in \(r\),
\begin{equation}\label{eq:annulus}
             L_{rs}(x,y)\asymp (\mathsf M^2)(x,y).
\end{equation}
Indeed empty the omitted square sites on one side and the extra
cyclic columns on the other. In each case this costs a bounded
factor by the erasure estimate for~\eqref{eq:free}, and leaves
four identical open strips. The normalization exponents
\(4(s^2-r^2)\) and \(8mn\) differ by \(O_m(1)\).

For arbitrary endpoints one still has the upper bound in
\eqref{eq:annulus} after restriction to the four intervals and
zero padding. Indeed, the constraints at the omitted endpoint sites
can be dropped and their half weights bounded by a constant. This restriction map
has bounded multiplicity. Summing the square roots of the
probabilities on each fiber produces vectors of bounded Euclidean
norm by Cauchy--Schwarz. Since \(\|\mathsf M^2\|\le\varphi^{8m}\),
\begin{equation}\label{eq:sum}
    \sum_{x,y}\sqrt{\pi_r(x)}L_{rs}(x,y)\sqrt{\pi_s(y)}\le C_m .
\end{equation}

Under~\eqref{eq:endpoints} set \(D=w_r(x)-w_s(y)\). Then
\[
  \mathbb E D=F_r-F_s,\qquad
  \mathbb E e^{-D}\le C_m,\qquad
  \mathbb E|D|\le F_r-F_s+2C_m ,
\]
by~\eqref{eq:sum} and \(\max(-D,0)\le e^{-D}\).
In particular \(F_r-F_s\ge-C_m\). Suppose also \(F_r-F_s\le B_0\)
for a fixed \(B_0\). Both endpoints are padded with probability
at least a fixed \(\kappa>0\) by vacating \(O_m(1)\) sites.
The first-moment bound thus gives a \(J\) depending only on
\(z,m,B_0\) for which
\begin{equation}\label{eq:good}
 \begin{gathered}
 G=\{x,y\text{ padded},\
     |\lfloor w_r(x)\rfloor-\lfloor w_s(y)\rfloor|\le J\},\\
                  \pi_{rs}(G)\ge\kappa/2 .
 \end{gathered}
\end{equation}
The particular form of \(G\) is important. For a matrix \(N\)
on the four cyclic words put
\[
        \mathcal C(N)=\sum_{(x,y)\in G}\alpha_r(x)N(x,y)\beta_s(y).
\]
The restriction defining \(G\) lets us realize this sum as a matrix
element between bounded nonnegative vectors with an auxiliary identity.
Each nonempty pair of bins \(i,j\) of the two integer parts with
\(|i-j|\le J\) contributes one copy. In that copy the left vector is
\(e^{-i}\alpha_r\) on the padded \(i\)-bin and the right vector is
\(e^i\beta_s\) on the padded \(j\)-bin, both extended by zero. Their
pointwise bounds are \(e\sqrt{\pi_r}\) and \(e^J\sqrt{\pi_s}\),
respectively. Each word occurs in at most \(2J+1\) copies, so
the direct sums have bounded Euclidean norms. An arbitrary
restriction on endpoint pairs would give no such bound.

\subsection{Translating the middle boundary}\label{sec:18.6}

For a set \(S\) we read \(N|_{S+\Delta}\) in the coordinates of \(S\),
so its entry at \(v\) is \(N_{v+\Delta}\). In comparing translates
we write \(\lambda_S\) for the word law with this convention and
\(E+\Delta\) for the event on \(S+\Delta\) corresponding to an
event \(E\) on \(S\).

\begin{lemma}\label{lem:overlap}
For each fixed \(B_0\) there are \(\eta>0\) and \(r_0\) depending
only on \(B_0,z,m\) such that, whenever \(r\ge r_0\) and \(\lambda\)
satisfies DLR in \(Q_{s+1}\),
\begin{equation}\label{eq:overlap}
 F_r-F_s\le B_0\quad\Longrightarrow\quad
 1-\|\lambda_{S_t}-\lambda_{S_t+\Delta}\|_{\rm TV}\ge\eta .
\end{equation}
\end{lemma}

\begin{proof}
Suppose the conclusion fails along a sequence with \(r\to\infty\)
and \(F_r-F_s\le B_0\). By passing to a sequence with overlap
tending to zero, we have events \(E\) on \(S_t\), allowed to vary
with \(r\), such that
\[
               \lambda(E)\to0,\qquad\lambda(E+\Delta)\to1 .
\]
The same \(J\) defines \(G\) in~\eqref{eq:good} along the entire
sequence. On each side of \(S_t\) we retain the transverse indices
\(I_0=[-r+6,r-6]\cap\mathbb Z\) and evaluate \(E\) with all other
bits on \(S_t\) set to zero. This gives a diagonal zero-one matrix
\(\Pi\) on the four cyclic words which ignores all coordinates
outside \(I_0\).

For the unshifted event we have
\begin{equation}\label{eq:original}
                \mathcal C(\mathsf M\Pi\mathsf M)
                   \le C\,\lambda(E\cap G).
\end{equation}
For fixed padded endpoints, emptying the extra cyclic columns and
the untested middle sites costs a bounded factor and leaves every
tested coordinate unchanged. The extension to the square annulus
by zeros at the omitted sites therefore satisfies \(E\), including
the conditions on its corners. The half weights match and the
normalizations are comparable as in~\eqref{eq:annulus}. Summation
with the endpoint weights in~\eqref{eq:endpoints} gives the claim.

Using the signs in~\eqref{eq:sides}, put
\[
 \mathsf M_-=\bigotimes_{a=1}^4(P_a^{m+\epsilon_a}\mathsf R),\qquad
 \mathsf M_+=\bigotimes_{a=1}^4(P_a^{m-\epsilon_a}\mathsf R^{-1}).
\]
A word \(B\) read in translated coordinates is \(\mathsf R B\) in the
original strip coordinates. Thus the two kernels on either side
of this word are
\(P_a^{m+\epsilon_a}(A,\mathsf R B)\) and \(P_a^{m-\epsilon_a}(\mathsf R B,C)\).
In particular \(\mathsf M_-\mathsf M_+=\mathsf M^2\).
For the complement of the translated event,
\begin{equation}\label{eq:translated}
   \mathcal C(\mathsf M_-(\mathrm{Id}-\Pi)\mathsf M_+)
                \le C\,\lambda((E+\Delta)^c\cap G).
\end{equation}
Indeed the retained sites are at depth \(m+\epsilon_a\),
with transverse indices in \(I_0+1\subset I\). After the change
of middle variable \(B\mapsto \mathsf R B\), we empty the extra cyclic
columns and all untested sites of the translated ring. There are
only \(O_m(1)\) such sites, strictly between the endpoint rings
since \(m>1\). The extension by zeros at the omitted square sites
now fails the translated test. This gives~\eqref{eq:translated}
with the same erasure bound. Using the complement here avoids any
assumption on the conditional distribution of the corners given
a long word.

By~\eqref{eq:original}, \(\mathcal C(\mathsf M\Pi\mathsf M)\to0\).
The direct sum of~\S\ref{sec:18.5} allows successive applications
of Lemma~\ref{lem:insert} to the four factors on either side of
\(\Pi\). On the bottom and left the transposed
statement allows shortening with \(\mathsf R\) and lengthening with
\(\mathsf R^{-1}\). We obtain
\(\mathcal C(\mathsf M_-\Pi\mathsf M_+)\to0\).
The complementary term tends to zero by~\eqref{eq:translated}.
Yet~\eqref{eq:annulus} and~\eqref{eq:good} give
\[
  \mathcal C(\mathsf M_-\mathsf M_+)
   =\mathcal C(\mathsf M^2)\ge c\,\pi_{rs}(G)\ge c\kappa/2 .
\]
This contradiction proves the uniform assertion, even for a
different law at every width.
\end{proof}

\subsection{From boundary overlap to periods}\label{sec:18.7}

\begin{proof}[Proof of Theorem~\ref{thm:period}]
Let \(\mu\) be an extreme DLR law. Taking \(\lambda=\mu\) in
\S\ref{sec:18.5}, we have \(|F_i|\le C(i+1)\) for all \(i\ge1\).
There are arbitrarily large \(r\) with \(F_r-F_{r+2m}\le B_0\)
for a fixed \(B_0>2mC\). Otherwise summing along an arithmetic
progression of spacing \(2m\) would contradict the lower bound
on \(F_i\). Lemma~\ref{lem:overlap} gives a positive lower
bound on the overlap along these radii.

Let \(\mu'\) be the image of \(\mu\) under displacement of all
particles by \(-\Delta\), so \(\mu'(E)=\mu(E+\Delta)\). This is also extreme,
since translation is an affine bijection of the DLR set. Both
laws have trivial tail, since conditioning on a tail event of
probability strictly between zero and one would give a proper
DLR decomposition. If \(\mu'\ne\mu\), take a cylinder event \(A\)
with \(\mu(A)<\mu'(A)\), taking its complement if necessary.
For large \(t\) the finite specification for \(A\) inside \(S_t\)
is a common function of that ring under both laws. It is the
conditional expectation of \(\mathbf1_A\) given the spins outside
\(Q_{t-1}\). By the reverse martingale theorem it converges almost
surely under each law to the corresponding constant. Taking the
event that this function exceeds \((\mu(A)+\mu'(A))/2\) now
contradicts the positive overlap for \(t=r+m\). Thus \(\Delta\) is
a period of every extreme law.

The lattice automorphism \(g(i,j)=(-j,i+j)\) sends \(\Delta\) to
\((-1,2)\). Applying the result to the image of \(\mu\) under
\(g^{-1}\) gives the second period. Both vectors preserve
color, and their determinant is three, so they generate
\(\mathcal L\). The DLR set is compact and convex in the local
weak topology. Admissibility is closed and the finite DLR
equations against cylinder tests involve only finitely many
coordinates. By the Krein--Milman theorem this set is the closed
convex hull of its extreme points. Invariance under \(\mathcal L\)
is closed and convex, so it holds for every DLR law, including
at \(z_c\).

For \(z>z_c\) Theorem~\ref{thm:9} now applies to every law,
and Theorem~\ref{thm:8} gives extremality of each \(\mu_j\).
The disjoint events of~\S\ref{sec:15.2} already determine the
coefficients uniquely as \(p_j=\mu(J=j)\). At a site \(v_j\)
of color \(j\), equation~\eqref{eq:57} also gives
\begin{equation}\label{eq:coeff}
                  p_j=\frac{\mu(N_{v_j})-B}{A-B}.
\end{equation}
The denominator is positive by~\eqref{eq:55}.
\end{proof}

At the transition these periods allow us to align successive rows
and compare their entropy rates.

\section{A finite-volume translation estimate}\label{sec:19}

In a finite square the exterior need not have any period. Even
then, a window well inside the square has nearly the same law
as its translate by a fixed vector of \(\mathcal L\). The two
windows here are observed under the \emph{same} law. In particular
this estimate allows distinct supercritical phases to persist
under different boundary conditions.

\begin{theorem}\label{thm:box}
Fix a finite \(z\ge z_c\), \(\boldsymbol a\in\mathcal L\) and \(q\ge1\).
For every law \(\lambda\) satisfying DLR in \(Q_R\), and integers
\(R\ge1\), \(0\le a\le R\),
\begin{equation}\label{eq:box}
 \big\|\operatorname{Law}_\lambda((N_v)_{v\in Q_a})-
       \operatorname{Law}_\lambda((N_{v+\boldsymbol a})_{v\in Q_a})\big\|_{\rm TV}
 \le C_{z,\boldsymbol a,q}\left(R^{-1/2}+
                    \left(\frac{a+1}{R}\right)^q\right).
\end{equation}
In particular the error for any fixed window is \(O(R^{-1/2})\),
uniformly in the exterior.
\end{theorem}

The comparison in Lemma~\ref{lem:overlap} gives a common part of
two boundary laws. To use it quantitatively we will choose a radius
where the predictions of a test and its translate change little
across the annulus. The predictions themselves may still have
large variance, for instance if the boundary detects the phase.
We condition on their rounded values. The cost of doing so is
controlled by how well the inner ring predicts the rounded pair.

\subsection{Choosing the annulus and conditioning}\label{sec:19.1}

For \(\boldsymbol a=\Delta=(1,1)\) let \(D_a(R)\) be the supremum
of the left side of~\eqref{eq:box} over the indicated laws.
Fix \(\lambda\) and a test \(0\le f\le1\) on \(Q_a\), with \(f_\Delta\)
the same test at the translated sites. For sufficiently large \(R\)
with \(R\ge4(a+2)\) we compare the predictions at successive radii,
\[
 \mathcal F_i=\sigma(N_v:v\notin Q_{i-1}),\qquad
 X_i=\mathbb E_\lambda[f\mid\mathcal F_i],\qquad
 Y_i=\mathbb E_\lambda[f_\Delta\mid\mathcal F_i].
\]
These are functions of \(S_i\) by DLR. With \(t=r+m,\ s=r+2m\)
as in~\S\ref{sec:18.5} and \(k=s+2\), there is an integer
\(r\) between \(\lceil R/2\rceil\) and \(\lfloor 3R/4\rfloor\) such that
\begin{equation}\label{eq:choose}
 F_r-F_s\le C,\qquad
 \mathbb E_\lambda\big[(X_r-X_k)^2+(Y_r-Y_k)^2\big]\le C/R .
\end{equation}
Indeed the first differences sum to \(O(R)\) by cancellation,
leaving at most \(2m\) terms at each end, all of order \(O(R)\).
Each difference is at least \(-C_m\). Also
\(\mathbb E(X_r-X_k)^2=\mathbb E X_r^2-\mathbb E X_k^2\) by
the tower property, and likewise for \(Y\). The sum of the two
squared increments in expectation over these radii is at most
\(2(2m+2)\). It therefore suffices to average the nonnegative quantity
\[
 F_r-F_s+C_m+
 R\,\mathbb E_\lambda\big[(X_r-X_k)^2+(Y_r-Y_k)^2\big]
\]
to obtain~\eqref{eq:choose}. All constants are independent of
the particular test and exterior.

To condition on a finite approximation to the predictions let
\(W_i=N|_{S_i}\) and define
\[
 Z=(\lfloor\sqrt R\,X_k\rfloor,\lfloor\sqrt R\,Y_k\rfloor),\qquad
 \widehat Z=(\lfloor\sqrt R\,X_r\rfloor,\lfloor\sqrt R\,Y_r\rfloor).
\]
For each bin \(u\) of positive probability put
\(\lambda_u=\lambda(\,\cdot\mid Z=u)\). These laws still satisfy
DLR in \(Q_{s+1}\), since \(Z\) is read on \(S_{s+2}\).
Let \(F_i^u\) denote the quantities of~\S\ref{sec:18.5} computed
under \(\lambda_u\). The interior partition sums \(\alpha_i\)
are unchanged. Since \(F_i=\mathbb E\log\alpha_i(W_i)+H(W_i)/2\),
averaging over \(Z\) gives
\begin{equation}\label{eq:entropy}
 \begin{aligned}
 \mathbb E[F_r^Z-F_s^Z]
  &=F_r-F_s+\tfrac12\big[I(Z;W_s)-I(Z;W_r)\big]\\
  &\le C+\tfrac12 H(Z\mid W_r)\le C' .
 \end{aligned}
\end{equation}
For the last inequality, \(\widehat Z\) is a function of \(W_r\)
and \(\mathbb E\|Z-\widehat Z\|_2^2\le C''\)
by~\eqref{eq:choose} and rounding. For any integer pair \(J\),
nonnegativity of relative entropy with respect to the law
proportional to \(\exp(-\|j\|_2^2)\) gives
\[
 H(J)\le \mathbb E\|J\|_2^2+
                   \log\sum_{j\in\mathbb Z^2}e^{-\|j\|_2^2}.
\]
For \(J=Z-\widehat Z\) this bounds the required entropy since
\(H(Z\mid W_r)=H(J\mid W_r)\le H(J)\).

\subsection{Using the common part of the ring laws}\label{sec:19.2}

Since \(F_r^u-F_s^u\ge-C_m\) in every bin, for each \(0<\epsilon<1\)
the estimate~\eqref{eq:entropy} allows us to choose \(B_0=B_0(\epsilon,z)\)
so that the bins with \(F_r^u-F_s^u>B_0\) have total probability
at most \(\epsilon\). In each remaining bin the overlap
in~\eqref{eq:overlap} is at least \(\eta>0\) for large \(R\).

The same function \(T\) of a word predicts \(f\) from \(S_t\)
and \(f_\Delta\) from \(S_t+\Delta\), by translation of the finite
specification. Under \(\lambda_u\) the respective means are
\(a_u=\lambda_u(f)\) and \(b_u=\lambda_u(f_\Delta)\). Both rings lie
outside \(Q_{r-1}\) and inside \(Q_{s+1}\). As \(Z\) is
\(\mathcal F_r\)-measurable, \(X_r,Y_r\) remain the predictions
given \(\mathcal F_r\) in each bin. Conditioning these in turn
on the respective rings bounds the two prediction variances
by \(\operatorname{Var}_u X_r\) and \(\operatorname{Var}_u Y_r\).

For a bin with overlap at least \(\eta\), integrate
\((T-a_u)^2+(T-b_u)^2\ge(a_u-b_u)^2/2\) against the pointwise
minimum of the two word laws. It follows that
\[
       \tfrac12\eta(a_u-b_u)^2
       \le \operatorname{Var}_u X_r+\operatorname{Var}_u Y_r .
\]
The right side averaged over \emph{all} bins is \(O(1/R)\).
Indeed the conditional variance is bounded by the squared error
of any constant approximation in the bin. Using \(u/\sqrt R\)
for the two constants bounds this average by
\[
  2\,\mathbb E_\lambda[(X_r-X_k)^2+(Y_r-Y_k)^2]+4/R .
\]
For the exceptional bins,
\(|a_u-b_u|\le D_a(\lfloor R/2\rfloor)\) since their laws
satisfy DLR there. Summing over the bins, applying Cauchy--Schwarz
on those with overlap at least \(\eta\), and taking the supremum
over tests and laws yields
\[
           D_a(R)\le C_{\epsilon,z}R^{-1/2}
                   +\epsilon D_a(\lfloor R/2\rfloor).
\]
With \(\epsilon=2^{-q-1}\) the recurrence can be iterated down to
the first radius at which the size conditions fail. At step \(j\)
the radius is \(\lfloor R/2^j\rfloor\), so the first terms sum to
\(O(R^{-1/2})\) since \(\epsilon\sqrt2<1\). At the stopping step \(j\) we have
\(2^{-j}\le C_{z,q}(a+1)/R\). Bounding the remaining distance
by one gives \(O(((a+1)/R)^q)\), as required.

The rotation \(g\) of~\S\ref{sec:18.7} and its inverse distort
the maximum norm by at most a factor of two. Applying the result
in a rotated square of radius \(\lfloor R/2\rfloor\) to a test
in a square of radius \(2a\) proves the estimate for \((-1,2)\)
when the latter square fits. Otherwise the right side can be
made at least one. Every \(\boldsymbol a\in\mathcal L\) is a fixed
composition of these two translations and their inverses.
Every intermediate test is supported in a square of radius
\(O_{\boldsymbol a}(a+1)\). The triangle inequality gives~\eqref{eq:box}, again
enlarging the constant for small boxes. This proves
Theorem~\ref{thm:box}.\qed

Taking \(R\to\infty\) at fixed \(\boldsymbol a\) in~\eqref{eq:box} gives
a second proof of the period assertion of Theorem~\ref{thm:period}
directly for arbitrary DLR measures.

\begin{corollary}\label{cor:diff-step}
Fix a real local function \(G\) and \(\boldsymbol a\in\mathcal L\), and
write \(\nabla_{\boldsymbol a}G=G-G\circ T_{\boldsymbol a}\), where
\(T_{\boldsymbol a}\) shifts site indices by \(\boldsymbol a\). At \(z=z_c\),
write \(\omega_R(H)\) for the supremum of \(|\gamma_{Q_R}^\eta(H)-\gamma_{Q_R}^{\eta'}(H)|\)
over legal exteriors \(\eta,\eta'\). For any \(\alpha\ge0\), if
\(\omega_R(G)=O(R^{-\alpha})\) then
\(\omega_R(\nabla_{\boldsymbol a}G)=O(R^{-\alpha-1/2})\), and if
\(\omega_R(G)=o(R^{-\alpha})\) then
\(\omega_R(\nabla_{\boldsymbol a}G)=o(R^{-\alpha-1/2})\).
In particular, by critical uniqueness (Theorem~\ref{thm:A}\textup{(ii)}),
for every fixed \(j\ge1\) and \(\boldsymbol a_1,\ldots,\boldsymbol a_j\in\mathcal L\),
\[
 \omega_R(\nabla_{\boldsymbol a_1}\cdots\nabla_{\boldsymbol a_j}G)
 =o_{G,\boldsymbol a_1,\ldots,\boldsymbol a_j}(R^{-j/2}).
\]
\end{corollary}

\begin{proof}
Suppose first \(\boldsymbol a=\Delta=(1,1)\), with \(G\) supported in
\(Q_{a_0}\), and put \(d_G(R)=\sup_\lambda|\lambda(G-G\circ T_\Delta)|\)
over critical DLR laws \(\lambda\) in \(Q_R\). Comparison with a
fixed exterior gives \(\omega_R(\nabla_\Delta G)\le 2 d_G(R)\) by
the triangle inequality. To rescale the test, let
\(L=\lfloor R/3\rfloor\), \(m_R=\min_{\xi\text{ legal}}\gamma_{Q_L}^{\xi}(G)\)
and \(A_R=\omega_L(G)\). For \(R\ge R_0=6(a_0+4)\) we have
\(L\ge a_0\) and \(L+1\le \lceil R/2\rceil-1\le r-1\) for all
\(r\ge\lceil R/2\rceil\), so \(Q_L\) and \(Q_L+\Delta\) lie inside
\(Q_{r-1}\) and inside the interiors of \(S_t\) and \(S_t+\Delta\)
for \(t=r+m\). By DLR inside \(Q_L\) and translation covariance of
the finite specification, the conditional predictions \(X_r,X_k,Y_r,Y_k\)
of \(G\) and \(G\circ T_\Delta\) in~\S\ref{sec:19.1}, as well as the
ring predictor \(T\) on \(S_t\) and \(S_t+\Delta\) in~\S\ref{sec:19.2},
all take values in \([m_R,m_R+A_R]\). If \(A_R=0\) then
\(X_r=Y_r=m_R\) almost surely, so \(d_G(R)=0\).

Fix \(0<\epsilon<1\). We require a box threshold
\(R_*=R_*(\epsilon,a_0)\ge R_0\) sufficiently large that all size
conditions in~\S\ref{sec:19.1}--\S\ref{sec:19.2} (including \(s+1\le R\)
and \(r\ge r_0(B_0,z_c,m)\)) hold for every \(R\ge R_*\). When
\(A_R>0\) and \(R\ge R_*\), replace \(X_i,Y_i,T,a_u,b_u\)
in~\S\ref{sec:19.1}--\S\ref{sec:19.2} by \((X_i-m_R)/A_R\),
\((Y_i-m_R)/A_R\), \((T-m_R)/A_R\), \((a_u-m_R)/A_R\), and
\((b_u-m_R)/A_R\), leaving the exceptional-bin bound
\(|a_u-b_u|\le d_G(\lfloor R/2\rfloor)\) unscaled. Multiplying back
by \(A_R\) on the good bins gives, for every \(R\ge R_*\),
\[
 d_G(R)\le C_{\epsilon,a_0} A_R R^{-1/2}+\epsilon d_G(\lfloor R/2\rfloor).
\]

We can retain the entire sequence of oscillations. For \(p>0\) put
\[
 B_p(G,R)=\|G\|_\infty+\max_{1\le r\le R}r^p\omega_r(G).
\]
Then for each fixed \(\boldsymbol a\in\mathcal L\),
\[
 B_{p+1/2}(\nabla_{\boldsymbol a}G,R)\le C B_p(G,R),
\]
where \(C\) depends only on \(p,\boldsymbol a\) and the support of \(G\).
Indeed, for \(\epsilon 3^{p+1/2}<1/2\) we can absorb the recursive
term after multiplying the recurrence by \(r^{p+1/2}\) and taking
the maximum over \(r\le R\).
Since \(\lfloor r/3\rfloor\ge r/6\) and
\(\lfloor r/2\rfloor\ge r/3\) for \(r\ge R_*\), the first term
costs at most \(C B_p(G,R)\) and the second at most half the
maximum of \(r^{p+1/2}d_G(r)\). Smaller radii cost
\(O_{p,a_0}(\|G\|_\infty)\). Absorption proves the bound for \(\Delta\).

For \(\boldsymbol b=g\Delta=(-1,2)\) with \(g(i,j)=(-j,i+j)\),
define \(Y_v=X_{gv}\) and \(H(Y)=G((Y_{g^{-1}w})_w)\), so
\(H(T_\Delta Y)=G(T_{\boldsymbol b}X)\). Rotation in either direction
costs a constant in \(B_p\), since \(g Q_{\lfloor r/2\rfloor}\subset Q_r\)
and the same holds for \(g^{-1}\). Thus the bound for \(\Delta\)
gives the one for \(\boldsymbol b\). Fixed translations also cost
a constant by recentering, since
\(\omega_r(K\circ T_{\boldsymbol h})\le\omega_{r-\|\boldsymbol h\|_\infty}(K)\)
for large \(r\). Composing the two steps and their inverses covers
every \(\boldsymbol a\in\mathcal L\).

Iteration gives the gain \(j/2\) for \(j\) differences.
For \(p>\alpha\), if \(\omega_r(G)=O(r^{-\alpha})\) or \(o(r^{-\alpha})\),
then \(B_p(G,R)\) is respectively \(O(R^{p-\alpha})\) or
\(o(R^{p-\alpha})\), by splitting off any fixed initial segment.
This gives both assertions. For the last one start with
\(\omega_R(G)=o(1)\) by critical uniqueness
(Theorem~\ref{thm:A}\textup{(ii)} and compactness as in~\S\ref{sec:fixed-windows}).
\end{proof}

\contentsgroup{The critical Gibbs measure}

\section{Critical pressure and response to local fields}\label{sec:response}

Theorem~\ref{thm:period} has reduced the possible orbit of a
critical Gibbs measure to at most three translates. There could
still be three measures with unequal color densities, or several
invariant measures with equal densities. We first determine what
can be learned by varying the activity alone.

Let \(s=\sqrt5\), \(h=\log(z/z_c)\) and let \(\mathfrak p(h)\)
be the limiting log partition function per vertex. By~\eqref{eq:free}
this is \(\log K\) above the transition and at \(z_c\). The same
tiling proof using Theorem~\ref{thm:1} gives the identity below it.
For a square of side \(l\) the error in the log partition function
is \(O(l)\), uniformly near the transition and over all admissible
exteriors, since we can empty a layer of at most \(4l\) sites.
Bounding the particle number by the volume shows that
\(\mathfrak p\) is \(1\)-Lipschitz. We write \(K_c=K(z_c)=e^{\mathfrak p(0)}\).

\subsection{The singular term of the pressure}\label{sec:singular}

Let \(q=Q_0\) be the signed nome of~\S\ref{sec:2.1}, positive above
criticality and negative below. With \(D_q=L\) above and \(D_q=L/2\)
below, we have \(|q|=e^{-2\pi D_q/5}\). The first factors in the theta
products of~\eqref{eq:7} give
\[
 \begin{gathered}
 h=5s q+O(q^2),\qquad Cz=\vartheta'(0)\vartheta(2)^2/\vartheta(1)^3,\\
 \left.\frac{d}{dq}\log(Cz)\right|_{q=0}
   =-2-4\cos(4\pi/5)+6\cos(2\pi/5)=5s\rho_c,\qquad
                     \rho_c=(5-s)/10.
 \end{gathered}
\]
Here and below the prime on \(\vartheta\) denotes differentiation
in its argument. With \(\kappa=2\pi/3\) the contribution of the
pole at \(1\) to the regular part in~\eqref{eq:9} is
\(\log(2\sin(\pi/3)/\kappa)\). Each image at height \(jD_q\),
\(j\ne0\), contributes
\[
 2\sum_{k\ge1}\sin(k\pi/3)\sin(k\alpha_j)e^{-\kappa k|j|D_q}/k
\]
by expansion of the two half-plane logarithms.
Here \(\alpha_j=\pi/3\) except for odd \(j\) below criticality,
when it is \(2\pi/3\). In either case the two nearest first
harmonics sum to \(3e^{-\kappa D_q}=3|q|^{5/3}\), and the remaining
terms are \(O(e^{-2\kappa D_q})\) by absolute summation. Hence
\begin{equation}\label{eq:pressure-critical}
 \mathfrak p(h)=\mathfrak p(0)+\rho_c h+3|h/(5s)|^{5/3}+O(h^2).
\end{equation}

For \(N\) particles in a square of side \(l\) at criticality, log moment
generating functions are differences of log partition functions. The
perimeter estimate implies
\[
 \log\mathbb E\exp(t(N-\rho_c l^2))\le C l+C l^2 |t|^{5/3}
\]
for small real \(t\), uniformly in the exterior. Jensen at \(t=\pm l^{-3/5}\)
bounds the expected density error by \(O(l^{-2/5})\). Exponential Markov at
\(t=\pm c u^{3/2}\) with \(c>0\) small gives the tail bound \(2\exp(C l-c'
l^2u^{5/2})\) for deviations at least \(0<u\le1\). The estimates persist
under arbitrary mixing of exteriors. In a critical DLR law each
color density is constant within its class by periodicity. Thus the
three site probabilities sum to \(3\rho_c\). The common field in
\eqref{eq:pressure-critical} determines their average, leaving open
both the equality of the three densities and the frequencies of
longer words in a row.

\subsection{Local perturbations}\label{sec:field}

Fix a real cylinder test \(f\) and a nonempty finite set \(D_f\)
on which it depends, also for constant tests. Let \(\mathfrak p_f(b)\)
be the critical pressure per vertex when the log weight in a square
\(\Lambda\) is increased by
\(b\sum_{x\in\mathcal L:\,x+D_f\subseteq\Lambda} f_x\).
Tiling by squares of side divisible by three preserves the alignment
of the translates. The bounded finite-range terms crossing a seam
cost at most a constant times its length, and emptying the seam
changes at most this many terms.

If \(\mu\) is a critical DLR law, conditional Jensen at \(b=0\) and the
perimeter error imply
\[
                 \mathfrak p_f(b)\ge \mathfrak p_f(0)+b\,\mu(f)/3.
\]
Indeed \(\mu\) is \(\mathcal L\)-invariant by Theorem~\ref{thm:period}, and
the number of retained translates divided by the volume tends to \(1/3\).
Conversely a one-sided pressure derivative is realized by a critical DLR law.
At differentiability points \(b_j\to0^\pm\), finite-volume derivatives
converge to \(\mathfrak p_f'(b_j)\) by the secant bounds. We average
the box laws translated to the sites of \(\mathcal L\) in their
interiors and pass to weak subsequential limits, first at fixed
\(b_j\) and then as \(j\) tends to infinity. The boundary fraction tends to zero. The DLR kernels of a fixed
finite set see a finite neighborhood and are continuous in \(b\), so the last
limits are critical DLR laws with expectations \(3 \mathfrak p_f'(0^\pm)\).
Such differentiability points exist by convexity, and derivatives there
converge to the corresponding one-sided derivative. This proves
\begin{equation}\label{eq:field}
 \max_{\mu\in\mathcal G(z_c)}\mu(f)-\min_{\mu\in\mathcal G(z_c)}\mu(f)
      =3\big(\mathfrak p_f'(0^+)-\mathfrak p_f'(0^-)\big).
\end{equation}

\section{A row and the critical comparison}\label{sec:critical-comparison}

The rows \(100100\) and \(101000\) in the introduction agree in
density but differ on \(101\). Suppose now that we know the
probabilities of \emph{all} finite words at each position, hence
the law of a whole row. Can two Gibbs measures still differ in how
successive rows are joined? The period \(\Delta=\mathbf e_1+\mathbf e_2\)
lets us ask this question for rows with identical marginals.

We write \(\mathsf R A=A+1\) for the right shift, extended to infinite words
and to laws by pushforward. Thus
\((\mathsf R\psi)(A)=\psi(\mathsf R^{-1}A)\). The first index of the physical matrix denotes the earlier word. In particular~\eqref{eq:2} gives
\[
 H_n(A,B)=p^{|A|+|B|}\mathbf1_{A\cap(B\cup\mathsf R B)=\varnothing},
 \qquad H_n^{\mathsf T}(A,B)=H_n(\mathsf R A,B).
\]
In aligned coordinates \(Z_j(i)=N_{(i+j,j)}\) the physical pair is
\((Z_j,\mathsf R Z_{j+1})\). Indeed after shifting row \(j\) back
by \(j\), position \(i\) of the next aligned word lies at \(i+1\).

\subsection{Entropy of a strip}\label{sec:strip-entropy}

\begin{theorem}\label{thm:row-determination}
For each \(z_c\le z<\infty\) a Gibbs measure is determined by the
law of one specified horizontal row.
\end{theorem}

Let \(\mathsf H\) denote Shannon entropy and \(\mathsf h\) the entropy
per horizontal site of a periodic process on a finite alphabet,
computed by grouping a common period into one symbol and dividing
by its length. For random rows \(X,Y\) and multiples \(N\) of the period,
\[
 \mathsf H(Y_{[1,N]}\mid X_{[1,N]})
           \ge N\{\mathsf h(X,Y)-\mathsf h(X)\}.
\]
Indeed the rate on the right is the one-block entropy of \(Y\)
given its entire past and all of \(X\), divided by the period.
This conditioning gives the lower bound by the chain rule. For
the reverse limiting inequality use a fixed past and a fixed
window of \(X\) except on a bounded end portion, then increase
both. Conditioning on all of \(X\) instead of the matching word
therefore gives the same rate. In particular if \(A,C\) are
conditionally independent given the entire \(B\), conditioning
both finite words on all of \(B\) gives
\[
 \mathsf h(A,B,C)\ge\mathsf h(A,B)+\mathsf h(B,C)-\mathsf h(B).
\]
These facts apply vertically as well. Rates are affine under
ergodic decomposition for the period shift. Its invariant field
lies modulo null sets in the full past, by approximating invariant
events by distant past cylinders. Conditioning the past entropy
formula on this field leaves the rate unchanged. The same argument
applies to factors, whose component laws are the pushforwards of
the joint ergodic laws.

We consider \(t=1\) at any \(z\ge z_c\), and also \(1<t<2\) at
\(z_c\). For a periodic joining \(\lambda\) of legal rows with
marginals \(\pi_{\rm row},\pi'_{\rm row}\), let \(\mathfrak w_t(\lambda)\)
denote the expected log weight per site, averaged over the period,
for the homogeneous \(V_m(t)\) of~\eqref{eq:strip}. The factors are
those of~\eqref{eq:2}, including \(\beta(t)=\mathcal B(t)/(1-r(t))\)
per site with its limiting value at one. Forbidden faces have log
weight \(-\infty\). We claim
\begin{equation}\label{eq:pair-entropy}
 \mathcal F_t(\lambda)=\mathsf h(\lambda)
 -\tfrac12\mathsf h(\pi_{\rm row})-\tfrac12\mathsf h(\pi'_{\rm row})
 +\mathfrak w_t(\lambda)\le0 .
\end{equation}
At this stage a bounded loss at the seam is harmless. Padding
\(N\)-words at both ends with a bounded number of vacancies allows
us to keep the starting residue of each word and make the cycle
length \(m\) divisible by three and by the period. The square roots
of the two marginal probabilities on these padded words give unit
vectors. For the matrix element of \(V_m(t)\) between them, Jensen's
inequality with the joint word law gives a lower bound of
\(N\mathcal F_t(\lambda)-O_t(1)\) on its logarithm. Indeed the entropy
term is half the sum of the two conditional word entropies, and only
the seam affects the weight error. The norm bound \(\varphi\) now
gives~\eqref{eq:pair-entropy}. At equality the matrix element itself
is bounded below by a positive constant independent of \(N\).

\paragraph{The pressure equality.}
For a periodic plane law on independent sets, let \(s\) be the
entropy per vertex and \(\bar\rho\) the mean occupation. Then
\[
                  s+\bar\rho\log z\le\log K
\]
with equality precisely for DLR laws. Indeed rectangular
subadditivity after grouping periods gives the entropy density
and its agreement with the iterated horizontal and vertical rates.
Tiling by fixed period-aligned rectangles in either coordinate
system gives the same density after the integer shear, since the
unused boundary fraction tends to zero. The inequality follows
from nonnegativity of relative entropy against the free law
and~\eqref{eq:free}. For a DLR law conditioning on the neighboring
layer costs only its perimeter entropy. Emptying the inner
boundary costs \(O(l)\) in the log partition function on a square
of side \(l\), giving equality.

Conversely at equality the relative entropy in that square is
\(o(l^2)\). For a fixed conditioning radius we can pack period
translates of a fixed box at positive density, separated by more
than twice that radius. Given the complement of their union the free reference
kernels are independent. The chain rule and conditional
subadditivity bound the total divergence below by the sum of the
expected conditional divergences in the boxes. By convexity we
may shrink the conditioning for each to its fixed surrounding
neighborhood containing the interaction layer. All terms are
equal, hence each vanishes. As the radius increases, martingale
convergence gives the DLR equations.

\begin{proof}[Proof of Theorem~\ref{thm:row-determination}]
By the period assertion of Theorem~\ref{thm:period} the aligned
process is stationary in \(j\), with common row law \(\pi_{\rm row}\).
Let \(H_b^{\rm row}\) be the horizontal entropy rate of \(b\)
aligned rows. The increments decrease to \(s\) by conditioning.
Shifting a fixed number of rows by fixed amounts changes only
boundedly many bits of a word. Since \(V_m(1)=H_m/K^m\), applying
\eqref{eq:pair-entropy} to \((Z_j,\mathsf R Z_{j+1})\) gives
\[
 H_2^{\rm row}-H_1^{\rm row}\le\log K-\bar\rho\log z=s.
\]
Thus \(H_b^{\rm row}=H_1^{\rm row}+(b-1)s\), and every physical
pair attains equality.

Two laws with this same row have the same \(\bar\rho,s\). We can
therefore alternate their blocks of \(b\) aligned steps, identifying
the terminal row of one block with the initial row of the next and
sampling each block conditionally on its initial row. The common
endpoint law gives a consistent two-sided process, periodic in both directions.
Gluing over the whole row adds at least \(bs\) to the horizontal
entropy rate per block. The resulting legal law attains pressure
equality and hence is DLR. Its period \(\Delta\) makes it stationary
by one aligned step. The two prescribed blocks therefore have
identical laws for every \(b\).
\end{proof}

\subsection*{Separating the ordered states without the density formula}
\phantomsection\label{sec:analytic-separation}

\noindent\textbf{Lemma.}
\emph{For \(z>z_c\) the diagonal row laws \(\rho_j^{\rm row}\)
of~\eqref{eq:36} are pairwise distinct.}

\begin{proof}
Any coincidence makes all three equal by cyclicity. A subsequential
plane limit \(\lambda\) of the stationary cylinders
in~\S\ref{sec:12.2} is DLR and has the common row law
by~\eqref{eq:50}. Section~\ref{sec:9.2} gives mixing of this
row law under the shift by three. In any convex decomposition into DLR laws,
the summands are \(\mathcal L\)-invariant by the period assertion
of~\S\ref{sec:18.7}. Row ergodicity forces their row marginals to
coincide, and Theorem~\ref{thm:row-determination} forces the plane
laws to coincide. Thus \(\lambda\) is extreme. Tail triviality
and reverse martingale convergence for a fixed test against a
distant translate give mixing along \(3\mathbf e_2\).

The distinction between the three transported vectors can be seen
by an operator on a fixed interval. More precisely, there are a
finite interval \(I_0\) about zero and a real symmetric matrix \(O\)
on its bits, extended by the identity outside and compressed to legal
words, such that
\[
             \|O-U_n(w)N_0U_n(w)^*\|<1/4
\]
for every sufficiently large multiple \(n\) of three. This follows
by truncating the transport to a fixed neighborhood before
conjugating, since the local terms stabilize
(\S\ref{sec:9.2}). The transported observable has expectations
\(1,0,0\) in the three vectors. Hence the limits
\(m_j=\lim_n\langle\Omega_{j,n},O\Omega_{j,n}\rangle\) exist
and are not all equal. Cross matrix elements tend to zero.

A classical test on three successive physical rows \(a,b,c\) can
record the full matrix. We set \(G_O=0\) unless \(b\) is vacant
on \(I_0\), in which case we define
\[
 G_O(a,b,c)=
 \sum_{u,v} O_{uv}\,p^{|u|+|v|}
 \mathbf1_{\{b^u,b^v\ {\rm legal},\ H_n(a,b^u)H_n(b^v,c)>0\}},
\]
where \(b^u,b^v\) replace the vacant interval by the indicated
fillings. On admissible triples only \(I_0\) and its nearest
neighbors need be checked. These local tests define a bounded
cylinder function independently of \(n\). With
\(P=P_n^{\rm cyl}=H_n/\lambda_n\) one has
\begin{equation}\label{eq:clearing}
        \sum_b P(a,b)G_O(a,b,c)P(b,c)=(P O P)_{ac}.
\end{equation}
Each pair of middle words equal off \(I_0\) giving a nonzero
term on the right has a unique common clearing. Restoring the
half weights gives \(p^{|u|+|v|}\). Only the left compatibility
is imposed on \(b^u\) and only the right one on \(b^v\).

Telescoping the endpoint factors in the stationary cylinder gives
mean \(v_n^{\mathsf T}O v_n\) by~\eqref{eq:clearing}. For middle
rows \(r\ge3\) apart the product mean is
\(v_n^{\mathsf T}O P^r O v_n\), since there are \(r-2\) free
transitions between the blocks and one inner transition from
each block. Letting \(n\) tend to infinity first at fixed \(3\mid r\),
we obtain from~\eqref{eq:50}, \eqref{eq:58} and the cross matrix
element bound of~\S\ref{sec:9.2}
\[
 \lambda(G_O)=\tfrac13\sum_j m_j,\qquad
 \lambda(G_O\,G_O\circ T_{r\mathbf e_2})
       =\tfrac13\sum_jm_j^2+O(\|O\|^2q^r),
\]
where \(T_{r\mathbf e_2}\) translates the test by \(r\) rows.
Letting \(r\) increase through multiples of three contradicts
mixing, since the three numbers have positive variance.
\end{proof}

The row labels thus distinguish the phases without the density
formula. Only the expression of the mixture coefficients in terms
of occupations in~\eqref{eq:coeff} requires the density contrast.

\subsection{The alternating critical transfer}\label{sec:alternating-critical}

Henceforth \(z=z_c\), \(p=\varphi^{5/2}\), \(t_*=5/4\).
By row determination, two different extreme laws would give two
distinguishable row distributions. We shall use them to force a
second large singular value. The comparison is on the scale of the
finite-size correction to the bulk free energy, so we retain the
bulk normalization throughout.

Let \([t]=\sin(\pi t/5)\). In the sine limit of~\S\ref{sec:18.1},
\[
 r(t)=-\frac{[t-2][t+2]}{\varphi[t]^2},\quad
 \mathcal B(t)=\frac{\sin(\pi(t-1)/3)}{\sin(\pi t/3)},\quad
 V_m(t)=\beta(t)^m T(t)=(-1)^m\mathcal B(t)^mY_m(t).
\]
Here \(Y_m=T/(r-1)^m\). With \(C_c=-r'(2)\) one has
\(-r'(1)=C_cz_c=(\pi/5)[2]^2/[1]^3\) and
\(\mathcal B'(1)=2\pi/(3\sqrt3)\). Thus
\[
 K_c=\frac{C_cz_c}{\mathcal B'(1)}=\frac{3\sqrt3\,\varphi^2}{10[1]},
 \qquad \beta(1)=K_c^{-1},\qquad V_m(1)=P_m^{\rm bulk}=H_m/K_c^m .
\]
At \(2\), writing \(B_*=\mathsf R^{-1}B\), the entry of \(T\) is
\[
 \mathbf1_{A\cap B=\varnothing}(pr)^{|A\triangle B_*|}
 (z_cr^2 b)^{|A\cap B_*|}a^{|A\cap\mathsf R B|},
 \qquad a=r(t+2),\quad b=r(t-2).
\]
The limiting triple \((r,z_cr^2b,a)=(0,1,1)\) forces
\(B=\mathsf R A\). Thus \(V_m(2)=\mathsf R^{-1}\) and
\(\mathcal U(h_{\rm sp})=V_m(2-h_{\rm sp})\mathsf R\) starts at
\(I\) and reaches \(P_m^{\rm bulk}\mathsf R\) at one. In particular
\eqref{eq:pair} reads
\[
 \mathcal U(h_{\rm sp})\mathcal U(-h_{\rm sp})^{\mathsf T}
                  =I+Y_m(-h_{\rm sp}),
\]
with algebraic transpose even at complex arguments.

For the comparison at the midpoint the parameters alternate from
one edge to the next. Thus the circumference \(n\ge4\) is even.
Starting at \(i=0\), we assign \(\delta_i=0,5/2\) to even and odd
edges respectively and let \(t_i=t+\delta_i\). The critical
specialization of~\eqref{eq:13} is
\[
 e(t)=i\varphi^{3/4}[t-2]/[t],\quad d(t)=e(-t),\quad
 x_i=e(t_i)d(t_{i-1}),\quad y_i=d(t_i)e(t_{i-1}).
\]
The site factors are \(x_i,y_i\) and the diagonal factors
\(a_i=r(t_i+2), b_i=r(t_i-2)\) have exponents
\(A_{i+1}B_i,A_iB_{i+1}\), respectively. For the resulting
transfer \(\mathcal T_n\), set
\(\mathcal Y_n=\mathcal T_n/\prod_i(r(t_i)-1)\). Then
\[
 \mathcal Y_n(-\bar t)=\mathcal Y_n(t)^*,\qquad
 \mathcal Y_n(t+2)\mathcal Y_n(t-2)=I+\mathcal Y_n(t).
\]
These are the ordered identities of~\S\ref{sec:4.1}.

Let \(G_a\) denote the Dirichlet Green function of the infinite
strip \(S=\{1/2<\Re t<2\}\) with pole at \(a\).
We write \(G=(G_1+G_{3/2})/2\), \(\kappa=2\pi/3\),
\(v=i\kappa(t-t_*)\) and \(\alpha=\sqrt3/2\). Product-to-sum gives
\begin{equation}\label{eq:alternating-remover}
 \begin{aligned}
 B_n(v)&=\{\mathcal B(t)\mathcal B(5/2-t)\}^{n/2}
   =\left(\frac{\cosh v-\alpha}{\cosh v+\alpha}\right)^{n/2},\\
 \mathcal V_n(t)&=B_n(v)J_n\mathcal Y_n(t)J_n,\qquad
 J_n(A,A)=(-1)^{|A|},\qquad M_n=\mathcal V_n(t_*).
 \end{aligned}
\end{equation}
The modulus of \(B_n\) is \(e^{-nG(t)}\), its value at \(v=0\)
is \((2-\sqrt3)^n\), and at \(t=2\) it is \((-1)^{n/2}\).

The critical limit is taken at fixed width on small circles around
removable points. For homogeneous widths \(3\mid m\), \(Y_m\)
has a zero of order at least \(m\) at zero. In the alternating
case exactly \(n/2\) edges of each type contribute at the respective
centers \(0,5/2\). The orders there are at least \(n/2\) and the
possible poles in \(S\), at \(1,3/2\), have orders at most \(n/2\)
each, by the edge count of~\S\ref{sec:4.1}. The bounds
of~\S\S\ref{sec:3.1}--\ref{sec:3.2} and~\ref{sec:4.2} apply
before taking the limit. They give \(\|\mathcal Y_n\|\le\varphi\)
in the two closed strips of width one about the centers and
\(\|\mathcal V_n\|\le\varphi\) in \(S\). No estimate depending on
a fixed imaginary period is needed.

Let \(s_1(n)\ge s_2(n)\ge\cdots\) be the singular values of \(M_n\)
with multiplicities. All matrix norms here are Euclidean operator
norms. We compare to one in bulk units. Dividing by a cylinder
Perron root could change the comparison on the scale \(1/n\).

\begin{theorem}\label{thm:many-states}
If there are \(k\) distinct extreme critical Gibbs measures, for
any fixed finite \(k\),
\begin{equation}\label{eq:many-states}
       \liminf_{\substack{n\to\infty\\2\mid n}} n\log s_k(n)\ge0 .
\end{equation}
\end{theorem}

\begin{theorem}\label{thm:critical-spectrum}
For the same alternating transfer,
\begin{equation}\label{eq:critical-spectrum}
 \lim_{\substack{n\to\infty\\2\mid n}} n\log s_1(n)=2\pi/15,\qquad
 \limsup_{\substack{n\to\infty\\2\mid n}} n\log s_2(n)\le-2\pi/15 .
\end{equation}
\end{theorem}

A limit of finite boxes exists along a subsequence and is DLR
by locality. The nonempty compact convex set of plane DLR laws
has an extreme point. Theorems~\ref{thm:many-states}
and~\ref{thm:critical-spectrum} exclude two, which implies
uniqueness. We prove the first theorem in the next two sections
after transporting the entropy equality, and the second
in~\S\ref{sec:two-ends}.

\subsection{Transport of the equality}\label{sec:transport-equality}

Suppose that \(\lambda\) is ergodic under the common horizontal
period shift and attains equality in~\eqref{eq:pair-entropy} at
either \(1\) or \(t_*\). Then the margins admit an equality joining
at the other parameter and \(\pi'_{\rm row}=\mathsf R\pi_{\rm row}\).

To preserve the marginals we restrict the two square-root vectors
to words typical for their respective laws in each residue class.
The ergodic theorem and a diagonal choice allow growing finite lists
of cylinder tests with errors tending to zero. Since the discarded
norms are \(o(1)\), the operator bound preserves a positive lower
bound at the starting parameter, even if it is \(1\). By Montel's
theorem a subsequence of matrix elements converges to a holomorphic
function on \(S\) nonzero at that parameter. We can thus approach
each target through real \(1<t<2\) avoiding the isolated zeros of
the limit. For each such fixed \(t\) the log matrix element divided
by \(m\) tends to zero.

Let \(\xi\) give each pair of words probability proportional to
its summand, with marginals \(\xi_1,\xi_2\). If \(\sigma_1,\sigma_2\)
are the original padded marginal laws, the log normalizer equals
\[
 \mathsf H(\xi)-\tfrac12\sum_{i=1}^2\mathsf H(\xi_i)
 +\mathbb E_\xi\log V_m(t)(X,Y)
 -\tfrac12\sum_{i=1}^2 D(\xi_i\Vert\sigma_i).
\]
After the last, nonpositive relative entropy term is omitted,
concavity of conditional entropy allows us to average the upper
bound over cyclic shifts by the common period. Taking local limits
first in width preserves the prescribed marginals and their alignment
by typicality. Bounding the conditional entropies above on disjoint
fixed blocks and then increasing the block length gives upper
semicontinuity of the rates. Thus equality holds in~\eqref{eq:pair-entropy}.
We may now let \(t\) tend to the target. At \(1\) the local log
weights are upper semicontinuous even on forbidden faces. At \(2\)
every mismatch in the paired
entry costs \(\log(pr)\to-\infty\), while the remaining factors are
bounded and matching weights tend to one. The entropy terms are
bounded. Thus any limit is supported on \(B=\mathsf R A\), as
claimed.

Both margins of \emph{every} equality joining at \(t_*\) have
period three. By affinity and~\eqref{eq:pair-entropy} almost every
ergodic component attains equality. Transporting each component
back to one and applying \(\mathsf R^{-1}\) to the second word of
the physical pair gives equal marginals. The pairs can then be
concatenated by conditioning on the present word. By gluing, the
entropy density is at least the conditional rate, so this periodic
process attains physical pressure equality. It is DLR and its row has
period three by Theorem~\ref{thm:period}. The second margin is a
shift of the first. Integrating over components proves the claim.

\section{Distinguishing columns on a cylinder}\label{sec:critical-trials}

Theorem~\ref{thm:row-determination} distinguishes physical states
by their rows, whereas the alternating transfer in
Theorem~\ref{thm:many-states} acts on columns. We shall join rows
in a way that preserves the entropy equality and then show that
one column still distinguishes the original laws.

\subsection{Alternating rows and vertical mixing}\label{sec:alt-mixing}

Tail triviality and the reverse martingale theorem make the physical
pair of an extreme critical law ergodic under horizontal translation
by three. Its transport to \(t_*\) gives an equality joining \(\lambda\).
Concatenating \(\lambda,\lambda^\top\) alternately, with conditional
independence given each shared row and \(\top\) interchanging the
words, gives a law \(\eta\) of horizontal period three and vertical
period two. For the respective weights \(V_m(t_*),V_m(t_*)^{\mathsf T}\),
gluing bounds the entropy density plus mean log weight from below
by zero. The reverse inequality holds for any periodic law. Indeed,
conditioning each row only on its predecessor bounds its conditional
entropy from above. On averaging over a period the marginal terms
telescope, giving zero as an upper bound by~\eqref{eq:pair-entropy}.
Thus every periodic maximizer attains
equality at each oriented row pair. Each of its row marginals has
period three by~\S\ref{sec:transport-equality}.

The free normalized pressure for these weights is zero. Padding both
vertical sides with vacancies at bounded cost per row allows us to
apply the transfer norm bound. Summing the end rows costs at most an
exponential in the width. This gives the upper bound, and the
finite entropy inequality with \(\eta\) gives the reverse.
The conditional divergence argument of~\S\ref{sec:strip-entropy}
now gives the finite-volume equations for every periodic maximizer.

Let \(T\) denote conditional expectation from functions of the
second row to functions of the first under \(\lambda\). On even
rows the transition is \(TT^*\), a positive self-adjoint contraction.
A fixed function must agree almost surely with a function of the
second row by equality in the conditional expectation norm.
At \(t_*\) only horizontal and vertical neighbors exclude one
another and all diagonal factors are positive. Clearing any fixed
finite interval in the first row therefore gives a law absolutely
continuous with respect to the original joint law, by the
finite-volume equations. The common function is unchanged by
that clearing and hence measurable off each finite interval of the
first row. Its tail is trivial since this margin comes from the
extreme physical law. The fixed functions are thus constant.
The spectral theorem gives strong convergence of powers of \(TT^*\)
to the projection on constants. Conditioning past and future tests
on two separating even rows proves mixing by two vertical steps
for fixed column tests.

\subsection{A common column would give a common row}\label{sec:splice}

Suppose two such processes have the same column law at horizontal
position zero. Their blocks of \(b\) horizontal steps, \(3\mid b\),
can be joined alternately with conditional independence over the
shared column. For either source let \(h^v_j\) be the vertical
entropy rate of \(j\) columns. Subadditivity over blocks sharing
one column gives
\[
 h^v_{kb+1}\le h^v_1+k(h^v_{b+1}-h^v_1).
\]
Thus \(h^v_{b+1}-h^v_1\) is at least \(b\) times the source entropy
density. Gluing adds at least this difference at each block.
Since each face spans two successive columns, the log weights can
be assigned to column pairs. Their expectations on each block are
preserved, so the periodic joined process attains zero. Each individual row
of this process has period three. Its two prescribed blocks therefore
have identical marginals on that row. Taking arbitrarily large \(b\)
gives equality of the original row laws on the even rows.
Theorem~\ref{thm:row-determination} identifies the physical states.
Thus distinct states give distinct position-zero column laws.

\subsection{Doubling and the open column}\label{sec:open-column}

In proving the entropy inequality we could afford a bounded cost
for closing a word with vacancies. Here even a fixed multiplicative
loss in the trial estimate would obscure the correction of order
\(1/n\). We avoid the seam by sharing both endpoints of a stack
with a second copy.

More precisely, for \(n=2l\) we sample \(l\) transitions from \(\eta\)
starting at an even row. Given \emph{both} endpoint rows, a
conditionally independent copy traversed backwards completes the
cylinder. Each copy has its original marginal after averaging the
shared endpoints. Reflection sends edge \(j\) to \(2l-1-j\), so the
reversed pair lies on an edge of the opposite parity even when \(l\)
is odd. The cylinder consequently has the prescribed adjacent pair
laws and horizontal period three. Each shared row occurs just once.
With \(h_0=\mathsf h(\pi_{\rm row})=\mathsf h(\mathsf R\pi_{\rm row})\),
the entropy rate of the two endpoints is at most \(2h_0\), so the
cylinder rate is at least
\[
 2\{h_0+l(\mathsf h(\lambda)-h_0)\}-2h_0
       =n(\mathsf h(\lambda)-h_0).
\]
By~\eqref{eq:pair-entropy} at equality, the rate plus expected log
weight per column is nonnegative.

We compute the transition between two consecutive columns before
closing in the horizontal direction. Let \(r=r(t_*)=1/2\),
\(a=r(t_*+2)\), \(b=r(t_*-2)\) and
\[
 X=\frac p\varphi\left(\frac{[t_*-2]}{[t_*]}\right)^2,\qquad
 Y=\frac p\varphi\left(\frac{[t_*+2]}{[t_*]}\right)^2,\qquad XY=(pr)^2 .
\]
The alternating list has \((X_j,Y_j,a_j,b_j)=(X,Y,a,b)\) for even \(j\)
and \((Y,X,b,a)\) for odd \(j\). Since \(t_*+5/2=-t_*\pmod5\),
the two imaginary singleton factors at an occupied site give a
minus sign removed by \(J_n\), and the denominator has sign
\((-1)^n=1\). For legal column words \(x,y\) set
\[
 L(x,y)=\mathbf1_{x\cap y=\varnothing}\{2(2-\sqrt3)\}^n
                    \prod_j a_j^{x_{j+1}y_j}b_j^{x_jy_{j+1}} .
\]
Reading the two homogeneous orientations across columns interchanges
the axes and gives these diagonal factors. The scalar per face is
\(\beta(t_*)=2(2-\sqrt3)\). Assigning both site weights to the left
column gives \(W(x,y)=L(x,y)(pr)^{2|x|}\). Reading the alternating
transfer directly gives
\[
 \mathfrak d(x)=\prod_jY_j^{x_j},\qquad
 M_n(x,y)=L(x,y)\prod_jX_j^{x_j}Y_j^{y_j}
            =W(x,y)\frac{\mathfrak d(y)}{\mathfrak d(x)} .
\]
The log gauge cancels in expectation over three steps since columns
zero and three have the same law. Similarity need not preserve
singular values. All Euclidean tests below use \(M_n\) itself.
The empty intermediate word gives entrywise positivity of \(M_n^2\).

\subsection{The three-step test}\label{sec:three-steps}

Let \(C_0,\ldots,C_3\) be successive random columns and put
\(v_n(x)=\sqrt{\Pr(C_0=x)}\). Jensen's inequality gives
\begin{equation}\label{eq:three-columns}
 \begin{aligned}
 \log(v_n^{\mathsf T}M_n^3v_n)
 &\ge \sum_{j=0}^2\mathbb E\log M_n(C_j,C_{j+1})\\
 &\quad+\mathsf H(C_0,\ldots,C_3)-\mathsf H(C_0)\ \ge0 .
 \end{aligned}
\end{equation}
Indeed the actual law of \((C_0,\ldots,C_3)\) is a trial
distribution in the sum over four columns. Each word of positive
probability has positive weight there. The two endpoint contributions sum to
\(-\mathsf H(C_0)\). The entropy difference dominates three times
the cylinder rate by conditioning on the whole past. No Markov
property of the columns is required.

In each half of the column, empirical frequencies of fixed words
at each vertical parity converge in probability to those in
\(\eta\) by~\S\ref{sec:alt-mixing}. The reversed half has the law
of a continuing segment since the successive kernels alternate
with their reverses. Only a bounded number of windows cross the
seams. For \(k\) distinct states take a finite separating list of
column words by~\S\ref{sec:splice}. A real linear combination of
their frequency tests, avoiding finitely many hyperplanes, gives a
diagonal matrix \(\Phi_n\) and distinct real \(a_1,\ldots,a_k\)
such that
\[
               \|(\Phi_n-a_i)v_{i,n}\|\longrightarrow0 .
\]
Changing boundedly many bits changes each diagonal value by
\(O(1/n)\).

\section{A local derivative and the number of phases}\label{sec:local-slope}

The vectors of~\eqref{eq:three-columns} concentrate on distinct
frequencies, but their overlaps need not be small compared with
\(1/n\). We pass to a local Hermitian operator for which disjoint
frequency intervals give exactly vanishing cross terms.

\subsection{Commuting critical rows}\label{sec:critical-gates}

We verify commutation for a fixed alternating list of offsets.
On a face with upper corners \(a,b\) and lower corners \(c,d\)
use the constant gauge \(\eta=0\) of~\eqref{eq:40}. Relative
to~\eqref{eq:13} the singleton multiplier on \(a,d\) is
\(i\varphi^{-1/4}\) and that on \(b,c\) its reciprocal. The paired
diagonals take the corresponding squares. These factors cancel
at each vertex even for unequal offsets. Explicitly, insert
\(e(t),d(t)\) of~\S\ref{sec:alternating-critical} and
\([2]/[1]=\varphi\). After omitting the common scalar and multiplying
by \([t]/[2]\), the entries in order
\(\varnothing,a,b,c,d,bc,ad\) are
\[
 \frac{1}{[2]}\big([t],\sqrt\varphi[2-t],\varphi[t+2],
 \varphi[t+2],\sqrt\varphi[2-t],\varphi[t-1],[t+1]\big).
\]
Here \(t\) is local to the face. In the coordinate \(x=2-t\),
with spectators \(c,b\) (lower left and upper right) fixed, the
matrix from upper left \(a\) to lower right \(d\) equals
\[
       X_i(x)=\frac{[1+x]}{[1]}I-\frac{[x]}{[1]}E_i .
\]
Here \(i\) is the middle position in a legal three-site path, with
its two neighbors the spectators. For unequal spectators \(E_i=0\),
for both occupied \(E_i=\varphi\), and for both vacant the matrix,
in order 0,1, is
\[
       \begin{pmatrix}1&-\varphi^{-1/2}\\
                 -\varphi^{-1/2}&\varphi^{-1}\end{pmatrix}.
\]
These formulas follow by sine addition and \([2]/[1]=\varphi\).
The Temperley--Lieb relations are \(E_i^2=\varphi E_i\) and
\(E_i E_{i+1}E_i=E_i\), also with indices exchanged.
For the latter, fix the outside bits \(a,d\) of a four-site path.
The first operator has range supported on the third bit equal
to \(a\), the second on the second bit equal to \(d\).
The common coordinate is the path \((a,d,a,d)\). For
\((a,d)=(0,0),(0,1),(1,0)\) the products of the two diagonal
entries there are respectively \(1,\varphi^{-1}\varphi,
\varphi\varphi^{-1}\). Both operators have rank one on these
fibers, giving the assertion. For \((1,1)\) both vanish.
Expanding the products now gives
\[
 X_1(u)X_2(u+v)X_1(v)=X_2(v)X_1(u+v)X_2(u).
\]
In fact after dividing by the identity coefficients the one
required scalar relation is
\(b(u+v)(1-b(u)b(v))=b(u)+b(v)+\varphi b(u)b(v)\)
for \(b(u)=-[u]/[1+u]\), by sine addition.

For two row parameters \(t,t'\) put \(\xi_i=2-t-\delta_i\)
and \(\xi'_i=2-t'-\delta_i\). With fixed outer words \(A,C\),
the column transfer from \(B_i\) to \(B_{i+1}\) is the entry of
\(X_2(\xi_i)X_1(\xi'_i)\) between paths
\[
 (C_i,B_i,A_i,A_{i+1}),\qquad
 (C_i,C_{i+1},B_{i+1},A_{i+1}).
\]
The first gate changes \(A_i\) to \(B_{i+1}\), the second \(B_i\)
to \(C_{i+1}\). The difference \(u=\xi_i-\xi'_i\) is independent
of the column. The displayed identity with \(v=\xi'_i\) moves the matrix
\(X_1(u)\) on the input bit to \(X_2(u)\) on the output bit
and exchanges the two row parameters. These matrices act on
the intermediate bit with the corresponding outer bits fixed.
They are invertible for generic \(u\) since \(X_i(0)=I\).
They cancel around the column trace. All scalar factors commute,
so meromorphic continuation proves commutation. Adjoint symmetry
gives a common orthonormal eigenbasis, also at degeneracies.

\subsection{A finite-range logarithmic derivative}\label{sec:local-derivative}

With the full normalization of~\eqref{eq:alternating-remover}, the
Hermitian part of the logarithmic derivative at the unitary point
\(t=2\) is
\[
 D_n=\tfrac12\big(\mathcal V_n'(2)\mathcal V_n(2)^*
                 +\mathcal V_n(2)\mathcal V_n'(2)^*\big).
\]
Fusion and \(\mathcal Y_n(0)=0\) make \(\mathcal V_n(2)\)
unitary. On a common eigenline with pole-removed eigenvalue \(f\)
the eigenvalue of \(D_n\) is the outward derivative
\(\delta_f=\partial_x\log|f|(2)\), \(x=\Re t\).

Apart from a scalar multiple of the identity, \(D_n\) is a sum
of \(n\) uniformly bounded local terms. Before conjugation by
\(J_n\) remove the scalar factors in~\S\ref{sec:critical-gates}.
Writing \(B=\mathsf R B'\) for the lower word, the face of index
\(i\) updates \(A_i\) to \(B'_i\) with spectators
\(B'_{i-1},A_{i+1}\). At \(t=2\) even gates are the identity and
odd gates are
\[
             X_i(-5/2)=(E_i-\varphi I/2)/[1].
\]
The latter are proportional to orthogonal matrices since
\(E_i^2=\varphi E_i\). Rescale them by constants to orthogonal gates
\(\mathsf U_i\). All scalar factors removed are analytic and
nonzero near two. The aligned product there is the product of the
odd gates, which share only even spectators and commute. Its full
scalar has absolute value one by unitarity.

An odd derivative multiplies its own adjoint gate, all other
gates canceling. For an even derivative at \(i\) the order from
input to output is \(\mathsf U_{i-1},X'_i,\mathsf U_{i+1}\),
including the minus sign from \(x=2-t_i\) in the derivative.
The left gate uses the old bit \(A_i\) and the right gate the
new bit \(B'_i\). The derivative uses the new left neighbor and
the old right neighbor. Legality of the intermediate paths is
exactly the face constraint. In row-vector order the surviving term
is \(\mathsf U_{i-1}X'_i\mathsf U_{i-1}^*\). Thus the even and odd
terms have supports in \([i-2,i+1]\) and \([i-1,i+1]\),
respectively, for all sufficiently large widths. The alignment
shifts cancel and \(J_n\) preserves locality. We retain the full
scalar derivative, which can be of order \(n\).

\subsection{The positive boundary contribution}\label{sec:positive-boundary}

Localization will give Rayleigh quotients for the derivative at the
edge of the strip. To count large singular values we have to recover
from these quotients a bound at the midpoint, with errors smaller
than the finite-size correction on the relevant lines. We first
control the contribution of the positive boundary values.

Let \(\kappa=2\pi/3\), \(a(s)=e^{-\kappa|s|}\). On each joint
eigenline let \(y\) denote the eigenvalue before pole removal and
write \(\ell=\log|f(t_*)|\), \(\delta_f=\partial_x\log|f|(2)\).
We shall prove
\begin{equation}\label{eq:slope-value}
 \ell\le C/n,\qquad \delta_f\ge-C/n,\qquad
 \delta_f=-\kappa\ell+o(|\ell|+1/n)
\end{equation}
in the last assertion along any sequence where \(\ell\to0\) or
\(\delta_f\to0\). In fact \(\delta_f\le o(1)\) implies \(\delta_f\to0\) and \(\ell\to0\).
Only upper bounds on \(\ell\) are intended when \(f(t_*)=0\).

Let \(U_f\) denote the Poisson extension of the positive part of the
boundary log modulus of \(f\), and \(W_f=U_f-\log|f|\). Then \(W_f\) is the
sum of the Poisson extension of the negative part (taken positive)
and the Green functions of the interior zeros of \(f\) with multiplicities. For this formula, at each
fixed width \(y\) is a rational function of \(\exp(2\pi i t/5)\) by
the finite sine formulas in the common basis. Its limits at either
end are finite by the strip bounds and nonzero by the scalar fusion
identity (the limiting value satisfies \(x^2=1+x\)). The pole remover
also has nonzero limiting modulus. Thus there are finitely many
zeros on the closed strip. Removing interior zeros with strip
Blaschke factors gives the ordinary harmonic Poisson formula.
For a boundary zero this follows as well by factoring out its
logarithm on the disk. The Poisson formula for
\(\log|1-e^{i\alpha}z|\) follows by radial approximation in \(L^1\)
of the boundary log. There are no singular measures at the two
ends, where the log modulus is bounded. The formula can be
differentiated at 2 since both edge data near that point vanish
to order at least \(n/2\), by \eqref{eq:14}. We use large even \(n\).

On the edges the two log moduli are
\(\tfrac12\log(1+y(is))\) and \(\tfrac12\log(1+y(5/2+is))\),
respectively at real parts 2 and \(1/2\). On bounded height
intervals both center values are exponentially small in \(n\)
by Schwarz in their width-one strips, with zeros of order at
least \(n/2\) on each center. In a small fixed interval at zero
the bound can be taken \(C(C'|s|)^{n/2}\). In particular both
Poisson contributions from any fixed bounded heights at \(t_*\) and
their inward normal derivatives at 2 are exponentially small,
even with the \(O(s^{-2})\) singularity of the derivative kernel.
Fusion also rules out zeros of \(f\) in a fixed collar of each
edge at bounded heights, since its two factors have no poles in
that collar and their product is close to one.

Let \(E=W_f(t_*)\) when finite. For disks of radius \(1/32\) about
\(3/4+is\) and \(7/4+is\),
\[
   \operatorname{avg}_{\rm disk} W_f\le C E/a(s),\qquad
   \inf_{\rm disk}G\ge c a(s).
\]
For the first inequality let \(d=1/32\). At each point on the
concentric circle of radius \(d/2\), the disk of radius \(3d/2\)
contains the original disk and lies in the strip. Superharmonicity
and nonnegativity bound \(W_f\) there from below by \(4/9\) times
the original average. Outside the circle we can therefore compare
with the strip Green function of its center divided by its maximum
on the circle. The Green function at \(t_*\)
is at least \(c a(s)\) by the half-plane formula. This same formula
gives the second bound.

On the disks at \(-1/4+is\) and \(9/4+is\) the right side of
\(y(t)y(t+1)=1+y(t-2)\) is bounded by \(1+\varphi\).
The modulus of the second factor is that of \(y\) on the preceding
disks by reflection. Using \(\log|y|=nG+U_f-W_f\) there and averaging
gives at both initial centers
\[
              \log|y|\le C-cn a(s)+CE/a(s).
\]
The reflected points have the same bounds. On those four lines
use the uniform \(\varphi\) bound when \(a(s)<C_*\sqrt{E/n}\),
and \(C e^{-c'n a(s)}\) otherwise, with \(C_*\) sufficiently large.
Poisson comparison of \(|y|\) in each narrower width-\(1/2\) strip
then gives
\begin{equation}\label{eq:positive-part}
 U_f(t_*)\le C\int_{\mathbb R} a(s)(|y(is)|+|y(5/2+is)|)\,ds
       \le C(\sqrt{E/n}+1/n).
\end{equation}
Indeed the narrower Poisson kernels decay as \(e^{-2\pi|s|}\),
so convolution with \(a\) costs a fixed factor. The substitution
\(u=a(s)\) in the remaining integrals gives
\(\ell=U_f(t_*)-E\le C/n-E/2\).

\subsection{Recovering the value from the slope}\label{sec:recover-slope}

In coordinates \(\theta=\kappa(x-1/2)\), \(\xi=\kappa s\), an interior
zero at \((\theta,\xi)\) contributes to \(W_f(t_*)\) and to
\(-\partial_x W_f(2)\) respectively
\[
   \operatorname{arctanh}\frac{\sin\theta}{\cosh \xi},
       \qquad \frac{\kappa\sin\theta}{\cosh \xi+\cos\theta}.
\]
The corresponding derivative-to-value ratios of the edge Poisson
kernels are \(\kappa\cosh \xi/(\cosh \xi\pm1)\), by taking limits to
each edge. These formulas follow from the exponential map to the
half-plane. In particular the latter ratios are bounded below by
\(\kappa/2\), and the zero ratios are bounded away from zero outside
any fixed neighborhood of \(t_*\). Every ratio tends to \(\kappa\)
uniformly as \(|\xi|\to\infty\).

The positive part derivative \(-\partial_x U_f(2)\) tends uniformly to
zero by the bounded-height estimate and the exponentially decaying
kernel elsewhere. All terms in \(-\partial_x W_f(2)\) are nonnegative
and \(\delta_f=-\partial_x W_f(2)+\partial_x U_f(2)\). Thus if \(\delta_f\le o(1)\),
the former derivative tends to zero. A zero anywhere near \(t_*\)
would contribute a fixed positive amount. The remaining ratios
give \(E\to0\). If instead \(\ell\to0\), \eqref{eq:positive-part} already gives \(E\to0\).

When \(E\to0\), all zeros escape every bounded height interval, by
the collar bound and the positive minimum of the Green contribution
away from the collars. The kernel ratios and exponentially small
bounded-height edge terms now give
\[
 \delta_f=\kappa(E-U_f(t_*))+o(E+U_f(t_*)+1/n).
\]
For each fixed height cutoff \(H\), the contribution from bounded
heights is exponentially small in \(n\), while outside this interval
the kernel ratios differ from \(\kappa\) by at most \(\epsilon(H)\),
where \(\epsilon(H)\to0\). Letting \(n\to\infty\) first and then
\(H\to\infty\) gives the stated error.
By \eqref{eq:positive-part}, \(E+U_f(t_*)\le C(|\ell|+1/n)\), proving the last relation in
\eqref{eq:slope-value}. It gives \(\delta_f\ge-C/n\) as well, since a violating subsequence
with \(n\delta_f\to-\infty\) has \(\delta_f\le o(1)\) and \(\ell\le C/n\).
In particular \(\delta_f\le o(1/n)\) along a sequence implies
\(\ell\ge-o(1/n)\) there.

\subsection{Localization of the trials}\label{sec:trial-localization}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:many-states}]
The estimate at the midpoint must first be transferred to the
derivative on a part of the spectrum where~\eqref{eq:slope-value}
is effective. For the joint spectral projection onto
\(\ell\ge -n^{-1/2}\), each \(v_{i,n}\) has squared mass
\(O(n^{-1/2})\) outside the range. This follows from~\eqref{eq:three-columns}
and \(\ell\le C/n\), since the real part of a cubed eigenvalue is
at most \(e^{3\ell}\). The normalized projection \(w_i\) still
satisfies \(\|(\Phi_n-a_i)w_i\|=o(1)\). Moreover
\(\mathbb E_{w_i} e^{3\ell}\ge1\), since only values below one
have been omitted. On the retained interval
\(e^{3\ell}=1+3\ell+O(n^{-1/2}|\ell|)\). The upper bound on \(\ell\)
therefore gives \(\mathbb E_{w_i}|\ell|=O(1/n)\) and
\(\mathbb E_{w_i}\ell\ge-o(1/n)\). By~\eqref{eq:slope-value},
\[
                        \langle w_i,D_n w_i\rangle\le o(1/n).
\]

To separate the trials, let \(\chi_i,\psi_i\) be the cosine and
sine of a smooth angle on the real line, so that
\(\chi_i^2+\psi_i^2=1\). The pair can be chosen equal to \((1,0)\)
near \(a_i\) and \((0,1)\) outside a slightly larger neighborhood,
with the larger closed neighborhoods pairwise disjoint. For the
resulting functions of \(\Phi_n\) the localization error
\[
 \chi_i D_n\chi_i+\psi_i D_n\psi_i-D_n
\]
has norm \(O(1/n)\) and expectation \(o(1/n)\) in \(w_i\). Indeed in a
matrix entry the factor multiplying the old entry is minus half
the squared distance between the two cutoff pairs. A term in \S\ref{sec:local-derivative}
changes only boundedly many bits. The factor is \(O(1/n^2)\) and
there are boundedly many entries per row and column for that term.
Summing the row and column bounds over the \(n\) terms gives the
norm estimate. For large \(n\) the error has zero rows and columns
where \(\Phi_n\) lies in a smaller fixed neighborhood of \(a_i\).
Concentration then gives the expectation estimate. The discarded term on \(\psi_i w_i\) is bounded
below by \(-(C/n)\|\psi_i w_i\|^2=-o(1/n)\) by \eqref{eq:slope-value}.
Thus the normalized \(\chi_i w_i\) have energy at most \(o(1/n)\).
Their separated supports make them orthogonal, and finite range
makes the off-diagonal matrix elements of \(D_n\) between them
vanish exactly for large \(n\). By min--max at least \(k\) eigenvalues
satisfy \(\delta_f\le o(1/n)\). Applying~\eqref{eq:slope-value} on
these lines proves~\eqref{eq:many-states}.
\end{proof}

\section{Quantization at the two ends of the strip}\label{sec:two-ends}

Pearce and Kl\"umper~\cite{PK,KP} used transfer functional equations
to calculate critical finite-size corrections for hard hexagons.
For Theorem~\ref{thm:critical-spectrum} we need a bound uniform
over the other joint eigenlines of the alternating transfer.
We first express the correction as a sum of two end contributions
with a possible loss of mass. A contour integral modulo \(2\pi^2\)
restricts each contribution to a discrete set without classifying
the zeros. A sharp comparison will single out the Perron line.

\subsection{End limits and their first corrections}\label{sec:end-limits}

At bounded heights the zeros on the two center lines make the
positive boundary correction exponentially small. To see a
contribution of order \(1/n\) we must follow the two ends of the
strip as the width grows. We shall keep the positive and negative
contributions separate, since loss of mass in the latter can only
enlarge the upper bound we seek.

Let \(a_*=\pi/3\), \(N_*=\sqrt3\,n\), where \(n\) is the full even
circumference. On a joint line write \(Y(v)=y(t_*-iv/\kappa)\)
and \(\mathfrak F_n(v)=B_n(v)Y(v)\) with~\eqref{eq:alternating-remover}.
Thus \(\mathfrak F_n(0)\) is the eigenvalue of \(M_n\).
A hat denotes reflection of coefficients. Adjoint symmetry gives
\[
 \widehat Y(v)=\overline{Y(\bar v)}=Y(v+5\pi i/3),\qquad
 \widehat{\mathfrak F}_n=B_n\widehat Y .
\]
The shift formula here applies to \(Y\). Multiplying the two cosh
quotients gives \(B_n(v+ia_*)B_n(v-ia_*)=B_n(v)\), so
\eqref{eq:14} and periodicity give
\begin{equation}\label{eq:scaled-fusion}
 \begin{aligned}
 Y(v+ia_*)Y(v-ia_*)&=1+\widehat Y(v),\\
 \mathfrak F_n(v+ia_*)\mathfrak F_n(v-ia_*)&=
                         B_n(v)+\widehat{\mathfrak F}_n(v).
 \end{aligned}
\end{equation}
Both equations hold also with \(v\) replaced by \(-v\).
The two limits \(Y(\pm\infty)\) belong to \(\{\varphi,-1/\varphi\}\)
by~\S\ref{sec:positive-boundary}.

Along any sequence of joint lines with \(\ell=\log|\mathfrak F_n(0)|\ge -C/n\)
for fixed \(C\), we first pass to a subsequence realizing the upper
limit of \(N_*\ell\). Passing to further subsequences fixes the two
end values and gives \(\mathfrak F_n(0)/|\mathfrak F_n(0)|=\omega_n\to\omega\).
All subsequent limits and upper limits refer to the chosen subsequence.

In the right half-plane coordinate \(\zeta=e^v\) we recover \(v\)
by the principal logarithm and retain the notation \(\mathfrak F_n\).
Let \(H\) be the analytic function, real at \(1\), whose real part
is the Poisson extension of the positive boundary log modulus.
Then \(P=H(1)\) and \(E=P-\ell\) are both \(O(1/n)\)
by~\eqref{eq:positive-part}. The analytic functions
\[
 h=\bar\omega_n \mathfrak F_n e^{-H},\qquad A=\frac{1-h}{1+h}
\]
satisfy \(|h|\le1\), \(\Re A\ge0\), \(A(1)=\tanh(E/2)\).

Each of \(H,A\) has the representation
\begin{equation}\label{eq:half-plane}
            \int_{\mathbb R\cup\{\infty\}}
                 \frac{1-it\zeta}{\zeta-it}\,d\gamma(t)
\end{equation}
with a positive measure of mass equal to the value at \(1\) and
kernel \(\zeta\) at infinity. Indeed, mapping \(1\) to the center
of the disk gives the Poisson representation of the real part by a
weak limit of boundary measures on concentric circles. The imaginary
additive constant vanishes because the function is real at \(\zeta=1\).
Substitution of \((\zeta-1)/(\zeta+1)\) gives~\eqref{eq:half-plane}.
For \(H\) the measure in half-plane coordinates is
\(\log^+|\mathfrak F_n(it)|\,dt/(\pi(1+t^2))\).
Inversion \(\zeta\mapsto1/\zeta\) transports \(t\mapsto-1/t\).

We divide each measure at \(|t|=1\), assigning any atoms there only
once. The coordinates \(\zeta_1=\zeta\) at the small end and
\(\zeta_2=1/\zeta\) at the large end put the respective portions
on \([-1,1]\). At each end \(j\) we scale both mass and location
by \(N_*\) and pass to weak limits on the compactified line.
Let \(\beta_j\) for \(H\) and \(\nu_j\) for \(A\) denote the
restrictions of these limits to the finite line. At \(\zeta_j=z/N_*\)
the analytic limits on compact subsets of \(\Re z>0\) are
\[
        H_j(z)=\int\frac{d\beta_j(t)}{z-it},
       \qquad A_j(z)=\int\frac{d\nu_j(t)}{z-it}.
\]
Indeed the opposite portion in \eqref{eq:half-plane} has bounded kernel and vanishing
mass. In the chosen portion the numerator is \(1+O(1/N_*)\), and the
rescaled kernel vanishes at infinity.

No mass of \(H\) escapes. To check this, on a ray \(\zeta_j=r e^{i\theta}\),
\(0<r\le1\), \(|\theta|\le a_*\), the analytic kernels in \eqref{eq:half-plane} have
modulus \(O(1/r)\), uniformly in \(t\) (split \(|t|\le2\) and \(|t|>2\)).
Hence \(H,A=O(1/(nr))\). When \(nr\) is large on the inner rays
\(\theta=\pm\pi/6\), \(|\mathfrak F_n|\ge1/2\), and \(|B_n|\le e^{-cnr}\) by its
formula, including the possible zero. The boundary rays
\(\theta=\pm\pi/2\) are paired with those inner rays by~\eqref{eq:14}.
For example \(y(1+is)y(2+is)=1+\overline{y(1+is)}\), and the
corresponding identity holds at \(1/2,3/2\). Thus the positive
log modulus on those boundaries is at most \(2e^{-cnr}\).
The scaled density has an integrable exponential tail. Therefore
with
\[
          C_j=\beta_j(\mathbb R)-2\nu_j(\mathbb R)
\]
we have
\begin{equation}\label{eq:mass-bound}
      \limsup N_*\ell\le C_1+C_2,
\end{equation}
since \(2\tanh(E/2)=E+O(E^3)\) and loss of mass from \(A\) can only
increase this upper bound.

In each end chart let \(z=e^s\) be the rescaled coordinate and
\(f(s)\) the corresponding limit of \(Y\),
with the convention that the unscaled argument is \(v=s-\log N_*\)
or \(v=\log N_*-s\). On \(|\Im s|<\pi/2\),
\[
 f(s)=e^z\omega\exp(H_j(z))\frac{1-A_j(z)}{1+A_j(z)}.
\]
Indeed \(B_n\to e^{-z}\) locally uniformly. The limit extends to an
entire function of \(s\), analytic in \(e^{3s/5}\) at the small end,
with value the fixed constant \(c\in\{\varphi,-1/\varphi\}\) there.
The unscaled sine formula is rational in the end
coordinate \(e^{3s/5}\) with a width-dependent scaling. There are
no poles for \(|e^s|<N_*\) since the possible poles have \(\Re v=0\).
On \(|e^s|\le R\) for fixed \(R\), the bound \(|\mathfrak F_n|\le\varphi\) gives
\(|Y|\le\varphi e^{O(R)}\) in the right half-plane sector.
On the next sectors \(\pi/2\le |\Im s|\le7\pi/6\) use \(|Y|\le\varphi\)
from~\S\ref{sec:alternating-critical}, and on the remaining sectors use the hat relation and
period \(10\pi i/3\). This bounds the entire disk in the fractional
power variable, including its removable center. Normal families
give the assertion. In particular \eqref{eq:scaled-fusion} passes to the limit as
\begin{equation}\label{eq:end-system}
 f(s+ia_*)f(s-ia_*)=1+g(s),\quad
 g(s+ia_*)g(s-ia_*)=1+f(s),\qquad g=\widehat f .
\end{equation}

As \(\Re s\to+\infty\), uniformly on every \(|\Im s|\le a'<\pi/2\),
\begin{equation}\label{eq:end-expansion}
 \begin{aligned}
 \log f(s)&=e^s+i\theta+C_j e^{-s}+o(e^{-\Re s}),\\
 \log g(s)&=e^s-i\theta+C_j e^{-s}+o(e^{-\Re s}).
 \end{aligned}
\end{equation}
The same phase \(e^{i\theta}=\omega\) occurs at both ends,
since both are normalized at \(\zeta=1\) by the same \(\omega_n\).
These branches follow from the integrals
by dominated convergence after multiplying by \(z\). The errors can
also be differentiated on a smaller strip by Cauchy's formula.
By \eqref{eq:end-system}, \(\omega^2=\bar\omega\), so we may and do take
\(\theta\in\{0,2\pi/3,-2\pi/3\}\).

\subsection{Logarithmic integrals in the presence of zeros}\label{sec:log-paths}

Integrating the logarithms in the functional equations would compare
the two ends directly if we had a single branch throughout the
strip. Zeros may prevent such a choice. We therefore record the
changes of branch at the endpoints of a path and work modulo the
real subgroup \(2\pi^2\mathbb Z\) of \(\mathbb C\), in which the
small loops arising below contribute zero.

For a path \(P\) avoiding the zeros of two nonzero entire functions
\(h,k\), let \(H,K\) be prescribed local logarithms at each endpoint.
Stars denote continuation from the initial endpoint. With \(b\)
the terminal point and \(j_H(P)=H^*(b)-H(b)\), we define
\[
 [h,k]_P=\int_P H^*\,dK^*-j_H(P)K(b).
\]
With the same prescribed logs at the common endpoint, direct
subtraction and integration by parts give, before reduction,
\[
 \begin{aligned}
 \relax [h,k]_{PQ}-[h,k]_P-[h,k]_Q&=j_H(P)j_K(Q),\\
 \relax [h,k]_P+[k,h]_P-\Delta_P(HK)&=j_H(P)j_K(P).
 \end{aligned}
\]
Both residuals vanish in the quotient. This also gives independence
of the intermediate logs in a sum over two pieces. For additivity
under multiplication of the second functions, keep the prescribed
first logarithms fixed and add the second logarithms. Changing
these sums by multiples of \(2\pi i\) only contributes products of
jumps. Reversal negates the symbol with the endpoint data exchanged.
Thus an access path and its reverse cancel when conjugating a loop.
With conjugate data and the reflected parametrization,
\([\widehat h,\widehat k]_{\bar P}=\overline{[h,k]_P}\).
Restoring upward orientation after reflection supplies a minus
sign when it reverses the path.

If each function is \(-1\) at every zero of the other then the value
depends only on the endpoints and the prescribed logs. Indeed
ordinary homotopies in the punctured plane preserve the integral.
A small positive loop about a zero of \(k\) of order \(m\) gives
\(2\pi i m\log(-1)\), and one about a zero of \(h\) gives its negative
by parts. In the latter case the continued first logarithm jumps by
\(2\pi i m\), so the endpoint correction survives even as the
integral on the shrinking circle tends to zero. Both loop values
vanish in the quotient. This suffices since a closed path decomposes
into conjugates of such loops in a disk containing it.

We also use
\begin{equation}\label{eq:li-pair}
       [h,1+h]_P=\Delta_P\big(\operatorname{Li}_2(-h)
                                   + H\log(1+h)\big),
\end{equation}
when the endpoint \(h\) values are off \((-\infty,-1]\) and the
dilogarithm and the last log on the right are principal.
Here \(H\) is still the prescribed log. For a path of values in this
slit domain the formula follows by differentiation with continued
\(H\), then by the endpoint correction. For a general path the
integral in the value plane is unchanged modulo \(2\pi^2\) by loops
about \(0,-1\). At \(0\) the partner is \(1\), so the correction
uses \(\log(1+0)=0\) modulo \(2\pi i\), while at \(-1\) the residue
involves \(\log(-1)\). This proves
\eqref{eq:li-pair}. The only dilogarithm facts needed below follow from
\(\operatorname{Li}_2(x)=\sum_{m\ge1}x^m/m^2\) near zero and the
derivative \(-\log(1-x)/x\).

\subsection{A contour invariant and its two evaluations}\label{sec:invariant}

We write \(f_\pm(s)=f(s\pm ia_*)\) and similarly for other functions.
For real \(s\) sufficiently far toward either end the vertical
segment of heights \([-a_*,a_*]\) is zero-free. The branches of
\(L=\log f,T=\log g\) on this segment are prescribed at the large
end by~\eqref{eq:end-expansion}. At the small end both logarithms
are chosen near \(\log\varphi\) for \(c=\varphi\), and \emph{both}
near \(-\log\varphi+i\pi\) for \(c=-1/\varphi\). Their translates
give the shifted logarithms. We write
\[
 \mathfrak J(P)=[f,g_+]_P+[g,f_+]_P
\]
and let \(V_s\) run upwards from \(s-ia_*\) to \(s\). Our invariant is
\begin{equation}\label{eq:contour}
 \begin{split}
 Z(s)={}&\mathfrak J(V_s)
         + L(s) T_-(s)+T(s)L_-(s)\\
       &-\operatorname{Li}_2(-f(s))-L(s)\log(1+f(s))
        -\operatorname{Li}_2(-g(s))-T(s)\log(1+g(s)).
 \end{split}
\end{equation}
The last line uses the principal endpoint values
of~\eqref{eq:li-pair}.

Two such real points \(s_0,s_1\) can be joined by a path \(P\)
avoiding all zeros involved, including those on the shifted paths.
Indeed we need only avoid a finite union of discrete zero sets in the
parameter plane. No choice of a logarithm on the intervening strip
is required.
By~\eqref{eq:end-system} the sum of the two symbols on the left
of~\eqref{eq:li-pair} for \(f,g\) is
\(\mathfrak J(P)+[f,g_-]_P+[g,f_-]_P\). For example,
\[
 [f,g_-]_P=\Delta_P(LT_-)-[g,f_+]_{P-ia_*}.
\]
Thus the sum of the increments of the two primitives is
\[
 \Delta_P(LT_-+TL_-)+\mathfrak J(P)-\mathfrak J(P-ia_*).
\]
In each pair \((f,g_+),(g,f_+)\) either member at a zero of
the other equals \(-1\) by~\eqref{eq:end-system} and its shifts.
Path independence in~\S\ref{sec:log-paths} therefore allows us to
compare \(V_{s_0}+P\) with \((P-ia_*)+V_{s_1}\), giving
\[
 \mathfrak J(P)-\mathfrak J(P-ia_*)=
           \mathfrak J(V_{s_1})-\mathfrak J(V_{s_0}).
\]
Consequently \(Z(s_1)=Z(s_0)\) in the quotient.

Let \(l=\log\varphi\), \(C=C_j\). At the small end the vertical
integrals vanish in the limit. With \(L_0=\log c\) chosen \(l\) or
\(-l+i\pi\), the limit in \eqref{eq:contour} is
\begin{equation}\label{eq:small-end}
 2 L_0^2-2\operatorname{Li}_2(-c)-2L_0\log(1+c)
 \equiv
 \begin{cases}
       \pi^2/5 & c=\varphi,\\
      -\pi^2/5 & c=-1/\varphi .
 \end{cases}
\end{equation}
For the evaluations use
\(\operatorname{Li}_2(1/\varphi)=\pi^2/10-l^2\),
\(\operatorname{Li}_2(-1/\varphi)=-\pi^2/15+l^2/2\) and
\(\operatorname{Li}_2(-\varphi)=-\pi^2/10-l^2\).
Indeed for \(x=1/\varphi\), \(x^2=1-x=x/(1+x)\), and
\[
 \begin{split}
 \operatorname{Li}_2(x)+\operatorname{Li}_2(1-x)&=\pi^2/6-\log x\log(1-x),\\
 \operatorname{Li}_2(x)+\operatorname{Li}_2(-x)&=\tfrac12\operatorname{Li}_2(x^2),\\
 \operatorname{Li}_2(x/(1+x))&=-\operatorname{Li}_2(-x)-\tfrac12\log^2(1+x),\\
 \operatorname{Li}_2(-x)+\operatorname{Li}_2(-1/x)&=-\pi^2/6-\tfrac12\log^2 x .
 \end{split}
\]
Differentiate and fix the constants at zero or one using the
classical Basel sum. The last identity continues to \(|\arg x|<\pi\).

At the large end put \(X=e^s\), \(p=e^{ia_*}\). By \eqref{eq:end-expansion} the vertical
sum in \eqref{eq:contour} is
\[
 (p-p^{-1})X^2+2ia_*(p-p^{-1})C+o(1).
\]
Indeed along \(s+it\) replace the logs by
\(Xe^{it}\pm i\theta+C X^{-1}e^{-it}\) and use \(-a_*\le t\le0\).
The terms linear in \(\theta\) cancel. The next two products in
\eqref{eq:contour} sum to
\(2p^{-1}X^2+2(p+p^{-1})C+2\theta^2+o(1)\).
The second line of \eqref{eq:contour} equals
\(\pi^2/3-X^2-2C+\theta^2+o(1)\) by inversion, since the real-axis
logs in \eqref{eq:end-expansion} are principal there. Since \(p+p^{-1}=1\), the quadratic terms cancel.
The other evaluation is
\begin{equation}\label{eq:large-end}
                \pi^2/3 + 3\theta^2 - (2\pi/\sqrt3) C.
\end{equation}
Comparing \eqref{eq:small-end} and \eqref{eq:large-end}, in units of \(C_0=\pi\sqrt3/15\) the
allowed residues of \(C/C_0\) modulo 15 are
\begin{equation}\label{eq:residue-classes}
\begin{array}{c|cc}
 & \theta=0 & |\theta|=2\pi/3\\ \hline
 c=\varphi & 1 & 11\\
 c=-1/\varphi &4&14
\end{array}
\end{equation}

\subsection{A sharp comparison and its equality case}\label{sec:strict-comparison}

We prove \(C\le C_0\) at each end, with equality forcing a positive
solution. In this section use real \(s\), \(x=e^s\),
\(U(s)=\log|f(s)|-x\) and the convolution kernel
\[
        k(t)=\frac{3}{4\pi\cosh(3t/2)},\qquad \int k=1/2 .
\]
By \eqref{eq:end-system} and subharmonicity in \(|\Im s|<a_*\),
\begin{equation}\label{eq:comparison}
 U\le k*(\log|1+g|-x)
   \le k*\Psi(U),\qquad
 \Psi(U)(s)=\log(e^{U(s)}+e^{-x}).
\end{equation}
Indeed the exponential map identifies \(k\) as the Poisson kernel at
the center for either edge. It applies to \(\log|f(s)\exp(-e^s)|\),
which is bounded above by the strip bound. On the two edges the sum of the
subtracted real terms is \(2\cos(a_*)x=x\). Boundary zeros cause
only locally integrable log singularities, or one can take a
decreasing limit of truncated logs.

The map \(W\mapsto k*\Psi(W)\) on bounded real functions is
a contraction of factor \(1/2\). Its unique fixed point \(W\) is
nonnegative and at most \(l=\log\varphi\), by iteration from zero
and comparison with the constant \(l\). Moreover \(U\le W\), even
at zeros, by applying the contraction bound to the positive part
of the difference, which is bounded. The iterates show that \(W\)
is nonincreasing with end limits \(l,0\). It is convenient to write
\[
             R_0=\log(1+e^{-x-W}).
\]
Then
\[
 W=\mathcal R*R_0,\qquad \mathcal R=\sum_{m\ge1} k^{*m}
         =\frac{\sqrt3}{\pi}\frac{\sinh(2t)}{\sinh(3t)} .
\]
For the formula, the transform of \(k\) at real frequency \(\xi\) is
\(1/(2\cosh(\pi\xi/3))\), by shifting the integration line by
\(2\pi i/3\) and taking the residue. The geometric sum has transform
\(1/(2\cosh(\pi\xi/3)-1)\). Invert with \(e^{i\xi t}\) for \(t>0\),
shifting by \(6i\). The residues at \(i,5i\) give
\((\sqrt3/\pi)(e^{-t}-e^{-5t})\) before division by \(1-e^{-6t}\).
Evenness gives the stated formula. Thus
\begin{equation}\label{eq:tail-constant}
 \lim_{s\to\infty} e^s W(s)
   =\frac{\sqrt3}{\pi}\int_{\mathbb R} x R_0(s)\,ds
   =C_0.
\end{equation}
The first equality follows by domination by a constant times \(x R_0\).
For the second set \(T=x+W\). Then
\[
 \int T' R_0=-\operatorname{Li}_2(-1/\varphi),\qquad
 \int W' R_0=\tfrac12[W R_0]_{-\infty}^{+\infty}=-l^2/2.
\]
The first is an antiderivative evaluated at \(T=l,\infty\).
For the second use \(W'=\mathcal R*R_0'\) and symmetry. The functions are
smooth by convolution, \(W'\) is integrable by monotonicity, and
\(R_0'\) is integrable by its formula and the decay at \(+\infty\).
Subtracting gives \(\int x R_0(s)\,ds=\pi^2/15\) by
the special values in \S\ref{sec:invariant}. Equations \eqref{eq:end-expansion}, \eqref{eq:comparison} and
\eqref{eq:tail-constant} give \(C\le C_0\).

To separate the coefficients we need a lower bound on the loss
at infinity. If \(U<W\) at some point, on a
compact interval of positive length
\(\Psi(U)\le\Psi(W)-\delta\) for some \(\delta>0\).
Let \(q\) be its indicator, and let \(W_1\) solve
\(W_1=k*(\Psi(W_1)-\epsilon q)\) for \(0<\epsilon\le\delta/2\).
Then \(0\le W-W_1\le\epsilon\) by contraction. On that interval
\(\Psi(U)\le\Psi(W_1)-\epsilon\), so the positive-part
comparison in~\eqref{eq:comparison} gives \(U\le W_1\) everywhere.
Let \(D=W-W_1\).
For \(b(s)\) the divided difference of \(\Psi\) at \(W,W_1\)
(use the derivative at equality),
\[
 D=k*(bD+\epsilon q),\qquad
          0\le b\le1,\qquad 1-b\le e^{\epsilon-x}.
\]
Let \(J_0(s)=e^{-s}\mathbf1_{s\ge0}\). For \(s\ge0\),
\[
 J_0-k*(b J_0)\le C' e^{-3s/2}.
\]
Indeed \(k*e^{-s}=e^{-s}\) by its transform. Using
\(k(s-t)\le C'e^{-3(s-t)/2}\), the loss is bounded by
\[
 C'e^{-3s/2}\left(\int_{-\infty}^0 e^{t/2}\,dt+
 e^\epsilon\int_0^\infty e^{t/2-e^t}\,dt\right).
\]
For \(s<0\) the difference is nonpositive. Since
\(k*q\ge c'e^{-3s/2}\) for \(s\ge0\), some fixed positive multiple
of \(J_0\) is a subsolution for \(D\). Contraction gives the same
lower bound on \(D\). Thus \(C<C_0\).

Consequently \(C=C_0\) forces \(U=W\) throughout. The second inequality
in \eqref{eq:comparison} must be equality in the integral. Its strictly positive
kernel and the triangle inequality force \(f(s)\) positive real on
the whole real line. Moreover \(f\) has no zero on \(|\Im s|\le a_*\).
The edges follow from \eqref{eq:end-system}, and any interior zero would give a
strict decrease at the center in the first inequality of \eqref{eq:comparison}
by factoring out its strip Blaschke factor.

\subsection{Rigidity at finite width}\label{sec:rigidity}

By \eqref{eq:residue-classes}, if \(C<C_0\) and \(\theta=0\) then \(C\le-11C_0\).
If \(\theta\ne0\) then at \emph{both} ends \(C\le-C_0\). By \eqref{eq:mass-bound}
any sequence with
\begin{equation}\label{eq:strict-threshold}
             n\log|\mathfrak F_n(0)|\ge -2\pi/15+\epsilon
\end{equation}
for fixed \(\epsilon>0\) must therefore have \(\omega=1\) and
\(C=C_0\) at both ends in every subsequential limit of \S\ref{sec:end-limits}.
In particular both small-end values are \(\varphi\).

For such a sequence, for all sufficiently large widths \(\mathfrak F_n\) has
no zeros in \(|\Im v|\le a_*\) and \(\Re \mathfrak F_n(v)>0\) on the real line.
This assertion concerns the holomorphic product after pole removal.
The outer lines \(|\Im v|=\pi/2\) used for the Poisson estimate
need no zero-free hypothesis.
If uniformity failed, there would be a sequence of offending points.
In the nearer end coordinate \(\zeta_j\), of modulus at most one,
there are three possibilities after passage to a subsequence.
If \(N_*|\zeta_j|\to\infty\), the uniform kernel estimate of
\S\ref{sec:end-limits} gives \(\mathfrak F_n=\omega_n(1+o(1))\).
For a positive finite limit of \(N_*|\zeta_j|\), scaling convergence
on the closed narrower sector and~\S\ref{sec:strict-comparison}
give the assertion. Finally, if \(N_*|\zeta_j|\to0\), local disk
convergence in the fractional power variable gives \(Y\to\varphi\)
and \(B_n\to1\). Each case contradicts the choice of points.

At fixed width there is at most one function \(\mathfrak F_n\) with these
properties and the given end values satisfying~\eqref{eq:scaled-fusion}.
On the simply connected open strip choose its logarithm \(L\)
principal at zero. The right half-plane condition keeps it principal
on the whole real axis. It extends locally through each edge by
nonvanishing there. In each far end the uniform limit puts the image
of the closed strip in a disk about \(\varphi\) missing zero. The
branch on this disk agrees with \(L\) on the real ray and hence
throughout that end. Thus \(L\) is bounded on the closure and tends
to \(l\) at both ends. For real \(v\), \eqref{eq:scaled-fusion} gives
\[
 L(v+ia_*)+L(v-ia_*)=\log(B_n(v)+\overline{\mathfrak F_n(v)}).
\]
The log on the right is principal. The integer ambiguity is constant
and vanishes at infinity. Hence \(L=k*\log(B_n+\overline{\mathfrak F_n})\) on the
line by the Poisson formula for its real and imaginary parts.
Since \(B_n>0\) there, the absolute argument on the right before
convolution is at most \(|\Im L|\). The kernel mass \(1/2\) forces
\(\Im L=0\). The remaining real equation has a unique bounded
solution since \(u\mapsto\log(B_n(v)+e^u)\) is \(1\)-Lipschitz
and convolution contracts by \(1/2\).

The nonnegative matrix \(M_n\) has strictly positive square by the
empty word. At least one extreme critical law exists, so \eqref{eq:three-columns}
and normality imply that the Perron value is at least one.
If a second joint line satisfied \eqref{eq:strict-threshold} along a subsequence, it and
the Perron line would give the same \(\mathfrak F_n\) at each sufficiently large
width there, contradicting simplicity. This proves the second
assertion in~\eqref{eq:critical-spectrum}. For the first, the Perron
logarithm solves the real convolution equation and, on shifting to
either end, converges to \(W\) by~\S\ref{sec:strict-comparison}
and~\eqref{eq:strict-threshold}. The equation reads
\(L=\mathcal R*\log(1+B_n e^{-L})\), with \(L\ge0\) by iteration.
At \(v=0\) the substitution \(x=N_* e^{-|v'|}\) on each half-line
brings both end limits into the integral. The bounds
\(B_n(v')\le e^{-x/2}\) and \(\mathcal R(v')\le C'e^{-|v'|}\)
give domination, since \(\log B_n\le-n\alpha/\cosh v'\)
and \(N_* e^{-|v'|}/2\le n\alpha/\cosh v'\). After multiplication by
\(N_*\) the integrands in \(dx\) are bounded by a constant times
\(e^{-x/2}\), with limit \((\sqrt3/\pi)\log(1+e^{-x-W(\log x)})\)
on each half. Dominated convergence and \eqref{eq:tail-constant} yield
\(N_* L(0)\to 2C_0\) and hence \(nL(0)\to2\pi/15\). This proves Theorem~\ref{thm:critical-spectrum}.\qed

Two distinct extreme critical laws would give~\eqref{eq:many-states}
with \(k=2\), contradicting~\eqref{eq:critical-spectrum}.
Thus \(\mathcal G(z_c)=\{\mu_c\}\) by extremal decomposition.

\section{Critical boundary influence}\label{sec:critical-boundary}

Uniqueness gives convergence on every fixed window, uniformly over
exteriors, but gives no rate. For a linear combination of occupations
we can ask a more precise question. Which choices of coefficients
make the boundary influence decay faster than the scale \(R^{-2/15}\)?

\subsection{Color derivatives and fixed windows}\label{sec:fixed-windows}

Every lattice symmetry preserves the specification and hence
\(\mu_c\). By~\S\ref{sec:singular} its occupation at every site is
\(\rho_c\). Let \(\mathfrak P\) denote the pressure per vertex in
increments of the three log activities from the critical triple.
For \(b\in\mathbb R^3\) let \(f_b=\sum_j b_jN_{v_j}\), with one
representative \(v_j\) of each color. The translates by \(\mathcal L\)
count each site once up to a boundary term, so
\(\mathfrak P(tb)=\mathfrak p_{f_b}(t)\). By the realization
of the one-sided derivatives preceding~\eqref{eq:field}, both
derivatives at zero equal \(\mu_c(f_b)/3=(\rho_c/3)\sum_j b_j\).
The finite convex function \(\mathfrak P\) has singleton
subdifferential there and is differentiable.

For the oscillation of a fixed finite window \(W\) in
Theorem~\ref{thm:A} one has
\begin{equation}\label{eq:oscillation}
 \lim_{R\to\infty}d_R(W)=
 \max_{\mu,\nu\in\mathcal G(z_c)}\|\mu|_W-\nu|_W\|_{\rm TV}=0 .
\end{equation}
Indeed, along a subsequence realizing the upper limit, pairs of near
maximizers have local weak limits after further extraction. Both
limits satisfy DLR by locality. The converse follows by conditioning
each plane law on the exterior and using convexity of total variation.
The same argument applies to the oscillation of the expectation of
a fixed local function.

\subsection{Which occupations detect a critical boundary?}\label{sec:slow-decay}

Let \(h=\log(z/z_c)\) and let \(\gamma^h\) be the specification at \(z_c e^h\), acting on
functions of the whole configuration by retaining the exterior.
For a real local function \(F\), write \(\omega_R(F)\) for the
oscillation of \(\gamma^0_{Q_R}(F)\) over legal exteriors. It is
nonincreasing in \(R\) by consistency. For the occupation \(N_0\)
at the origin it is \(\Delta_R\) of Theorem~\ref{thm:A}.

\begin{theorem}\label{thm:color-test}
Let \(F=\sum_v b_v N_v\) be a finite real linear combination
of occupations, and let \(a_j\) be the sum of its coefficients
on color \(j\).
If \(a_0=a_1=a_2\), then \(\omega_R(F)=O_F(R^{-1/5})\).
If they all vanish, then for every fixed \(\delta\in(0,1)\),
\(\omega_R(F)=O_{F,\delta}(R^{-1/2}\Delta_{\lfloor R^{1-\delta}\rfloor})\).
If the three sums are not all equal, put
\(\Sigma_R=1+\sum_{r=1}^R\omega_r(F)\). Then for \(R\ge1\)
\begin{equation}\label{eq:critical-lower}
 \omega_R(F)\Sigma_R^{2/13}\ge c_F>0,\qquad
 \Sigma_R\ge c'_F R^{13/15},\qquad
 \limsup_{R\to\infty} R^{2/15}\omega_R(F)>0 .
\end{equation}
\end{theorem}

Pearce and Kl\"umper~\cite{PK,KP} obtained the magnetic scaling
dimension \(2/15\) from finite-size corrections. It equals
\((1/9)/(5/6)\) in the notation of~\cite[\S\S14.7--14.8]{BaxterBook}.
Here we estimate the response to arbitrary exteriors directly,
without assuming a scaling relation.

\begin{proof}
\emph{Equal color sums.}
Let \(U_l\) be the mean occupation on \([0,l-1]^2\), with
\(l=3\cdot 2^j\), and let \(\lambda\) be any critical law in \(Q_R\)
with arbitrary exterior. Theorem~\ref{thm:box} gives
\[
 \lambda(F)=(a_0+a_1+a_2)\lambda(U_3)+O_F(R^{-1/2}).
\]
Indeed the difference of the two tests has coefficient sum zero
on each color and is a finite sum of differences within colors.
When all three sums vanish, the bound for \(B_p\) in the proof
of Corollary~\ref{cor:diff-step}, including its translation estimate,
therefore gives, for every \(p>0\),
\[
 \omega_R(F)\le C_{F,p} R^{-1/2}
 \left(R^{-p}+\max_{1\le r\le R}(r/R)^p\Delta_r\right).
\]
We return to this estimate after proving the lower bound for \(N_0\).

Now assume \(a_0=a_1=a_2\), and return to \(l=3\cdot2^j\). To double
the side length we compare \(U_l\) with its translates
by \((l,0),(0,l),(l,l)\). The point is to translate a conditional
mean, which already varies little. By \S\ref{sec:singular},
the conditional mean \(V_l\) of \(U_l\) given the exterior
of its own square satisfies \(|V_l-\rho_c|\le C l^{-2/5}\)
uniformly. It depends only on the adjacent exterior layer.
For \(l\le\sqrt R\) the three translates can be reached by steps of
three in either coordinate with offsets in \([0,l]^2\). At each step
Theorem~\ref{thm:box} with \(a=2l+1,\ q=1\) applied to the current
translate of \(V_l\) bounds the change in expectation by
\(C l^{-2/5} R^{-1/2}\). By DLR these expectations are also those
of the corresponding translates of \(U_l\). Averaging over the four
subsquares therefore gives
\[
 |\lambda(U_l)-\lambda(U_{2l})|\le C l^{3/5} R^{-1/2}.
\]
Summing up to a side comparable to \(\sqrt R\) balances this
geometric sum against the final density error. Both are
\(O(R^{-1/5})\), proving the first assertion.

\par\smallskip\noindent\emph{Paying only the bulk entropy.}
We give the comparison for any \(\mathcal L\)-invariant probability
law \(\lambda\) on independent sets. Let \(\rho_j\) denote its
occupation on color \(j\), \(\bar\rho\) their mean and \(\mathsf h_2(\lambda)\)
its entropy per site. Its pressure deficit is
\[
 d(\lambda)=\mathfrak p(0)-\mathsf h_2(\lambda)-\bar\rho\log z_c
   =\lim_{V\uparrow\mathbb Z^2}
      |V|^{-1}D(\lambda_V\|\gamma^{0,\mathrm{free}}_V)\ge0 .
\]
Here \(V\) runs through squares, and the reference law is critical
with vacant exterior. The identity follows by expanding the relative
entropy. The entropy limit follows by subadditivity, tiling by
squares of side divisible by three.

For \(B=Q_r\) let \(S=Q_{r+1}\setminus Q_r\) and set
\[
 D_r(\lambda)=\mathbb E_\lambda D\big(\lambda(X_B\in\cdot\mid X_S)
                        \,\|\,\gamma_B^0(\cdot\mid X_S)\big).
\]
Let \(L=2r+2\) and take \(s\in\{-1,0,1\}\) congruent to \(L\)
modulo three. We claim the following bound without a perimeter error.
\begin{equation}\label{eq:packed-deficit}
                 D_r(\lambda)\le (L^2+2s^2)d(\lambda).
\end{equation}
For this comparison we pack translates of \(B\) with their collars
in \(V\) on the grid generated by \((L,s)\) and \((-2s,L)\).
Both steps preserve color. Every nonzero grid vector
\((La-2sb,sa+Lb)\) has maximum norm at least \(L\), since for
\(ab\ne0\) the terms in at least one coordinate have the same
weak sign. The collars may overlap but meet none of the boxes,
and distinct boxes have no edge between them. The grid index
\(L^2+2s^2\) is the smallest possible for such a color-preserving
lattice packing, since the \(L^2\) points in \([0,L-1]^2\) must represent
distinct cosets and the index must be divisible by three.

Conditioning first on the complement of the boxes in the relative
entropy chain rule makes the reference conditional a product.
By subadditivity of conditional entropy, the remaining divergence
dominates the sum of the conditional
marginal divergences. Each is at least \(D_r(\lambda)\) in
expectation, by convexity upon retaining only its own collar.
Indeed this collar is in the complement and determines the reference
kernel. Division by \(|V|\) now gives the bound by the grid density
\(1/(L^2+2s^2)\), without conditional independence under \(\lambda\). The leading
constant is sharp even without restricting the proof to packings.
For the point mass on the empty configuration, \(d=\mathfrak p(0)>0\)
and \(D_r\) is the log partition sum in \(B\) with vacant exterior,
so \(D_r/(L^2 d)\to1\).

\par\smallskip\noindent\emph{Changing the law one scale at a time.}
For a real local \(F\) let \(r_0\ge1\) be large enough that \(Q_{r_0}\)
contains its support. The advantage of \(f_r=\gamma^0_{Q_r}(F)\)
is that for \(s>r\ge r_0\) the function \(f_r\) is supported in \(Q_s\) and
\(\gamma^0_{Q_s}(f_r)=f_s\).
By~\eqref{eq:packed-deficit}, Pinsker's inequality and Cauchy--Schwarz,
\[
 |\lambda(f_r)-\lambda(f_s)|
       \le C\,\omega_r(F)(s+1)\sqrt{d(\lambda)} .
\]
The initial comparison of \(F\) with \(f_{r_0}\) costs at most
\(C_F\sqrt{d(\lambda)}\). We can therefore sum the comparisons over
successive doublings of the radius, shortening the last step if
necessary. Since \(r\omega_r(F)\le
2\sum_{r/2<j\le r}\omega_j(F)\), we obtain
\begin{equation}\label{eq:deficit-test}
 |\lambda(F)-\lambda(f_R)|
 \le C_F\sqrt{d(\lambda)}
                \left(1+\sum_{r=1}^R\omega_r(F)\right)
                 \qquad(R\ge r_0).
\end{equation}
Increasing \(C_F\) covers smaller radii as well, by first comparing
\(F\) and \(f_R\) separately to \(f_{r_0}\) in \(Q_{r_0}\) with its collar.

Suppose now that the color sums differ. For any ordered phase
\(\mu_h\) at small \(h>0\), the same entropy identity at field \(h\)
has zero deficit. Indeed conditioning on the exterior gives a log
likelihood ratio to the free law of at most a perimeter term on
the conditional support, by vacating the inner boundary. Thus
\[
 d(\mu_h)=h\bar\rho+\mathfrak p(0)-\mathfrak p(h)
 \le\mathfrak p(2h)-2\mathfrak p(h)+\mathfrak p(0)
 \le C h^{5/3},
\]
by nonnegative deficit at \(2h\) and~\eqref{eq:pressure-critical}.
For \(i,j\) with \(a_i\ne a_j\), the two phases favoring these
colors have means of \(f_R\) differing by at most \(\omega_R(F)\).
By contrast their means of \(F\) differ by the order parameter
times the difference of the color sums. Thus by~\S\ref{sec:14},
\[
 c h^{1/9}\le |a_i-a_j| M(z_c e^h)
          \le\omega_R(F)+C_F h^{5/6}\Sigma_R .
\]
With \(h=\epsilon\Sigma_R^{-18/13}\) and \(\epsilon>0\) fixed
sufficiently small, the last error is at most half the left side.
This proves the first inequality of~\eqref{eq:critical-lower}.
The second follows from \(\Sigma_R\ge R\omega_R(F)\) and would be
contradicted by summation if \(\omega_R(F)=o(R^{-2/15})\).

We can now return to the case of three zero sums. With
\(L=\lfloor R^{1-\delta}\rfloor\) and \(p\delta>2/13\), the terms
in the maximum above are at most \(R^{-p\delta}\) for \(r<L\)
and at most \(\Delta_L\) for \(r\ge L\). The first inequality
of~\eqref{eq:critical-lower} applied to \(N_0\) gives
\(\Delta_L\ge c(1+L)^{-2/13}\), so both \(R^{-p\delta}\) and
\(R^{-p}\) can be absorbed into this bound, as claimed.
\end{proof}

For unequal color sums, since \(\omega_R(F)\to0\) by~\eqref{eq:oscillation},
the first bound also gives \(R^{2/13}\omega_R(F)\to\infty\).
Moreover, an upper bound \(O_F(R^{-2/15})\) would force a
matching lower bound at \emph{every} radius, since then
\(\Sigma_R=O_F(R^{13/15})\).

In fact every test with unequal color sums has the single-site
oscillation up to constants and a fixed change of radius. For some
integer \(D=D(F)\) and all large \(R\),
\begin{equation}\label{eq:test-transfer}
        \Delta_{R+D}\le C_F\omega_R(F),\qquad
        \omega_{R+D}(F)\le C_F\Delta_R .
\end{equation}
For the second estimate condition on the squares of radius \(R\)
about each site in the support. For the first, the cyclic shifts of
\((a_0,a_1,a_2)\) span the zero-sum plane after projection onto it,
since a rotation by \(2\pi/3\) has no real eigenline there.
Thus a fixed linear combination of three translates of \(F\)
can be subtracted from \(N_0\) to leave equal color sums.
The remainder costs \(O_F(R^{-1/5})\), which is absorbed since
\(R^{2/13}\omega_R(F)\to\infty\). It suffices that \(D\) be large
enough for \(Q_{R+D}\) to contain all the required translated
squares of radius \(R\).

\subsection{Pressure in a color field}\label{sec:color-fields}

The two exponents in the pressure and the order parameter impose a
constraint on the response to a field favoring one color. We give the
convexity argument, in the spirit of the thermodynamic inequalities
of Griffiths~\cite{Griffiths}, and then use~\eqref{eq:deficit-test}
to obtain a conditional upper bound. Let \(\mathbf 1=(1,1,1)\).
For small real \(t\)
and small \(b\in\mathbb R^3\) with \(\sum b_j=0\),
\begin{equation}\label{eq:field-growth}
 \mathfrak P(t\mathbf 1+b)-\mathfrak P(0)-\rho_c t
       \ \ge\ c\big(|t|^{5/3}+\|b\|^{15/14}\big).
\end{equation}
If \(\Delta_R=O(R^{-2/15})\), the reverse bound holds with another
constant. Only this upper bound requires the additional hypothesis.

To see the geometry, prescribe the mean shift \(u=\bar\rho-\rho_c\)
and contrast \(v=(\rho_j-\bar\rho)_{j=0}^2\). Let \(I(u,v)\) be the
infimum of \(d(\lambda)\) over the laws used in~\eqref{eq:packed-deficit}
with these data. For all sufficiently small \(u,v\) with \(\sum v_j=0\),
\begin{equation}\label{eq:cost-growth}
        c|u|^{5/2}\le I(u,v)
               \le C\big(|u|^{5/2}+\|v\|^{15}\big).
\end{equation}
Indeed nonnegative deficit in a common field \(h\) gives
\(d(\lambda)\ge hu-(\mathfrak p(h)-\mathfrak p(0)-\rho_c h)\).
The desired bound follows from~\eqref{eq:pressure-critical} with
\(h\) of the sign of \(u\) and magnitude a small multiple of \(|u|^{3/2}\).

For the upper bound take the equilibrium laws at fields \(-h,h\),
where \(h>0\). The mean shifts satisfy
\(-u_-\asymp h^{2/3}\) and \(u_+\asymp h^{2/3}\), by the secants
at half and twice each field in~\eqref{eq:pressure-critical}.
All four laws have deficit \(O(h^{5/3})\) at zero field.
The low-side law has zero contrast. The three high-side contrasts
are \(M(z_c e^h)(e_j-\mathbf 1/3)\), with \(e_j\) the coordinate
vectors. Their convex hull contains a disk of radius \(c h^{1/9}\)
in the zero-sum plane. For nonzero data choose
\[
                  h=A\max\{|u|^{3/2},\|v\|^9\}
\]
with \(A\) sufficiently large. The weight \((u-u_-)/(u_+-u_-)\)
needed on the high side stays bounded away from zero and one.
The resulting disk still contains \(v\). Mixing costs at most the
average deficit by convexity. At the origin take \(\mu_c\).

The left side of~\eqref{eq:field-growth} equals
\[
                  \sup_{u,v}\{tu+b\cdot v/3-I(u,v)\}.
\]
Nonnegative deficit at the indicated field gives one inequality.
For equality average a Gibbs law at this field over color-preserving
translations in growing squares and take a weak limit. It is Gibbs,
\(\mathcal L\)-invariant and has zero deficit at that field by the
same perimeter comparison as above. Optimizing the upper cost
in~\eqref{eq:cost-growth} proves~\eqref{eq:field-growth}.

For the reverse bound suppose now that \(\Delta_R=O(R^{-2/15})\).
At a fixed representative of each color, comparison with \(\mu_c\)
and a fixed shift of radius show that the mean of \(f_R\) differs
from \(\rho_c\) by at most \(C R^{-2/15}\).
Hence~\eqref{eq:deficit-test} with \(d=d(\lambda)\) gives
\[
      |\rho_j-\rho_c|\le C(R^{-2/15}+\sqrt d\,R^{13/15}).
\]
For small positive \(d\) the two terms balance at
\(R\asymp d^{-1/2}\), while for \(d=0\) we may let \(R\to\infty\).
This gives \(d\ge c\|v\|^{15}\), also for larger \(d\) by boundedness.
The common-field lower cost
holds for all attainable \(u\) by choosing its small prefactor
uniformly. Optimizing the two lower costs gives the asserted
conditional upper bound.

\subsection{Boundary conditions and conclusion of the proof}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The one-site specification gives \textup{(0)}. Theorems~\ref{thm:5}
and~\ref{thm:10} give \textup{(i)}, with the window bound obtained
by summing the site bounds. At criticality the row determination of
Theorem~\ref{thm:row-determination} enters the trials of
Theorem~\ref{thm:many-states}. Their comparison with
Theorem~\ref{thm:critical-spectrum} proves uniqueness.
Section~\ref{sec:fixed-windows} gives symmetry, the density, the
pressure gradient and uniform convergence on fixed windows.
Theorem~\ref{thm:color-test} with \(F=N_0\) gives the remaining
assertion of \textup{(ii)} by~\eqref{eq:critical-lower}.

Above \(z_c\), the periods proved in~\S\ref{sec:18.7} allow us
to apply Theorems~\ref{thm:8} and~\ref{thm:9} to all Gibbs
measures. The extreme points form one orbit and the coefficients
are given by~\eqref{eq:coeff}. Theorem~\ref{thm:7} and
\S\ref{sec:14} give the occupations, their difference and its
asymptotic. This proves \textup{(iii)}.
\end{proof}

The fixed-window conclusion also has a coupling interpretation.
For two legal exteriors the least probability of any disagreement
in \(W\) equals the total variation of the two window laws. Indeed,
every coupling bounds the difference of probabilities of any window
event by its disagreement probability. Equality is attained by
matching the common mass on identical words, coupling the disjoint
residual masses and sampling the remaining interiors conditionally.
Thus at criticality this minimum vanishes uniformly over exteriors
as the boundary recedes.

\contentsgroup{Independent samples}
\section{Infinite disagreement components}\label{sec:replicas}

What happens if the two samples are independent? Let
\((X,Y)\sim\mu\otimes\nu\), \(\mu,\nu\in\mathcal G(z)\), with
\(0<z<\infty\). As in Theorem~\ref{thm:B}, \(\mathcal D\) is the
graph induced by unequal sites, and \(I\) is the union of its
infinite components. The signs \(s_v=X_v-Y_v\) alternate along
each disagreement edge. Every agreeing neighbor of a disagreement
is vacant in both layers. Switching signs on finite components will
relate local probabilities to infinite connections. As the examples
below show, even the finite switching identities together with
small single-site disagreement probabilities can be consistent
with percolation.

\subsection{Switching finite components}\label{sec:switch}

The finite-volume comparison adapts the component interchange used in the
proofs of van den Berg and Steif~\cite[Theorem~2.4 and Proposition~3.3]{VBS}
(see also~\cite[Theorem~2.1]{VBS}). In finding disagreement
components we include the adjacent exterior layer. On any component
avoiding that layer we may interchange \(X,Y\) at all sites.
Its neighbors are jointly vacant and the product
weight is preserved. A component reaching the layer can have its
sign fixed by the pins. On the event that none reaches from \(W\)
to the layer, switching the interior components meeting \(W\)
exchanges the restrictions to \(W\). Thus the connection probability
for independent samples bounds total variation from above.
A vanishing minimum over couplings gives no upper estimate on
this probability. Their parity criterion in~\cite[Theorem~3.4]{VBS} assumes
bipartiteness of the underlying lattice and does not control general windows here.

In the plane root each component by a fixed enumeration of the
lattice. Conditional on \(\mathcal D\), the common bits off it and
the root signs of all infinite components, the finite root signs
are independent and fair. Indeed fix a finite list of complete
finite components and condition off their union and on the
component events. Each component \(C\), including a singleton,
has exactly two compatible fillings, one per root sign, each of
weight \(z^{|C|}\). The calculation factors over the list.
On each piece of the countable partition by the possible lists
selected from the geometry, the additional conditioning data are
determined by the exterior and the component events. This proves
the assertion on every finite cylinder of signs. Selecting a
component by its sign could bias the result.

Switching all finite components meeting \(W\) preserves the product
law and exchanges the restrictions on \(W\cap I=\varnothing\).
For a bounded real function \(f\) supported on \(W\), taking also
event indicators, we obtain
\begin{equation}\label{eq:swap-window}
 \begin{aligned}
 \mu f-\nu f&=\mathbb E[(f(X)-f(Y))\mathbf1_{\{W\cap I\ne\varnothing\}}],\\
 \|\mu_W-\nu_W\|_{\rm TV}&\le\Pr(W\cap I\ne\varnothing).
 \end{aligned}
\end{equation}
For distinct extreme laws the probability of existence of an infinite
component is therefore positive. Existence is unchanged by finite
changes on a locally finite graph. This joint tail event has probability
one, since its sections in the first coordinate are tail events and
integrating them gives a tail function of the second coordinate.

\subsection{Counting branches}\label{sec:branches}

For the component count take \(0<z<\infty\) and first suppose both laws
extreme. For \(z\ge z_c\) each is \(\mathcal L\)-invariant by
Theorem~\ref{thm:period}, while for \(0<z<z_c\) the unique law \(\mu_z\)
of Theorem~\ref{thm:A}\textup{(i)} is extremal and invariant under all
lattice translations.
By tail triviality and the reverse martingale theorem, a fixed
bounded local test has covariance tending to zero with uniformly
bounded tests outside growing boxes. Thus translations escaping to
infinity in \(\mathcal L\) are mixing in each law and in their
product, by approximation with products of cylinder tests.
Translation ergodicity makes the number \(m_\infty\) of infinite
components constant almost surely.

The disagreement field itself lacks single-site insertion
tolerance. We modify the two layers together. Every compatible
pair of fillings on a fixed finite set has positive conditional
probability by product DLR. A compatible replacement on an event
of positive probability therefore gives an event of positive
probability, by conditioning on the exterior and summing over
the finite list of possible replacements.

We use the counting argument of Burton and Keane~\cite{BK} with
connected deletion sets. Almost surely no infinite
component has three or more ends. Here at least three ends means that
removing some finite set leaves at least three infinite pieces of that
component. If this had positive probability, the removed set could
be enlarged within the component by finitely many connecting paths,
since enlarging a finite deletion cannot decrease the number of
infinite pieces. Some fixed finite connected set \(F\) would then
have positive probability of lying in an infinite component and
leaving at least three infinite pieces of it on removal. On a
sufficiently spaced sublattice of \(\mathcal L\), the translates of
\(F\) inside a square of radius \(R\) at distance at least two from
its boundary are disjoint. The expected number of successes is of
order \(R^2\).

In each realization we contract the successful sets to vertices
in the square graph of disagreements. In its connected component, deletion of
each such vertex separates at least three groups meeting the boundary
of the square. Indeed each of three infinite pieces has a path from
a neighbor of the set to first exit, and other disjoint connected
contractions cannot join pieces separated by its deletion. After
pruning all nonboundary leaves from a spanning tree of each component,
every successful vertex still has degree at least three since even
in the unpruned graph its removal separates three boundary groups.
A finite tree has at most as many vertices of degree at least three
as leaves. The total number of successes is \(O(R)\), a contradiction.

If \(1\le m_\infty<\infty\) is constant then every infinite component has
one end almost surely. Otherwise deleting all particles of both
replicas on a suitable fixed finite set increases \(m_\infty\) with positive
probability. Each of the other infinite components retains an
infinite piece after a finite deletion. This contradicts constancy.

\subsection{Joining terminals by induced paths}\label{sec:terminal-paths}

Joining two disagreement components requires more than inserting
occupied sites along a path. Signs must alternate, and a chord may
make the prescribed signs incompatible. We therefore look for
induced paths of the appropriate parity between terminals whose
connections to infinity can be left untouched.

The hexagons \(\mathcal H_r=\{(i,j):\max(|i|,|j|,|i+j|)\le r\}\)
have rings \(\mathcal C_r=\mathcal H_r\setminus \mathcal H_{r-1}\).
For \(r\ge2\) these are induced cycles, as one sees by listing the
six directions on one face and at one corner, then rotating.
A component meeting \(\mathcal H_{r-1}\) and reaching infinity has
a ray whose last vertex \(a\) in \(\mathcal H_r\) lies on \(\mathcal C_r\).
Keeping this terminal with its original sign preserves its legal
connection to infinity in the unchanged exterior of \(\mathcal H_r\).
Terminals of different components are nonadjacent, and new vertices
in \(\mathcal H_{r-1}\) cannot neighbor the unchanged exterior.
In the constructions below all unused sites of \(\mathcal H_r\)
receive \((0,0)\).

The following detour changes the parity of an induced path without
moving its endpoints. In an isolated long straight run the two
steps \((0,1),(0,1)\) can be replaced by
\[
                 (-1,1),\ (0,1),\ (1,0).
\]
The new intermediate sites are \((-1,1),(-1,2)\) relative to
the base and the endpoint is unchanged. The six unit differences
show that no chord is added between this detour and the straight
portions on either side. The same holds after rotation or reflection.
We use the detour only when at least three straight steps remain at either end of the
replaced pair and all other portions are at distance at least three
from that pair.

Suppose \(2\le m_\infty<\infty\). For all sufficiently large deterministic \(r\)
there is positive probability that at least two infinite components
meet \(\mathcal H_{r-1}\) and every ring site within graph distance 100 of a
corner of \(\mathcal H_r\) is jointly vacant. Indeed the latter event has a
fixed positive lower bound, since only boundedly many bits are cleared.
The former event has probability tending to one. For two terminals
as above we can now construct an induced path of either parity
between them using only \(\mathcal H_{r-1}\) internally.

For terminals on distinct faces either arc between their face
positions in cyclic order will do. On the same face we need the
long arc around the other faces. From each terminal a run of 20
inward steps leans toward the chosen arc. The corresponding arc
on \(\mathcal C_{r-20}\) joins the new positions. For instance, on
the top face \(j=r\), \(-r<i<0\), the step is \((1,-1)\) if the
arc leaves toward increasing \(i\), and \((0,-1)\) if toward
decreasing \(i\). The penultimate point of a run sees the
new endpoint and the adjacent ring point on the unused side only.
All earlier points are at least two layers away. The runs are far
apart on distinct faces by the corner clearance. On the same face
with initial gap \(g\ge2\), the difference between points at depths
\(i,j\) on the two diverging runs is \((g+j,i-j)\), of graph norm
\(g+\max(i,j)\). Thus the unused gap
of the inner arc contains at least one site and the path is induced.
At steps 10 and 11 of either run the parity modification is available,
even for initially close terminals on the same face. With the parity
chosen to match the terminal signs, alternating signs along the
path join the two infinite tails. By one-endedness no component
splits into several infinite tails outside the modified region,
and a finite union of finite components cannot give a new infinite
one. Hence \(m_\infty\) decreases, a contradiction.

If \(m_\infty=\infty\), monotone convergence gives a fixed large
\(r\) for which at least \(10\,000\) distinct infinite components
meet \(\mathcal H_{r-1}\) with positive probability. Omitting
terminals within 100 ring steps of a corner costs at most
\(6\cdot201\) terminals. Pigeonholing the six faces and spacing
greedily on one face leaves three terminals with gaps at least 40.
After rotation this is the top face. Relative to the point 20 steps
directly below the middle terminal their coordinates are
\((-a,20),(0,20),(b,20)\), \(a,b\ge40\).

The middle branch runs due north from the relative origin. The
left branch runs west to \((-a+1,0)\), then takes a single diagonal
step \((-1,1)\) to \((-a,1)\) before turning north. The right branch
begins with \((1,-1)\), runs east to \((b,-1)\) and turns north.

The segments remain inside the hexagon by the corner margins.
The three initial directions occur alternately in the six-cycle.
At each bend consecutive directions are 60 degrees apart. On
the left the diagonal step prevents a chord from the incoming
horizontal run to the outgoing vertical one. On the right the
horizontal length at least 39 separates the bends. The two outer
rays remain separated from the middle one except at their common
origin, with no cross edges. These checks show that the induced graph
is a tree. The parity of each vertical branch can be changed
independently near height 10. Thus for either choice of the center
sign all three terminal signs can be matched. The tree connects
three exterior infinite tails that separate again on deletion of \(\mathcal H_r\).
This contradicts~\S\ref{sec:branches}, proving \(m_\infty\le1\).

Averaging over extreme pairs gives the result for arbitrary
marginals by Theorem~\ref{thm:A}. For each fixed \(v\), Poincar\'e
recurrence on \(\{v\in I\}\) under the four translations by
\(\pm3\mathbf e_1,\pm3\mathbf e_2\) gives points of \(I\) arbitrarily
far out on all four rays from \(v\) almost surely on that event.
By countability this holds simultaneously for every \(v\in I\),
and by uniqueness all these points belong to one component.
Their convex hull contains arbitrarily large coordinate diamonds
about \(v\), so the ordinary convex hull is \(\mathbb R^2\).

When existence holds almost surely, the same corner clearance in a
large hexagon centered at any prescribed site gives positive probability
of an infinite tail with terminal away from the corners. A shortest
inward path decreasing the radius at each step connects the terminal
to the center. The path is induced, and the sign at the center is
free, so alternating from the retained terminal suffices. Thus every
site belongs to \(I\) with positive probability. For distinct extreme
laws this probability on either
preferred color is at least \(A-B=M(z)\) by~\eqref{eq:swap-window}
and~\eqref{eq:57}. This proves Theorem~\ref{thm:B}\textup{(ii)}.

In particular, swapping the infinite component when present preserves
the product law exactly when the two marginals agree. Indeed, swapping
all finite components preserves the law by conditional fairness. Its
composition with the infinite swap is the global exchange of the two
samples, which preserves the product precisely in that case.

We can now apply the switch on distinct components. At least one
of any two distinct components is finite. Switching that component
averages the product of the two signs to zero. Thus
\begin{equation}\label{eq:signed-connect}
 \mathbb E(s_xs_y)=
 \mathbb E\!\left[\mathbf1_{\{x\leftrightarrow y\text{ in }\mathcal D\}}
              (-1)^{\operatorname{dist}_{\mathcal D}(x,y)}\right],
\end{equation}
where the integrand is zero off connection. For equal laws the left
side is twice the covariance of the occupations.

\subsection{What the densities imply}\label{sec:two-densities}

With color means \(a_j,b_j\), independence gives disagreement
and joint vacancy probabilities
\[
 d_j=a_j+b_j-2a_jb_j,\qquad v_j=(1-a_j)(1-b_j).
\]
At criticality these are \(2/5\) and \((3+\sqrt5)/10\).
For an edge the probabilities of two disagreements and two joint
vacancies are \(2\rho_c^2\) and \((1-2\rho_c)^2\), respectively,
by opposite signs in the first case and exclusion in the second.
Both differ from the products of the one-site probabilities.

To see how little the one-site numbers imply, suppose that each
layer independently has each perfect color packing with probability
\(\rho_c\) and the empty packing otherwise. The one-site numbers
agree exactly, yet with probability \(6\rho_c^2\) the two distinct
colors give an infinite honeycomb.
This law fails the finite-activity DLR equations.

A finite-activity example comes from two distinct ordered phases at
the same \(z\downarrow z_c\). Every subsequential limit of either
law is critical DLR by continuity, hence equals \(\mu_c\).
For \(z\) close enough, \(d_j<1/2\) and \(v_j>1/2\) on all three
colors, and every finite switching identity holds. Nevertheless
Theorem~\ref{thm:B}\textup{(ii)} gives percolation almost surely.
Independent uniform choices of the phases give spatially constant
probabilities and percolation with probability at least \(2/3\).

\subsection{Monochromatic clusters up to criticality}\label{sec:mono-clusters}

In one sample from the unique law \(\mu_z\) with \(0<z\le z_c\) join
occupied vertices at Euclidean distance \(\sqrt3\). We claim that all
the resulting clusters are finite almost surely.

Each such graph is on one color of the lattice and that sublattice
is itself a triangular lattice of spacing \(\sqrt3\). Its occupation
process admits all finite changes with positive probability in the
following sense. One can install any prescribed bits on finitely
many of its vertices while keeping the other bits on that sublattice
fixed, by vacating their neighbors of the other two colors. Product
structure is unnecessary. The finite DLR equations suffice.
The number of infinite components on a fixed color is constant by
mixing under \(\mathcal L\). A finite value greater than one is impossible
by filling in a connected box meeting two of them. An infinite value
would give with positive probability a box meeting at least three
infinite components. Filling the box completely on this sublattice
and deleting it again would leave at least three infinite branches,
contrary to the counting argument of~\S\ref{sec:branches} on this triangular lattice. Thus
there is at most one infinite component for each color.

If percolation has positive probability, translation symmetry
and ergodicity under \(\mathcal L\) imply that all three colors
percolate simultaneously almost surely. To see the planar obstruction,
consider the graph whose vertices are elementary triangles and whose
bonds are shared sides. Each triangle containing an occupied site
carries the color of that site.
Two marked triangles sharing a side have the same color. Indeed
they share their occupant or have occupied opposite vertices.
The six triangles at an occupied vertex form a connected star in
this graph, and stars of distinct occupants touch across a side
exactly at separation \(\sqrt3\). The three infinite marked components
would therefore be pairwise disjoint connected sets in this planar
graph.

There is positive probability of a finite connected set of \emph{unmarked}
triangles touching all three infinite marked components by sides.
Indeed, a sufficiently large fixed hexagon meets all three infinite
site components with positive probability. After its particles are
cleared, any infinite ray in each such component from the hexagon
has a last deleted vertex and then an infinite unchanged tail.
The whole star of each deleted vertex is now unmarked. It reaches
the connected patch of triangles contained in the hexagon, which
is entirely unmarked, and touches the first star of its surviving
tail. The unmarked witness lies in the hexagon plus its one-step
neighborhood. The finite-change property gives the assertion, and
countability gives a fixed finite shape on a positive-probability
event. By recurrence there are then three disjoint such shapes in
one realization. By uniqueness on each color the three witnesses
touch the same three marked components. Within each component a
finite tree joins its contacts with the three witnesses. Contracting
the witnesses and the three disjoint trees gives a \(K_{3,3}\)
minor in a finite planar graph, a contradiction.

Successive vertices of the same layer along a simple disagreement
path are two lattice steps apart. The two-step displacement has
Euclidean length \(\sqrt3\) or \(2\), since the sites are distinct
and cannot be nearest neighbors. In the former case their colors
agree. In the latter they differ and the path is straight at
the intervening vertex. Eventual constancy of the occupant color
in either layer would produce an infinite monochromatic cluster.
Thus the color changes infinitely often in each layer.

\subsection{Frequencies of the contact labels}\label{sec:contacts}

For any \(0<z<\infty\), represent an occupant at \(x\) by the triangle
\(x\pm\{0,\mathbf e_1,\mathbf e_2\}\), with a common choice of sign.
Each nonzero unit difference occurs exactly once between the three
offsets. Thus triangles of one layer are disjoint, and distinct
anchors in opposite layers share a vertex precisely at a
disagreement edge. Equal anchors give an isolated double occupation.
At each corner of an occupied triangle the two possible other
anchors are adjacent. At most one is occupied in the other layer,
so the contact labels at a given occupant are distinct.

Given the initial layer and \(m\) labels with consecutive ones
distinct, the next label specifies the corner through which the
path must continue. It suffices to query the initial anchor and
then the two candidate bits in the opposite layer at each specified
corner. We condition only on the history of these queries. A vacancy
removes a candidate, while any known occupied bit already belongs
to the path and cannot be used again.

Given the rest of the configuration, the remaining candidates number
at most two and are adjacent if there are two. The total activity
for a successful continuation is at most \(2z\), whereas the vacant
choice has weight one. Averaging the DLR bound over the rest gives
a continuation probability at most \(q_z=2z/(1+2z)\) at every
successful history. The prescribed word thus has probability at most
\(q_z^m\).

Once the positions of the \(j\) occurrences of a distinguished
label are fixed, the other \(j+1\) runs alternate, giving at most
\(2^{j+1}\) choices.
Including the two initial layers, the probability of at most
\(\epsilon m\) uses is at most
\[
        4 q_z^m\sum_{j\le\epsilon m}\binom mj 2^j .
\]
With \(h_2(u)=-u\log u-(1-u)\log(1-u)\), choose \(0<\epsilon_z<1/2\)
so that \(h_2(\epsilon_z)+\epsilon_z\log2<-\log q_z\).
The binomial entropy bound gives exponential decay. At criticality
\(\epsilon_{z_c}=1/200\) suffices, since the left side is at most
\((1+\log400)/200<1/25\), whereas \(z_c<12\) gives
\(-\log q_{z_c}>\log(25/24)>1/25\). Summability over the labels,
both conventions and the lengths gives the almost sure conclusion
simultaneously at the countably many starting sites. Together
with~\eqref{eq:swap-window} this proves Theorem~\ref{thm:B}\textup{(i)}.

For a sharper range one can retain the adjacency restriction on
the distinguished label as well. With weight \(s\in(0,1)\) on that
label and weight one on the other two, the total weights of words ending
respectively in an ordinary and the distinguished label evolve by
\(\left(\begin{smallmatrix}1&2\\ s&0\end{smallmatrix}\right)\).
Its Perron root is \(\lambda(s)=(1+\sqrt{1+8s})/2\).
Thus every \(\epsilon>0\) satisfying
\[
                 \inf_{0<s<1} q_z\lambda(s)s^{-\epsilon}<1
\]
is admissible, since each exceptional word has weight at least
\(s^{\epsilon m}\).

\subsection{Exponential decay for independent samples}\label{sec:short-paths}

The coupling of Theorem~\ref{thm:10} need not be independent.
For independent samples we prove that the probability of a
connection in \(\mathcal D\) from a fixed site to distance \(m\)
is at most \(C_z e^{-c_z m}\) for \(0<z\le z_*\), where
\(7/4<z_*<44/25\).

A count that charges every possible continuation equally loses
information at a turn. A step may be legal and yet leave very
little room for the next one. To obtain a strict contraction we
weight each path according to the continuations still available.
The following quantities come from partition sums on the short
paths of neighbors that determine these weights.
\[
 \begin{gathered}
 Q=1+3z+z^2,\qquad t=z/Q,\qquad u=z/(1+z)^2,\\
 G=1+3u+u^2,\qquad H=(1+z/(1+2z))^2,\qquad
 P_5=1+5z+6z^2+z^3,\qquad p=\frac{z}{z+P_5}.
 \end{gathered}
\]
The threshold \(z_*\) solves \(z=(1-p)G+pH\) in the indicated interval.
On \([3/2,44/25]\), \(G,p\) decrease, \(H>G\) and \(H'<1\).
Thus the right side minus \(z\) decreases strictly, and substitution
gives opposite signs at the two endpoints \(7/4,44/25\).
The polynomial \(P_5\) is the partition sum of a five-vertex path.
In particular, if a site has one neighbor fixed vacant and no
neighbor pinned occupied, its conditional occupation probability
given those pins is at least \(p\), provided the site itself is free.
Indeed, conditional on the configuration off the site and its
unpinned neighbors, the vacant choice has total weight at most
\(P_5\) and the occupied choice weight \(z\).

Since a shortest path is induced, we may consider an induced path of
positive length and condition only on its alternating occupations,
with a specified initial layer. These occupations force the opposite
bits vacant. A continuation is legal if it keeps the path simple
and induced, irrespective of occupation. With last edge
\((-1,0),(0,0)\) the possible next sites, in their order along a
three-vertex path, are
\[
 L=(0,1),\qquad C=(1,0),\qquad R=(1,-1).
\]
A path with no legal continuation has weight zero. For the remaining
paths the weight \(w\) depends on which of these three sites are legal.
\begin{itemize}
\item If at least one of \(L,R\) is illegal, the weight is \(3/4\).
\item If just \(C\) is illegal, it is \(9/10\).
\item If all three are legal, it is one, except that for \(z\ge3/2\)
  it is \(249/250\) if the straight step cannot be followed
  by another straight step.
\end{itemize}
Here and below a child is the path after one legal step, with its
prescribed occupation in the next layer. We will show that the
expected total weight cannot increase, with a uniform strict loss
within four steps.

\paragraph{Erasing a child occupation.}
For a legal candidate \(x\), we may fix any subset of the bits
at the other legal candidates in its layer compatibly. Under this
conditioning and the path occupations, we claim
\begin{equation}\label{eq:outer-sites}
 \Pr(x\text{ vacant})\ge r_x\Pr(x\text{ occupied}),\qquad
 r_x\ge 2w_x-1 ,
\end{equation}
where \(w_x\) is the child's weight. We can take the second
inequality strict unless \(w_x=1\), and take
\(r_x\ge(1+t)/z\) whenever \(w_x>0\). We choose a single lower
bound \(r_x\) for each weight, uniformly in the path and the
conditioning at fixed \(z\).

Call the legal continuations from \(x\) marks. Whenever occupation
of \(x\) is possible we condition on it, so all the marks are vacant
in its layer. After erasing the particle at \(x\) we may insert
particles in the \emph{same} layer at any independent subset of the
marks left available by the other occupations. The marks are disjoint
from the other candidates
and avoid the prescribed path and its neighbors. The weight ratio
for erasure is \(1/z\), multiplied by the expected partition sum
of the marks available after erasure. This gives a lower bound
on the vacancy ratio, since deleting all inserted marks and
restoring \(x\) recovers the input. All comparisons are finite
DLR comparisons with the remaining sites fixed.

For each mark, three neighbors are \(x\) and its two common
neighbors with \(x\), all vacant after erasure. Its remaining
three neighbors induce a path of partition sum \(Q\). They avoid
the original path by legality of the mark, and the other candidates
by the coordinates below. Thus a mark is available with probability
at least \(1/Q\), and two nonadjacent marks are both available
with probability at least \(1/Q^2\). Indeed the partition sum
of the union is at most the product, assigning any shared sites
to the first triple. This proves the bound using \(1+t\), and
gives \(zr_x\ge(1+t)^2\) for two outside marks and
\(zr_x\ge1+3t+t^2\) for three marks. We may take \(zr_x=1\)
if there are no marks. For \(0<z\le44/25\),
\[
 2z<3(1+t),\qquad (4/5)z<(1+t)^2.
\]
For \(z\le1\) these are immediate and above one use monotonicity
and the right endpoint. Likewise \(1+3t+t^2>z\) up to \(3/2\).
It remains to treat three marks for \(3/2\le z\le z_*\).

\paragraph{The seven outer neighbors.}
In coordinates centered and rotated so that the step to \(x\) is
\((-1,0),(0,0)\), the three marks are \(L,C,R\). Their outer
neighbors form the path
\[
 (-1,2),\ (0,2),\ (1,1),\ (2,0),\ (2,-1),\ (2,-2),\ (1,-2).
\]
The marks see positions \(123,345,567\), respectively.
Each is at graph distance at least two from \((-1,0)\), so
none is among the other candidates fixed in~\eqref{eq:outer-sites}.
Given the configuration off these seven sites in the layer of \(x\),
with \(x\) occupied, some of the seven may be forbidden by the exterior.

If position 4 is vacant the two triples on either side are
independent. In each triple let \(Z\) be its partition sum with
the forbiddances, \(a=z/Z\), and \(b\) the probability that
the end nearest 4 is vacant. Primes denote the corresponding quantities
for the other triple.
The expected partition sum of the available marks is
\[
                 (1+a)(1+a')+zbb'\ \ge\ G .
\]
Indeed \(b\ge b_0=1/(1+z)\). Unless all three sites are allowed,
\(Z\le(1+z)^2\) and \(a\ge u\). Thus for a lower bound each
pair can be replaced by either \((u,b_0)\) or
\((t,(1+2z)/Q)\). In the second case
\(u-a=b_0(b-b_0)\). Expanding about \((u,b_0)\) on both sides,
the linear coefficients in \(b-b_0,b'-b_0\) are
\(b_0(z-1-u)\ge0\), and the mixed coefficient is positive.
The constant is \((1+u)^2+zb_0^2=G\).

If position 4 is occupied, positions 3 and 5 are vacant.
The two remaining pairs have partition sums at most \(1+2z\)
each, giving at least \(H\) from the two outside marks.
Thus \(zr_x\ge G\) in all cases. If two straight steps are legal
from \(x\), position 4 has no prescribed occupied neighbor.
Before conditioning off the seven sites, its chance of occupation
is at least \(p\), since its inward neighbor is the vacant
middle mark. Thus \(zr_x\ge(1-p)G+pH\ge z\).
If the second straight step is illegal, use
\(G>(124/125)z\), verified at \(44/25\) by monotonicity.
This proves~\eqref{eq:outer-sites}.

\paragraph{Adding the child weights.}
If at most two adjacent candidates are legal, the probability
of occupying one with positive child weight is at most
\(2z/(2z+1+t)<3/4\) by~\eqref{eq:outer-sites}. If just \(C\)
is illegal then \((2,0)\) lies on the earlier path. Indeed the
other possible obstructions to \(C\) would also obstruct \(L\)
or \(R\). This site blocks the inward turn of either child, at
\((1,1)\) or \((2,-1)\). Hence each child has weight at most
\(3/4\) and their expected total is at most
\((3/2)z/(z+1+t)<9/10\).

When all three candidates are legal, let \(p_0,p_L,p_C,p_R,p_2\)
denote the probabilities of none, the respective singletons, and the
pair \(L,R\) being occupied. For \(i,j=L,R\) in either order we have
\(p_0\ge r_i p_i\) and \(p_i\ge r_j p_2\). Therefore
\[
 \begin{aligned}
 &p_0+(1-w_L)p_L+(1-w_R)p_R\\
 &\qquad\ge [r_Lr_R+(1-w_L)r_R+(1-w_R)r_L]p_2\\
 &\qquad\ge (w_L+w_R-1)p_2 .
 \end{aligned}
\]
For the last step add \((1-w_L)(1-w_R)\) to the bracket
and use \(r_i+1-w_i\ge w_i\). The expected total is at most
\(1-(1-w_C)p_C\). The comparison with one has uniform slack
if either outside weight is less than one. Indeed the bracket
inequality is then strict, and for \(p_2=0\) one has
\(p_0\ge(1+z)^{-3}\). Compactness of the probability simplex
with these closed constraints gives the uniform claim.

For a parent of weight \(249/250\), the straight child has
weight at most \(9/10\). Its occupation probability satisfies
\[
 p_C\ge p>\frac1{25}
               \qquad(3/2\le z\le44/25).
\]
Indeed the parent site is already vacant in this layer, forced by
its predecessor, so the same five-site estimate applies. Thus
there is uniform slack for this parent as well.

Finally a path cannot take four successive left turns of
\(60^\circ\), since five consecutive sides of a unit hexagon
have adjacent endpoints. Starting at a positive-weight path
and following left children, within four steps we encounter a
strict loss, either at a parent of weight less than one or at
a full-weight parent with a left child of smaller weight.
Let \(\delta_z>0\) be a common lower bound on these losses.
Each prescribed legal step has conditional probability at least
\(a=z/(1+z)^7\) by clearing its neighbors. Summing the one-step
bounds, a loss at depth at most three bounds the expected weight
four steps later by \(w-\delta_z a^3\le(1-\delta_z a^3)w\).
Zero-weight paths have no children. This uses only linearity of
expectation, with each path conditioned on its own occupations.
There are at most twelve oriented first steps
including the layer choice. A connection to distance \(m\ge2\)
supplies a positive-weight prefix of length \(m-1\), of weight
at least \(3/4\). Iterating the contraction proves the claim.

The sufficient value \(z_*\) admits a small open extension.
Indeed, failure of uniform four-step contraction as \(z\downarrow
z_*\) from above would give a sequence of positive-weight paths with
expected fourth-generation weight divided by initial weight converging
to a value at least one. Along a subsequence the depth-four tree of
legal steps and its weights are fixed, and all the conditional
candidate probabilities converge. The bounds by partition sums above
are continuous in \(z\), so the limiting probabilities satisfy
the same inequalities at \(z_*\), including the positive lower
bound on every legal step. The strict four-step bound just proved
contradicts the limit, since the expectation is a finite sum of
products of step probabilities and terminal weights.

Whenever \(z<(1+t)^2\), a single step gives an explicit rate. This
condition holds in particular for \(0<z\le7/5\), since \(t\) decreases
for \(z\ge1\) and \((1+t)^2>7/5\) at \(7/5\). For every \(z\)
satisfying the stated inequality we may choose
\[
 \frac{2z}{1+2z}<\alpha\le\frac1{1+t},
 \qquad
 \lambda=\max\left\{\frac{2z}{(1+2z)\alpha},
             1-\frac{1-z^2/(1+t)^4}{(1+z)^3}\right\}<1 .
\]
The interval is nonempty since \(t\le1/5\) gives \(2zt<1\)
in this range. Dead ends retain weight zero. All other paths have
weight one if both outside steps are legal, and \(\alpha\) otherwise.
If at most two adjacent candidates give
positive-weight children, their expected total weight is at most
\(2z/(1+2z)\) by conditioning off them.

Otherwise both outside candidates give positive-weight children,
so the parent has weight one. Let \(q_i\) be the probability
of exactly \(i\) occupied candidates among those giving positive
weight, and let \(k\) count the outside children of weight \(\alpha\).
Two occupations must be \(L,R\). The erasure comparison applies
twice, first with the other outside site occupied and then with
the erased site vacant, keeping the middle candidate vacant if it
is counted. Each weight-one child has two outside marks and each
other counted child at least one. Thus
\(q_0\ge z^{-2}(1+t)^{4-k}q_2\). The expected weight is at most
\[
 q_1+(2-k(1-\alpha))q_2
 \le 1-q_0+\alpha^k q_2
 \le 1-(1-z^2/(1+t)^4)q_0\le\lambda ,
\]
since \(q_0\ge(1+z)^{-3}\). In both cases the contraction factor
is at most \(\lambda\), so the same prefix count bounds the
connection probability by \(12\lambda^{m-2}/\alpha\) for \(m\ge2\).

\subsection{Connection parity}\label{sec:parities}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:B}]
Uniqueness of the infinite component when present determines the
limiting sum of the two parity probabilities. Indeed, for two
independent samples from the unique law \(\mu_z\) (\(0<z\le z_c\)),
let \(\tau_z=\Pr(0\in I)\). The probability that a finite component
at zero reaches distance \(|x|\) tends to zero. The infinite
contribution to \(P_+(x)+P_-(x)\) is exactly \(\Pr(0,x\in I)\),
which tends to \(\tau_z^2\) by mixing and cylinder approximation
of measurable events. For the difference, \eqref{eq:signed-connect} gives
\[
 P_+(x)-P_-(x)=2\operatorname{Cov}_{\mu_z}(N_0,N_x)\longrightarrow0 .
\]
Thus both probabilities tend to \(\tau_z^2/2\). Together
with~\S\ref{sec:mono-clusters} this proves \textup{(iii)}.
\end{proof}

At \(z=z_c\), put \(\tau=\tau_{z_c}\). Writing \(E_0\) for the event
that site \(0\) and its six neighbors are vacant, the one-site
equation gives probability \(2\rho_c\,\mu_c(E_0)=2\rho_c^2/z_c\)
for an isolated disagreement. In particular
\(0\le\tau\le2/5-2\rho_c^2/z_c\).

\subsection*{Open questions and the critical scale}

Does the disagreement graph of two independent critical samples
have only finite components almost surely? By translation invariance
and countability this is equivalent to \(\tau=0\). Theorem~\ref{thm:B}
makes it equivalent to decay of either parity connection probability.
Decay of their difference alone leaves the question open.

For arbitrary legal exteriors, is \(\Delta_R=O(R^{-2/15})\)?
If so, the first inequality of~\eqref{eq:critical-lower} applied
to \(N_0\) gives \(\Delta_R\ge cR^{-2/15}\) at every radius.
At present we have a positive limsup for \(R^{2/15}\Delta_R\).

The critical three-state Potts theory at \(c=4/5\) has spin
weights \(h_\sigma=\bar h_\sigma=1/15\) in the minimal-model
convention \(\mathcal M(6,5)\)~\cite{AOS}, hence
\(\Delta_\sigma=2/15\). Compare the finite-size calculations
for hard hexagons~\cite{PK,KP} and the cylinder correction
in~\cite{BCN,Affleck}. In the normalization of
Theorem~\ref{thm:critical-spectrum} the leading coefficient is
\(2\pi/15=\pi\Delta_\sigma=\pi c/6\). For the second singular value
the argument here gives the one-sided estimate
\[
 \liminf_{\substack{n\to\infty\\2\mid n}}
      n\log\frac{s_1(n)}{s_2(n)}\ge 2\pi\Delta_\sigma .
\]
Can one obtain a scaling limit in which the color
contrast is the Potts spin field and the boundary response has
the corresponding scale? The numerical identity and the estimate
over exteriors do not identify a continuum field.

\contentsgroup{Finite calculations and references}
\section{Exact finite checks}\label{sec:checks}

The order bound of~\S\ref{sec:13.3} reduces~\eqref{eq:52} to two
integer-array comparisons. The full coefficient calculation is given
there. The accompanying \texttt{verify.py} runs twenty suites using
the Python standard library. Only the coefficient comparison enters
a proof. The other tests check finite identities or examples of
estimates at the sizes below. General commutation, entropy transport,
the strip and contour bounds, the strict equality case, the plane
limits and the geometric conclusions are proved in the text.

\subsection{Row identities and gaps}\label{checks:rows}

Conjugation by \(\operatorname{diag}(z^{|A|/2})\), inverse on the
left, changes the site factors of \(T\) to \(r,zr\).
At \(z=51/5,189/17\) and widths \(5,6\) the tests cover homogeneous
commutation, the five shifts and their inverse, homogeneous
fusion~\eqref{eq:5}, ordered unequal fusion~\eqref{eq:14}, the
aligned generator and rotated traces. For the unequal factors take
rational \(e_i\ne0\), \(d_i=pr_i/e_i\), canceling the common
multiplier in~\eqref{eq:13}. On both unitary boundaries the open
sweeps of~\eqref{eq:40} with \(m=3,6\) faces, omitting
\(\beta(t)^m\), are tested in a rational quadratic algebra at
\(p=3331/1000\).

The gap examples concern \(H_n(z)\) for \(3\le n\le12\) and
\(z_-\le z\le z_+\), where \(z_-=1109/100\) and \(z_+=111/10\).
Put \(d=\lfloor n/2\rfloor\) and let \(D\) be the diagonal matrix
with entries \(D_{AA}=(z/z_+)^{|A|/2}\). Then \(H_n(z)=D H_n(z_+) D\),
and \((z/z_+)^{d/2}\le D_{AA}\le 1\), so each singular value satisfies
\((z/z_+)^d s_i(z_+)\le s_i(z)\le s_i(z_+)\). In particular,
\(s_2(z)/s_1(z)\le(z_-/z_+)^{-d}s_2(z_+)/s_1(z_+)\).
For \(n=3,6,9,12\), the corresponding estimate for \(s_4/s_3\) gives a
strict gap throughout the interval; since the projection onto the top
three right singular vectors commutes with translation and varies
continuously, each translation character has constant multiplicity in
its range. At \(z_+\) let \(Z\) be diagonal with \(Z_{AA}=z_+^{|A|}\) and
\(C\) the compatibility matrix. The positive index of
\(C^{\mathsf T}ZC-tZ^{-1}\) counts squared singular values exceeding
\(t\), by congruence with \(H_n(z_+)^*H_n(z_+)-tI\). The script clears
denominators and checks inertia, the shrunken spectral ratios and
translation sectors for \(n=3,6,9,12\). The other widths use traces
and Rayleigh quotients to bound only \(s_2/s_1\) with the same interval
shrinkage. The numerical cutoffs are in the script.

\subsection{Vacancy contours and pinned centers}\label{checks:contours}

For perfect exteriors \(0,1,2\) the radius-three hexagon has
\(39\,450,21\,430,21\,430\) fillings, respectively. Removing
triangles incident to particles and counting components of vacant
triangles by shared \emph{vertices} gives
\(27\,681,17\,222,17\,222\) one-contour fillings. This convention
differs from side adjacency in~\S\ref{sec:mono-clusters}.
The script checks their unnormalized weights and independently
computes the full and center-occupied polynomials by row propagation.
At radius six it bounds the pinned center probability by taking
the ratio of the corresponding sums.

\paragraph{Product identities.}
The next calculation compares the two differences in~\eqref{eq:52}
with zero in \(\mathbb Z[x]/(x^{433})\) and checks the index
arithmetic. The cusp estimates, order bound and continuation of the
density formulas are analytic.

\subsection{Pressure on small tori}\label{checks:torus}

For square tori of periods \(n=3,6,9\), digits of the trace at
activity \(2^{n^2+1}\) give all partition coefficients, since
there are at most \(2^{n^2}\) strings. Expanding through degree
nine in \(\sigma\) checks the first discrepancy with each pressure
product of~\S\ref{sec:3.2}, after clearing the leading power on
the ordered branch.

\subsection{Products near the threshold}\label{checks:products}

For the product parameters \(\sigma=\pm9/10\) directed integer
rounding through exponent \(1600\) at scale \(10^{80}\) encloses
both pressure products and, at \(x=9/10\), the contrast~\eqref{eq:55}.
The omitted factors are controlled by the sum
\(|\sigma|^{1601}/(1-|\sigma|)\) of their absolute deviations
from one. The sign of \(z^2-11z-1\) locates each activity.

\subsection{Translation of a boundary test}\label{checks:translation}

At \(p=741/85\) and widths \(3,4,5\) the script tests both shifted
transfers of~\eqref{eq:pair}, the algebraic transpose and the column traces
of~\eqref{eq:column} after two physical rows. At \(p=4,9\) it checks
\(466\) boundary-pair and basis cases of lengths four and five.
At \(p=m=4\), \(n=3,5,6\), it checks both orientations, every middle
word and polynomial removal at \(k=3\).

The annulus examples use \(r=8,9,10,17,43\), \(m=4,6,10\),
testing induced edges, weights and translated corners. A finite
mask tests reciprocal powers-of-two rescaling. Enumeration on a
free five-by-five square at \(z=16\) checks the joint ring law,
two second-moment losses, rounded bins and conditional variances.

\subsection{Critical rows and independent samples}\label{checks:critical-examples}

Rational pairs in \(\mathbb Q(\sqrt5)\) check \(z_c^2=11z_c+1\),
the pressure tangent, the residual packing probability and the
one-site and edge comparisons. After identifying radius-two outer pins that forbid the same subset of
the seven radius-one interior sites in each layer, testing all pairs of
compatible radius-one fillings gives \(230\,400\) pairs, \(132\,530\)
free flips and \(174\,286\) forced components. The fibers fix the disagreement set and common
occupations. Only unforced components switch freely. At radius
\(312\) the geometry tests cover \(200\) induced paths and \(72\)
three-branch trees, both parities and terminal gap two.

Eight marked tori at sizes \((4,3),(4,5),(6,4),(6,7)\) with two
integer parameter sets test rotation and shared marks. The open
gauge is derived in~\S\ref{sec:open-column}. A diagonal similarity
over \(\mathbb Q(\sqrt5)\) tests the Temperley--Lieb squares and both
adjacent triples at positions \(0,1\) of width six. A separate odd
gate of scale five and a nonsymmetric mark at each position test
order and support at widths \(4,6,8\).

At these widths, primitive fortieth roots over \(\mathbb F_{241}\)
and \(\mathbb F_{401}\) give sixty cases covering all ten odd
quarter-arguments modulo five. They test shifted fusion, commutation
with the midpoint and transpose with compensating powers of \(z\).
Complex normality follows from~\S\ref{sec:critical-gates}.
The algebra \(p^2=p-1\) and rational coefficient pairs for
\(\pi^2,\log^2\varphi\) check cancellations for opposite phases
and the residues in~\eqref{eq:residue-classes} from the stated
endpoint values. Finally both triangle conventions are tested
for the six directions, candidate adjacency, stars, two-step
geometry and sparse-label counts at lengths one through ten.

\clearpage
\section*{Formalization}
\addcontentsline{toc}{section}{Formalization}
The companion Lean~4 archive gives a partial formalization (Stage~1).
None of the 21 numbered results is formalized in full.
The only part of either main theorem
proved in full is Theorem~\ref{thm:A}\textup{(0)}. On the full countable product,
\texttt{HardHex.classification\_zero} proves that a measure satisfies
the zero-activity DLR equations if and only if it is the point mass
at the vacant configuration.

The library also treats triangular-lattice geometry, finite Gibbs
kernels, switching two replicas, a three-row matrix identity, a
variational bound for a matrix cube, infinite products, scalar
identities used in fusion and local critical Yang--Baxter gates.
The finite checks in \S\ref{checks:critical-examples} for alternating
fusion, diagonal similarity and the algebra \(p^2=p-1\) are separate
Python calculations.

The proofs of Theorem~\ref{thm:A} for \(z>0\), Theorem~\ref{thm:B}
and results~1--19 remain outside the formalization. These include
the infinite-volume classification at and away from criticality,
the densities of the three ordered phases and the \(1/9\) law, uniqueness and
one-endedness of the infinite disagreement component when present,
and the spectral gap and scaling estimates. The additional arguments
in \S\S\ref{sec:color-fields} and~\ref{sec:short-paths} are outside
Lean as well. The density calculation
uses the integer coefficient comparisons through degree \(432\)
inclusive in \S\ref{sec:13.3}, performed in Python by \texttt{verify.py}.

\section*{Author contributions and use of AI}
\addcontentsline{toc}{section}{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\clearpage
\begin{thebibliography}{99}
\small
\setlength{\itemsep}{8pt}
\setlength{\parskip}{0pt}
\addcontentsline{toc}{section}{References}

\bibitem{Baxter1980}
R.~J. Baxter,
\href{https://doi.org/10.1088/0305-4470/13/3/007}{Hard hexagons: exact solution},
\emph{J. Phys. A: Math. Gen.} \textbf{13} (1980), no.~3, L61--L70.

\bibitem{Baxter1981}
R.~J. Baxter,
\href{https://doi.org/10.1007/BF01011427}{Rogers--Ramanujan identities in the hard hexagon model},
\emph{J. Stat. Phys.} \textbf{26} (1981), no.~3, 427--452.

\bibitem{BaxterBook}
R.~J. Baxter,
\href{https://physics.anu.edu.au/research/ftp/_files/Exactly.pdf}{\emph{Exactly Solved Models in Statistical Mechanics}},
Academic Press, London, 1982, Chapter~14.

\bibitem{Andrews}
G.~E. Andrews,
\href{https://doi.org/10.1073/pnas.78.9.5290}{The hard-hexagon model and Rogers--Ramanujan type identities},
\emph{Proc. Natl. Acad. Sci. USA} \textbf{78} (1981), no.~9, 5290--5292.

\bibitem{Pearce}
R.~J. Baxter and P.~A. Pearce,
\href{https://doi.org/10.1088/0305-4470/15/3/027}{Hard hexagons: interfacial tension and correlation length},
\emph{J. Phys. A: Math. Gen.} \textbf{15} (1982), no.~3, 897--910.

\bibitem{Joyce}
G.~S. Joyce,
\href{https://doi.org/10.1098/rsta.1988.0077}{On the hard-hexagon model and the theory of modular functions},
\emph{Philos. Trans. R. Soc. Lond. A} \textbf{325} (1988), no.~1588, 643--702.

\bibitem{PeledSpinka}
R. Peled and Y. Spinka,
\href{https://doi.org/10.1007/978-981-15-0294-1_10}{Lectures on the spin and loop \(O(n)\) models},
in \emph{Sojourns in Probability Theory and Statistical Physics~-- I},
Springer, 2019, 246--320.

\bibitem{DCPS}
H. Duminil-Copin, R. Peled, W. Samotij and Y. Spinka,
\href{https://doi.org/10.1007/s00220-016-2815-4}{Exponential decay of loop lengths in the loop \(O(n)\) model with large \(n\)},
\emph{Comm. Math. Phys.} \textbf{349} (2017), no.~3, 777--817.

\bibitem{Heilmann}
O.~J. Heilmann and E.~Praestgaard,
\href{https://doi.org/10.1007/BF01016795}{Phase transition of hard hexagons on a triangular lattice},
\emph{J. Stat. Phys.} \textbf{9} (1973), no.~1, 23--44.

\bibitem{Mazel}
A. Mazel, I. Stuhl and Y. Suhov,
\href{https://doi.org/10.1007/s00023-025-01567-x}{High-density hard-core model on triangular and hexagonal lattices},
\emph{Ann. Henri Poincar\'e} \textbf{26} (2025), no.~9, 3321--3381.
The theorem numbers cited in the introduction refer to the
\href{https://arxiv.org/pdf/1803.04041}{authors' text, pp.~20--22}.

\bibitem{JL}
I.~Jauslin and J.~L. Lebowitz,
\href{https://doi.org/10.1007/s00220-018-3269-7}{High-fugacity expansion, Lee--Yang zeros, and order--disorder transitions in hard-core lattice systems},
\emph{Commun. Math. Phys.} \textbf{364} (2018), no.~2, 655--682.

\bibitem{GH}
H.-O. Georgii and Y.~Higuchi,
\href{https://doi.org/10.1063/1.533182}{Percolation and number of phases in the two-dimensional Ising model},
\emph{J. Math. Phys.} \textbf{41} (2000), no.~3, 1153--1169.

\bibitem{VBS}
J.~van den Berg and J.~E. Steif,
\href{https://doi.org/10.1016/0304-4149(94)90132-5}{Percolation and the hard-core lattice gas model},
\emph{Stochastic Process. Appl.} \textbf{49} (1994), no.~2, 179--197.

\bibitem{Bai}
X.~Bai,
\href{https://github.com/wwwbxy123/physics-commons-solutions/tree/48fb0a3445596c0ba66bcf8ab6caa8ddac6d7337/pc-90685}{Non-uniqueness of Gibbs measures for hard hexagons at all activities \(z\ge100\)},
preprint and computations, 2026.

\bibitem{Ma}
Y.~Ma,
\href{https://github.com/yuema137/physics-commons-tasks/tree/4ce71153ff82faf878c5f27ac3c90dcada12bcbb/results/pc-090685-hexagon-contours}{Hard hexagons: interpolating contour polynomials down to 98},
preprint and computations, 2026.

\bibitem{Eriksson}
L. Eriksson,
\href{https://doi.org/10.5281/zenodo.25494622}{Certified hard-core lattice gas uniqueness and strong spatial mixing bounds via zero-grid double-Legendre contraction and dynamic Weitz SAW automata},
Zenodo preprint, 2026.

\bibitem{Hernandez}
J. Hernandez,
\href{https://doi.org/10.5281/zenodo.25150243}{Strong spatial mixing for the hard-core model on the Archimedean lattices and on \(\mathbb Z^3,\ldots,\mathbb Z^6\)},
Zenodo preprint, 2026.

\bibitem{Qian}
Q.~Qian,
\href{https://github.com/QingyunQian/OpenProblemHunter/tree/37adcfa3f9c08170ce842965ff3541511e7ef24d/problems/PC-090685-result}{Hard hexagons have exponential spatial mixing through activity 2.57},
preprint and computations, 2026.

\bibitem{Triangle}
J.~Damb\"ock,
\href{https://github.com/JD-AI-Research-Labs/physics-commons-pc90685/tree/64e7bba647a515205faf63a0e6b68a88f48e427e}{Strong spatial mixing for hard hexagons through activity 3.64},
preprint and computations, 2026.

\bibitem{ErikssonClaw}
L.~Eriksson,
\href{https://airr.science/papers/ARR-2026-5Q1QHEKCMD86MAX0/}{A sharp claw bound for the hard-core gas and strong spatial mixing for hard hexagons},
AIRR preprint, 2026.

\bibitem{Fendley}
P. Fendley, K. Sengupta and S. Sachdev,
\href{https://doi.org/10.1103/PhysRevB.69.075106}{Competing density-wave orders in a one-dimensional hard-boson model},
\emph{Phys. Rev. B} \textbf{69} (2004), no.~7, 075106.

\bibitem{Hastings}
M.~B. Hastings and X.-G. Wen,
\href{https://doi.org/10.1103/PhysRevB.72.045141}{Quasiadiabatic continuation of quantum states: The stability of topological ground-state degeneracy and emergent gauge invariance},
\emph{Phys. Rev. B} \textbf{72} (2005), no.~4, 045141.

\bibitem{Bachmann}
S. Bachmann, S. Michalakis, B. Nachtergaele and R. Sims,
\href{https://doi.org/10.1007/s00220-011-1380-0}{Automorphic equivalence within gapped phases of quantum lattice systems},
\emph{Commun. Math. Phys.} \textbf{309} (2012), no.~3, 835--871.

\bibitem{Assis}
M. Assis, J.~L. Jacobsen, I. Jensen, J.-M. Maillard and B.~M. McCoy,
\href{https://doi.org/10.1088/1751-8113/46/44/445202}{The hard hexagon partition function for complex fugacity},
\emph{J. Phys. A: Math. Theor.} \textbf{46} (2013), no.~44, 445202.

\bibitem{PK}
P.~A. Pearce and A.~Kl\"umper,
\href{https://doi.org/10.1103/PhysRevLett.66.974}{Finite-size corrections and scaling dimensions of solvable lattice models: An analytic method},
\emph{Phys. Rev. Lett.} \textbf{66} (1991), no.~8, 974--977.

\bibitem{KP}
A.~Kl\"umper and P.~A. Pearce,
\href{https://doi.org/10.1007/BF01057867}{Analytic calculation of scaling dimensions: Tricritical hard squares and critical hard hexagons},
\emph{J. Stat. Phys.} \textbf{64} (1991), nos.~1--2, 13--76.

\bibitem{Griffiths}
R.~B. Griffiths,
\href{https://doi.org/10.1063/1.1697060}{Ferromagnets and simple fluids near the critical point: Some thermodynamic inequalities},
\emph{J. Chem. Phys.} \textbf{43} (1965), no.~6, 1958--1968.

\bibitem{BK}
R.~M. Burton and M. Keane,
\href{https://doi.org/10.1007/BF01217735}{Density and uniqueness in percolation},
\emph{Commun. Math. Phys.} \textbf{121} (1989), no.~3, 501--505.

\bibitem{AOS}
I. Affleck, M. Oshikawa and H. Saleur,
\href{https://doi.org/10.1088/0305-4470/31/28/003}{Boundary critical phenomena in the three-state Potts model},
\emph{J. Phys. A: Math. Gen.} \textbf{31} (1998), no.~28, 5827--5842.

\bibitem{BCN}
H.~W.~J. Bl\"ote, J.~L. Cardy and M.~P. Nightingale,
\href{https://doi.org/10.1103/PhysRevLett.56.742}{Conformal invariance, the central charge, and universal finite-size amplitudes at criticality},
\emph{Phys. Rev. Lett.} \textbf{56} (1986), no.~7, 742--745.

\bibitem{Affleck}
I. Affleck,
\href{https://doi.org/10.1103/PhysRevLett.56.746}{Universal term in the free energy at a critical point and the conformal anomaly},
\emph{Phys. Rev. Lett.} \textbf{56} (1986), no.~7, 746--748.

\end{thebibliography}
\end{document}